\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Pseudo-rungs on a single domain wall, and other results on two-dimensional Edwards--Anderson ground states},pdfauthor={Yan Ru Pei},pdfsubject={MSC 2020: 82B44, 60K35, 82D30, 82B20},pdfkeywords={Edwards--Anderson spin glass, ground states, domain walls, pseudo-rungs, excitation metastates, critical contours, super-satisfied edges}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf 1}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\newcommand{\symdiff}{\mathbin{\triangle}}
\newcommand{\tS}{\widetilde\Sigma}
\newcommand{\cC}{\mathcal C}
\newcommand{\cW}{\mathcal W}
\newcommand{\cP}{\mathcal P}
\newcommand{\M}{\mathbb M}
\newcommand{\Hh}{\mathbb H}
\newcommand{\PR}{\mathrm{PR}}
\newcommand{\arc}{\mathrm{arc}}
\newcommand{\spn}{\mathrm{span}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Law}{\operatorname{Law}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Dext}{\Delta E^{\mathrm{ext}}}
\newcommand{\tG}{\widetilde{G}}
\newcommand{\tM}{\widetilde{\mathcal M}}
\newcommand{\cM}{\mathcal M}
\newcommand{\cL}{\mathcal L}
\newcommand{\mg}{\mathrm{mg}}
\newcommand{\Hyp}{\textup{(H)}}
\newcommand{\Lp}{\textup{(L$^+$)}}

\title{Pseudo-rungs on a single domain wall,\\ and other results on two-dimensional\\ Edwards--Anderson ground states}
\author{Yan Ru Pei\\[0.3em]\small Independent researcher\\\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}\quad ORCID~\href{https://orcid.org/0000-0002-6999-3691}{0000-0002-6999-3691}}
\date{November 2026\\[0.3em]\small\href{https://doi.org/10.5281/zenodo.24178492}{doi:10.5281/zenodo.24178492}}

\begin{document}
\maketitle

\begin{abstract}
We collect three groups of results on domain walls in ground states of the two-dimensional Edwards--Anderson spin glass with i.i.d.\ couplings.
First, let $\alpha$ and $\beta$ be ground-state pairs drawn, independently given the couplings, from two periodic excitation metastates on $\Z^2$, for a coupling law without atoms and with support $\R$.
For symmetric laws, Newman and Stein showed that distinct such pairs differ along a single bi-infinite domain wall, a scenario that they expect not to occur.
On this event, which may be null, we prove that for each translation-covariant class of pseudo-rungs (dual paths off the wall joining two of its points) determined by $(\alpha,\beta)$, almost surely the class is empty or its infimal energy is $0$ and not attained.
In particular, almost surely on this event, for every $k$ there are pseudo-rungs of energy arbitrarily close to $0$ whose ends are at least $k$ steps apart along the wall and whose lengths are at most a finite translation-invariant $\ell(k)$; in this form, this proves the first of two properties proposed by Newman and Stein.
The proof adds to the rung-lowering argument of Newman and Stein and of Arguin and Damron a tuning of the coupling sum along the enclosed arc of the wall and a rigid-corridor lower bound on flexibilities.
Second, in the half-plane, for symmetric atomless coupling laws with support $\R$ and the ground-state pair of Arguin, Damron, Newman and Stein, we show that the excited states at an edge are functions of the other couplings, determine the shape of critical contours, prove that they are soft-local, and identify the interval of coupling values at which both excited states are ground states.
Third, the edges super-satisfied in one step of a proof of Arguin and Damron need not form an acyclic graph, and a spanning forest of them suffices; an unfrustrated $3\times3$ block whose internal couplings have a common magnitude $M$ is rigid in every ground state once all outgoing couplings are smaller than $3M/5$ in magnitude, which is sharp for this block; and super-satisfying the $n$ consecutive edges above a straight stretch of a wall requires a ratio of coupling magnitudes larger than $n+1$.
\end{abstract}

\section{Introduction}\label{sec:intro}

In the Edwards--Anderson (EA) model \cite{EA75} with i.i.d.\ couplings $J_{xy}$ of both signs, a ground state is a spin configuration whose energy $-\sum_{\langle x,y\rangle}J_{xy}\sigma_x\sigma_y$ cannot be lowered by flipping finitely many spins; ground states come in pairs $\pm\sigma$, and two ground-state pairs differ along their \emph{domain walls}, the dual edges whose bonds are satisfied in exactly one of them.
For background on short-range Ising spin glasses see \cite{Rev}.
Newman and Stein conjectured that two ground-state pairs drawn from two-dimensional periodic metastates coincide \cite[Conjecture~1, p.~3]{NS01}, and reduced this to the exclusion of a single doubly infinite domain wall of positive density \cite[Thm.~1, p.~4]{NS01}.
In the half-plane, Arguin, Damron, Newman and Stein proved that periodic side boundary conditions select a single ground-state pair \cite{ADNS10}, and Arguin and Damron showed that the number of ground states is almost surely $2$ or almost surely infinite \cite[Thm.~1.1, p.~3]{AD14}.
This note collects three groups of results on such walls: in Part~I, the main one, we prove the first of two properties of a single wall proposed by Newman and Stein \cite[Remark, p.~4]{NS01}; Part~II concerns critical contours in the half-plane; Part~III concerns super-satisfied edges, the device used in \cite{NS01,AD14} to control critical droplets near a wall.
All main results are stated in this introduction.

\subsection{Pseudo-rungs on a single wall}\label{sec:intro-I}

Let $E$ be the set of nearest-neighbour edges of $\Z^2$ and let $J=(J_e)_{e\in E}$ be i.i.d.\ with law $\mu$, $\nu:=\mu^{\otimes E}$, where
\[
\Hyp\qquad \mu(\{t\})=0\ \text{for every }t\in\R\qquad\text{and}\qquad \supp\mu=\R ;
\]
no symmetry and no moment condition is assumed.
Let $\tS:=\{\pm1\}^{\Z^2}/\{\pm1\}$, $\sigma^\alpha_e:=\alpha_x\alpha_y$ for $\alpha\in\tS$ and $e=\langle x,y\rangle$, and $E_\alpha(C):=\sum_{e\in C}J_e\sigma^\alpha_e$ for finite $C\subset E$.
A \emph{ground-state pair} (GSP) is an $\alpha\in\tS$ with $E_\alpha(\partial S)\ge0$ for every finite $S\subset\Z^2$ \cite[eq.~(9), p.~8]{NS01}, $\partial S$ being the set of edges with exactly one endpoint in $S$.
For finite $A\subset\Z^2$ and the $L\times L$ torus, Newman and Stein consider the torus ground states constrained on $A$, with the differences of their energies outside $A$ \cite[\S3, pp.~6--7]{NS01}, \cite[eqs.~(6)--(8), pp.~6--7]{ADNS10}.
The joint law of $J$ and of these \emph{excitation data} has subsequential limits $K^\sharp$ as $L\to\infty$, the \emph{periodic excitation measures}.
Their conditional laws $\kappa^\sharp_J$ given $J$ are the \emph{periodic excitation metastates} \cite[\S5]{NS01}, \cite[Def.~2.3, p.~7]{ADNS10}; Section~\ref{sec:setting-I} gives the construction.
For two of them, $K^\sharp$ and $K'^\sharp$, along possibly different subsequences ($K^\sharp=K'^\sharp$ is allowed), let
\[
\M(dJ,d\xi,d\xi'):=\nu(dJ)\,\kappa^\sharp_J(d\xi)\,\kappa'^\sharp_J(d\xi'),
\]
and let $\alpha$ and $\beta$ be the GSPs carried by $\xi$ and $\xi'$: two GSPs drawn independently given $J$ \cite[pp.~10, 16]{NS01}, \cite[display before eq.~(11), p.~11, and eq.~(18), p.~15]{ADNS10}.

We identify an edge with the dual edge that crosses it and call it a \emph{bond}. Let $W:=\{e\in E:\sigma^\alpha_e\neq\sigma^\beta_e\}$, viewed as a set of dual edges, and let $\cW$ be the \emph{single-wall event} that $W$ is a single bi-infinite self-avoiding dual path.
On $\cW$, a \emph{pseudo-rung} is a self-avoiding dual path $R=(r_0,\dots,r_{|R|})$ with $|R|\ge1$ edges, such that $r_0\neq r_{|R|}$ are vertices of $W$, $r_1,\dots,r_{|R|-1}$ are not vertices of $W$, and no edge of $R$ is an edge of $W$.
Since $\sigma^\alpha=\sigma^\beta$ off $W$, the \emph{energy} $E_R:=\sum_{e\in R}J_e\sigma^\alpha_e=\sum_{e\in R}J_e\sigma^\beta_e$ is the same in both states.
The \emph{arc} of $R$ is the finite subpath $\arc(R)$ of $W$ between $r_0$ and $r_{|R|}$; its number of edges is the \emph{span} of $R$, its \emph{arc sum} is $S_R:=E_\alpha(\arc(R))=-E_\beta(\arc(R))$, and $\cL_R:=R\cup\arc(R)$ is the \emph{loop} of $R$.
We write $\PR(\alpha,\beta)$ for the set of pseudo-rungs.

Let $\cP$ be the countable set of finite self-avoiding dual paths, as edge sets, and $\theta_v$ the translation by $v\in\Z^2$.
A \emph{pseudo-rung class} is a map $\cC:\tS\times\tS\to2^{\cP}$ such that $\{(\alpha,\beta):P\in\cC(\alpha,\beta)\}$ is Borel for every $P\in\cP$, $\cC(\theta_v\alpha,\theta_v\beta)=\theta_v\cC(\alpha,\beta)$ for every $v$, and $\cC(\alpha,\beta)\subset\PR(\alpha,\beta)$ on $\cW$, $\cC(\alpha,\beta)=\emptyset$ off $\cW$.
Examples are $\PR$ itself, $\{R:\spn(R)\ge k\}$ and $\{R:\spn(R)\ge k,\ |R|\le\ell\}$.
Under $\M$ we write $\cC:=\cC(\alpha,\beta)$ and $E'_\cC:=\inf_{R\in\cC}E_R$.

\begin{theorem}[Pseudo-rung infimum]\label{thm:A}
Assume \Hyp.
For every pseudo-rung class $\cC$, $\M$-almost surely on $\cW$: either $\cC=\emptyset$, or $E'_\cC=0$ and the infimum is not attained.
\end{theorem}

Theorem~\ref{thm:A} and everything derived from it below is conditional on the single-wall event $\cW$, and vacuous if $\M(\cW)=0$ (see ``Scope and conditionality'' below).
The \emph{critical value} $C_b(\alpha)$ of an edge $b$ is the value of $J_b$ at which $\alpha$ changes at $b$ \cite[eq.~(15), p.~14]{NS01}, \cite[eq.~(9), p.~8]{ADNS10}, and $F^\alpha_b:=|J_b-C_b(\alpha)|$ is the \emph{flexibility} of $b$ in $\alpha$; we write $\varphi(b):=\min(F^\alpha_b,F^\beta_b)$.

\begin{corollary}\label{cor:A}
Assume \Hyp. $\M$-almost surely on $\cW$:
\begin{enumerate}[label=(\alph*),nosep]
\item the infimum of $E_R$ over all pseudo-rungs is $0$ and is not attained;
\item for every $k\ge1$, $\inf\{E_R:\spn(R)\ge k\}=0$; and there is a finite $\ell(k)$, a translation-invariant function of $(\alpha,\beta)$, such that $\inf\{E_R:\spn(R)\ge k,\ |R|\le\ell\}=0$ for every $\ell\ge\ell(k)$;
\item for every $k\ge1$ and $\varepsilon>0$ there is an arc of $W$ with at least $k$ bonds whose sum $S$ of $J_b\sigma^\alpha_b$ satisfies $|S|<\varepsilon$, and every bond $b$ of which has $F^\alpha_b<2\varepsilon$, $F^\beta_b<2\varepsilon$ and $|C_b(\alpha)-C_b(\beta)|=F^\alpha_b+F^\beta_b<2\varepsilon$;
\item the infimum over pseudo-rungs of $E_R-|S_R|=\min(E_\alpha(\cL_R),E_\beta(\cL_R))$ is $0$ and is not attained; and $\varphi(b)\le E_R-|S_R|$ for every pseudo-rung $R$ and every bond $b$ of $\cL_R$.
\end{enumerate}
\end{corollary}

Pseudo-rungs that straddle a given arc always exist, but their energies stay bounded below by the flexibilities on the arc.
Parametrise $W=(w_n)_{n\in\Z}$ on $\cW$, and let $W[w_i,w_j]$ be the subpath between $w_i$ and $w_j$.
Fix representatives of $\alpha,\beta$ and put $\tau_x:=\alpha_x\beta_x$; a pseudo-rung \emph{lies on side} $s\in\{\pm1\}$ if $\tau=s$ at both endpoints of each of its edges (every pseudo-rung lies on exactly one side, Section~\ref{sec:walls}).

\begin{proposition}[Straddling pseudo-rungs]\label{cor:straddle}
\leavevmode
\begin{enumerate}[label=(\roman*),nosep]
\item For every $(\alpha,\beta)\in\cW$, every finite arc $W[w_i,w_j]$, $i<j$, and each side $s$, there is a pseudo-rung on side $s$ with endpoints $w_m$ and $w_{m'}$, where $m<i$ and $m'>j$; in particular $\arc(R)\supsetneq W[w_i,w_j]$ and $\spn(R)\ge j-i+2$.
\item Assume \Hyp. $\M$-almost surely on $\cW$, for every finite arc $A$ of $W$, every pseudo-rung $R$ with $\arc(R)\supset A$ has $E_R\ge\max_{b\in A}\varphi(b)$; consequently the limit
\[
E_\infty:=\lim_{k\to\infty}\inf\{E_R:\ \arc(R)\supset W[w_{-k},w_k]\}
\]
exists, does not depend on the parametrisation, and satisfies $E_\infty\ge\sup_{b\in W}\varphi(b)>0$.
\end{enumerate}
\end{proposition}

\paragraph{Scope and conditionality.}
Everything in Theorem~\ref{thm:A}, Corollary~\ref{cor:A} and Proposition~\ref{cor:straddle}(ii) is conditional on $\cW$, and vacuous if $\M(\cW)=0$; nothing here bears on $\M(\cW)$.
For symmetric continuous laws with unbounded support, \cite[Thm.~1, p.~4]{NS01} states that, almost surely, either $\alpha=\beta$ or $\alpha\symdiff\beta$ is a single domain wall of positive density; Newman and Stein suspect that such walls do not occur \cite[Remark, p.~4]{NS01}.
Newman and Stein state that, for continuous symmetric couplings with all moments finite \cite[p.~3]{NS26}, every two-dimensional periodic ground metastate is supported on a single ground-state pair \cite[Thm.~6.3, p.~33]{NS26}.
For such couplings with support $\R$ and $K^\sharp=K'^\sharp$, this would give $\alpha=\beta$ $\M$-almost surely, so that $\cW$ would be null and Theorem~\ref{thm:A} vacuous.
We do not use \cite{NS26}; with \cite[Thm.~1]{NS01} alone, the single-wall scenario is not excluded.

Theorem~\ref{thm:A} is an almost sure statement for each fixed class: there are uncountably many classes and no simultaneous version is claimed; Corollary~\ref{cor:A} uses countably many classes.
The class must be a function of $(\alpha,\beta)$ alone (Remark~\ref{rem:class}).
The results concern periodic excitation measures only, since two of the inputs are transferred from tori (Remark~\ref{rem:scope}).

\paragraph{Relation to the remark of Newman and Stein.}
In \cite[Remark, p.~4]{NS01}, Newman and Stein propose two properties of a single wall, which they emphasise are not proved:
\begin{enumerate}[label=(P\arabic*),nosep]
\item pseudo-rungs that connect sections of the wall that are close in space but far apart along the wall have arbitrarily small positive energies;
\item such pseudo-rungs enclose long pieces of the wall that contain a fixed bond,
\end{enumerate}
and they note that (P1) and (P2) together would rule out single walls by an analogue of \cite[Prop.~2, p.~12]{NS01}.
Under \Hyp, Corollary~\ref{cor:A}(b) proves (P1) in the form ``span at least $k$, energy tending to $0$, length at most $\ell(k)$''.
Here $\ell(k)$ is finite for each $k$ but may grow with $k$: we do not show that pseudo-rungs of bounded length and unbounded span exist.
Hypothesis \Hyp\ neither contains nor is contained in the hypothesis of \cite[p.~2]{NS01} (symmetric, continuous, unbounded support).
We are not aware of an earlier proof of (P1).
Property (P2) stays open.
By Proposition~\ref{cor:straddle}(ii), almost surely on $\cW$ every pseudo-rung whose arc contains a fixed bond $b$ has energy at least $\varphi(b)>0$; so (P2), for pseudo-rungs whose energies tend to $0$, holds almost surely on $\cW$ if and only if $\M(\cW)=0$.

\subsection{Idea of the proof of Theorem~\ref{thm:A}}\label{sec:idea}

The proof follows the rung-lowering argument of Newman and Stein for two walls \cite[Prop.~3, pp.~12, 16--17]{NS01}, in the form given by Arguin and Damron \cite[\S4.3.3, pp.~29--37]{AD14}; compare \cite[Lemmas~4.4--4.9]{KR24}, where a single bi-infinite path is ruled out in the disordered monomer--dimer model by an argument of the same type.
Suppose that, with positive probability, a class $\cC$ is nonempty with $E'_\cC>0$.
Pick $R\in\cC$ with $E_R=E'_\cC+\delta$, $\delta>0$ small, and two wall bonds $b_1,b_4$ beyond the two ends of $\arc(R)$ with $\varphi(b_1),\varphi(b_4)>q>3\delta$.
Lowering the coupling $J_a\sigma^\alpha_a$ of the first bond $a$ of $R$ by slightly more than $\delta$ makes $E_R$ smaller than the old infimum, so that every member of $\cC$ below some rational level contains $a$.
Such a configuration has probability zero: a translation-covariant finite nonempty set of edges has probability zero (Lemma~\ref{lem:L2}), which replaces \cite[Lemma~1, pp.~15--16]{NS01}.
The modification must leave $\alpha$ and $\beta$ unchanged, which requires $F^\alpha_a,F^\beta_a>\delta$.
Three points need care.

\emph{The pocket.} For two walls, the two ends of a rung lie on different walls.
For a pseudo-rung, the loop $\cL_R=R\cup\arc(R)$ bounds a finite set whose flip costs $2(E_R+S_R)$ in $\alpha$ and $2(E_R-S_R)$ in $\beta$, and every bond of $\cL_R$ has flexibility at most $E_R+S_R$ in $\alpha$ and at most $E_R-S_R$ in $\beta$ (the pocket identity, Lemma~\ref{lem:L1}).
If $|S_R|\ge E'_\cC$, one of the two costs is at most $2\delta$, and lowering $J_a$ by more than $\delta$ would change that state.
We first tune the arc sum: moving the coupling of one arc bond changes $S_R$ but no pseudo-rung energy, because pseudo-rungs contain no wall bond.

\emph{Flexibilities near the wall.}
In \cite[p.~17]{NS01} and \cite[Lemma~4.11]{AD14} the bonds next to the wall are made super-satisfied.
We instead raise every coupling of the corridor $T$ of bonds that touch interior faces of the wall segment and of $R$, in its satisfied direction, above a margin; the corridor may contain cycles.
A deterministic finite-volume argument, transferred to the limit, bounds every flexibility on $\arc(R)\cup R$ below by $\min(\mg,\max(F_{b_1},F_{b_4}),E(\cL_R))$, where $\mg$ is the margin of the corridor (Theorem~\ref{thm:L3}).
Raising couplings in their satisfied direction changes no state and lowers no flexibility (Lemma~\ref{lem:L4}).

\emph{Resampling.}
Each modification moves finitely many couplings into configuration-dependent open intervals or half-lines.
Positivity of probability after such a move uses the product structure of the two excitation metastates (Lemma~\ref{lem:resample}) and $\supp\mu=\R$; symmetry of $\mu$ is not used.

\subsection{Half-plane critical contours}\label{sec:intro-II}

Critical droplets, the sets of edges that change when one coupling crosses its critical value, are the basic objects of the uniqueness arguments in \cite{NS01}, \cite{ADNS10} and \cite{AD14}.
For the single ground-state pair that \cite{ADNS10} identify in the half-plane we describe them: the excited states are functions of the other couplings, finite critical contours are cycles or boundary-to-boundary paths, the critical contour of an edge is soft-local and contains no other edge blocked at a vertex off that edge, finiteness of critical contours is tied to the number of ground states through a coexistence interval, and walls of zero density are invisible to horizontally invariant limits.

Let $\Hh:=\Z\times\Z_+$ with nearest-neighbour edge set $E(\Hh)$, and let the couplings be i.i.d.\ with law $\mu$, $\nu:=\mu^{\otimes E(\Hh)}$, where
\[
\Lp\qquad \mu\ \text{is symmetric},\quad \mu(\{t\})=0\ \text{for every }t,\quad \supp\mu=\R .
\]
This hypothesis lies within those of \cite{ADNS10} (a symmetric continuous law with unbounded support, p.~2) and of \cite{AD14} (a continuous law with support $\R$, p.~2); it is the setting in which we use \cite[Thm.~2.2]{ADNS10}.
The results below that involve $\alpha$, the excited states or $\Gamma_b$ rest on \cite[Thm.~2.2]{ADNS10} and take as given the points recorded in \cite[Remark~7.7]{P3} (Remark~\ref{rem:inherited}); Remark~\ref{rem:uses} records which arguments need less than \Lp.

For $V\subset\Hh$ let $\tS_V:=\{\pm1\}^V/\{\pm1\}$.
A GSP on $\Hh$ is an $\alpha\in\tS_\Hh$ with $\sum_{e\in\partial S}J_e\alpha_e>0$ for every finite nonempty $S\subset\Hh$ \cite[eq.~(4), p.~3]{ADNS10} (here $\alpha_e:=\alpha_x\alpha_y$ for $e=\langle x,y\rangle$; for atomless $\mu$ this agrees $\nu$-almost surely with the non-strict definition of Section~\ref{sec:intro-I}, since $\sum_{e\in\partial S}J_e\alpha_e=0$ forces a signed sum of couplings to vanish; in Part~\ref{part:II} we use the strict form of \cite{ADNS10}), and $G(J)$ is the set of $\sigma\in\{\pm1\}^\Hh$ with $\sum_{e\in\partial S}J_e\sigma_e\ge0$ for every finite $S$ \cite[eq.~(2), p.~3]{AD14}; $\tG(J):=G(J)/\{\pm1\}$.

The ADNS boxes are $\Lambda_n=[-n,n]\times[0,2n]$ with periodic sides and free top and bottom. We use three facts about them.
\begin{itemize}[nosep]
\item The joint law of $J$ and the GSP of $\Lambda_n$ converges, along the full sequence, to $\nu(dJ)\,\delta_{\alpha(J)}(d\alpha)$ for a Borel map $J\mapsto\alpha(J)\in\tS_\Hh$ whose value is a GSP for $\nu$-almost every $J$ \cite[Thms.~1.1--1.2, p.~4, and Thm.~2.2, p.~5]{ADNS10}.
\item The same pair is selected by antiperiodic sides and constant fixed tops and, after averaging over horizontal translates, by free sides and arbitrary fixed tops \cite[Thms.~1.5--1.7]{P3}.
\item $\alpha(\theta J)=\theta\alpha(J)$ for the horizontal shift $\theta$ \cite[Lemma~7.1]{P3}.
\end{itemize}
For an edge $b=\langle x,y\rangle$, the \emph{excited states} $\alpha^{\pm b}$ and the \emph{critical value} $C_b$ are read off from any subsequential limit $K^\#$ of the periodic excitation measures of these boxes \cite[pp.~6--8]{ADNS10}, \cite[Def.~7.3]{P3} (these are the cylinder analogues of the torus measures $K^\sharp$ of Part~\ref{part:I}; we keep the notation $K^\#$ of \cite{P3}): $\alpha^{+b}$ and $\alpha^{-b}$ are the limits of the box ground states constrained to $\alpha_x\alpha_y=+1$ and $-1$, and $\alpha(J)$ is $\alpha^{+b}$ if $J_b>C_b$ and $\alpha^{-b}$ if $J_b<C_b$ \cite[Prop.~2.5, p.~8]{ADNS10}.
The \emph{critical contour} of $b$ is the set of edges where the two excited states differ \cite[p.~8]{ADNS10}.
We write $S^x_b:=\sum_{f\ni x,f\neq b}|J_f|$, $S_b:=\min(S^x_b,S^y_b)$ \cite[eq.~(8), p.~9]{AD14}, $\widehat S_b:=S^x_b+S^y_b$, $m_M:=\mu((M,\infty))$, $J_{\neq b}:=(J_e)_{e\neq b}$, $\nu_b:=\mu^{\otimes(E(\Hh)\setminus\{b\})}$, and $J(b,t)$ for $J$ with $J_b$ replaced by $t$.
Let $\tG^{\pm b}(J_{\neq b})$ be the set of $\sigma\in\tS_\Hh$ with $\sigma_x\sigma_y=\pm1$ and $\sum_{e\in\partial S}J_e\sigma_e\ge0$ for every finite $S$ with $b\notin\partial S$ \cite[p.~10]{AD14}.
The precise setting is in Section~\ref{sec:setting-II}.

\begin{proposition}[Excited states are functions of the other couplings]\label{prop:A}
Assume \Lp\ and fix an edge $b=\langle x,y\rangle$.
There are Borel maps $A^{\pm b}:\R^{E(\Hh)\setminus\{b\}}\to\tS_\Hh$, defined from $\alpha$ alone and unchanged $\nu_b$-almost everywhere when $\alpha$ is changed on a $\nu$-null set, and a Borel map $\widehat C_b$ on $\R^{E(\Hh)\setminus\{b\}}$, such that for every $K^\#$:
\begin{enumerate}[label=(\roman*),nosep]
\item $K^\#$-almost surely, $\alpha^{\pm b}=A^{\pm b}(J_{\neq b})$, $C_b=\widehat C_b(J_{\neq b})$, $|C_b|\le S_b\le\widehat S_b$, $J_b\neq C_b$, and $J_b$ is independent of $(J_{\neq b},\alpha^{+b},\alpha^{-b},C_b)$;
\item $\nu$-almost surely, $\alpha(J)=A^{+b}(J_{\neq b})$ if $J_b>\widehat C_b(J_{\neq b})$ and $\alpha(J)=A^{-b}(J_{\neq b})$ if $J_b<\widehat C_b(J_{\neq b})$; in particular $\alpha(J)=A^{+b}$ if $J_b>S_b$ and $\alpha(J)=A^{-b}$ if $J_b<-S_b$;
\item $\nu_b$-almost surely, $A^{\pm b}_b=\pm1$, $A^{\pm b}\in\tG^{\pm b}(J_{\neq b})$, and $\sum_{e\in\partial S}J_eA^{\pm b}_e>0$ for every finite nonempty $S$ with $S\cap\{x,y\}=\emptyset$; so the critical contour $\Gamma_b:=A^{+b}\symdiff A^{-b}$ is a Borel function of $J_{\neq b}$ and contains $b$;
\item the joint laws of $J$ and of the excited states and GSP of $\Lambda_n$ converge in finite-dimensional distributions, along the full sequence, to the law of $(J,A^{+b}(J_{\neq b}),A^{-b}(J_{\neq b}),\alpha(J))$, and for every finite $U\subset\Hh$ the probability that the box excited state $\alpha^{\pm b}_n$ differs from $A^{\pm b}(J_{\neq b})$ on $U$ tends to $0$;
\item $\Gamma_b$ is $\nu_b$-almost surely finite for every edge $b$ if and only if, for every finite $F\subset E(\Hh)$, with $J\sim\nu$ and an independent $J'_F\sim\mu^{\otimes F}$, the set $\alpha(J)\symdiff\alpha(J_{E(\Hh)\setminus F},J'_F)$ is almost surely finite.
\end{enumerate}
\end{proposition}

To describe $\Gamma_b$ we view it as a set of dual edges of the dual half-plane $\Hh^*$, whose vertices are the plaquette centres $p_{x,y}=(x+\frac12,y+\frac12)$ and the points $X^*:=\{(x+\frac12,-\frac12):x\in\Z\}$ below the bottom row \cite[p.~3]{ADNS10}.
Let $\Gamma_{n,b}$ be the set of edges of the cylinder $\Lambda_n$ where the two constrained box ground states differ, $R_k$ the $k$-th row of horizontal edges, and $Q_b$ the component of $b$ in $\Gamma_b$.

\begin{proposition}[Shape of critical contours]\label{prop:B}
Assume \Lp\ and fix $b$.
For every finite $F\subset E(\Hh)$, $\Pp(\Gamma_{n,b}\cap F\neq\Gamma_b\cap F)\to0$.
Moreover, $\nu$-almost surely:
\begin{enumerate}[label=(\alph*),nosep]
\item every plaquette vertex has degree $0$ or $2$ in $\Gamma_b$, and $|\Gamma_b\cap R_0|\le2$;
\item if $Q_b$ is finite, then $\Gamma_b=Q_b$, which is either a simple cycle of plaquette vertices or a simple path between two distinct points of $X^*$ whose other vertices are plaquette vertices; and $\Pp(\Gamma_b\text{ finite},\ \Gamma_{n,b}\neq\Gamma_b)\to0$;
\item if $Q_b$ is infinite, every component of $\Gamma_b$ is a ray starting at a point of $X^*$ or a doubly infinite simple path, and there are at most two rays;
\item with $D_n$ the largest graph distance in the cylinder between $b$ and an edge of $\Gamma_{n,b}$, the sequence $(D_n)$ is tight if and only if $\Gamma_b$ is $\nu$-almost surely finite.
\end{enumerate}
\end{proposition}

\begin{proposition}[Soft locality]\label{prop:C}
Assume \Lp. Let $U\subset\Hh$ be finite, $E(U)$ the set of edges with both endpoints in $U$, $U+t$ its horizontal translate, $\varepsilon>0$, and $b_t:=\theta^tb$.
\begin{enumerate}[label=(\roman*),nosep]
\item There is a finite $E_*\subset E(\Hh)$ such that for every $t\in\Z$, every edge $b\notin E_*+t$ and every $M>0$,
\[
\Pp\big(\Gamma_b\cap E(U+t)\neq\emptyset\big)\le\varepsilon/m_M^2+6\mu(|J|>M/6).
\]
\item There are a finite $E_*$ and $N$ such that for $n\ge N$, every edge $b\notin E_*$ of the cylinder $\Lambda_n$ (at any height, wrap edges included) and every $M>0$, $\Pp(\Gamma_{n,b}\cap E(U)\neq\emptyset)\le2\varepsilon/m_M^2+6\mu(|J|>M/6)$.
\item For every $k\ge0$, $\E|\Gamma_b\cap\{\text{horizontal and vertical edges at height }k\text{ with }|x|\le N\}|=o(N)$.
\item As $|t|\to\infty$, for every finite set of coordinates, the law of $(J,A^{+b_t},A^{-b_t})$ converges in total variation to the law of $(J,\alpha(J),\alpha(J))$; hence under every $K^\#$ the laws of $(J,\alpha^{+b_t},\alpha^{-b_t})$ converge in finite-dimensional distributions to the law of $(J,\alpha(J),\alpha(J))$, without Ces\`aro averaging, and so do their horizontal Ces\`aro averages.
\end{enumerate}
\end{proposition}

Item (ii) holds for a fixed window $U$; it is not stated uniformly over translates of $U$.
Item (iv) says that averaging translates of a single critical pair cannot produce a horizontally invariant measure carried by two distinct ground states.

An edge $e$ is \emph{blocked at} its endpoint $v$ if $|J_e|>\sum_{f\ni v,f\neq e}|J_f|$.

\begin{proposition}[Blocking]\label{prop:D}
\leavevmode
\begin{enumerate}[label=(D\arabic*),nosep]
\item For every $J$ and all $\sigma,\sigma'\in G(J)$, every edge $e$ blocked at one of its endpoints satisfies $\sigma_e=\sigma'_e=\sgn J_e$. Under \Lp, $\nu$-almost surely, for every edge $b=\langle x,y\rangle$, no edge $e\neq b$ blocked at an endpoint $v\notin\{x,y\}$ lies in $\Gamma_b$.
\item If $\supp\mu$ is unbounded ($\mu$ need not be symmetric or atomless), then $\nu$-almost surely, simultaneously for all $\sigma,\sigma'\in G(J)$, every infinite component of $\sigma\symdiff\sigma'$ lies in no horizontal and no vertical strip. Under \Lp, $\nu$-almost surely, for every $b$, every infinite component of $\Gamma_b$ lies in no horizontal and no vertical strip.
\end{enumerate}
\end{proposition}

With Proposition~\ref{prop:B}(c): if $\Gamma_b$ is infinite, each of its components is an infinite simple path, unbounded horizontally and vertically.

For $\sigma\in\tG^{+b}\cup\tG^{-b}$ let $I(\sigma):=\inf\{\sum_{e\in\partial A\setminus\{b\}}J_e\sigma_e:\ A\text{ finite},\ b\in\partial A\}$, and, following \cite[Lemma~2.6, eq.~(6), p.~8]{AD14},
\[
c^+_b:=-I(A^{+b}),\qquad c^-_b:=I(A^{-b}) .
\]

\begin{proposition}[Coexistence interval]\label{prop:E}
Assume \Lp\ and fix $b$. Then $c^\pm_b$ are $\nu_b$-almost surely finite Borel functions of $J_{\neq b}$, and:
\begin{enumerate}[label=(\alph*),nosep]
\item $\nu_b$-almost surely, for every $t\in\R$: $A^{+b}\in\tG(J(b,t))$ if and only if $t\ge c^+_b$, and $A^{-b}\in\tG(J(b,t))$ if and only if $t\le c^-_b$;
\item $c^+_b\le\widehat C_b\le c^-_b$ $\nu_b$-almost surely;
\item $\nu$-almost surely on $\{\Gamma_b\text{ finite}\}$, $c^+_b=\widehat C_b=c^-_b=-\sum_{e\in\partial D\setminus\{b\}}J_eA^{+b}_e$, where $D$ is the finite set on which suitable representatives of $A^{+b}$ and $A^{-b}$ differ, so that $\partial D=\Gamma_b$;
\item if $\Pp(c^-_b>c^+_b)>0$ for some $b$, then $|G(J)|=\infty$ $\nu$-almost surely, and $\Gamma_b$ is infinite $\nu$-almost surely on $\{c^-_b>c^+_b\}$;
\item if $|G(J)|=2$ $\nu$-almost surely, then $c^+_b=\widehat C_b=c^-_b$ $\nu_b$-almost surely for every $b$.
\end{enumerate}
\end{proposition}

So both excited states are ground states exactly when $J_b\in[c^+_b,c^-_b]$, an interval containing the critical value; compare \cite[p.~8]{ADNS10}, where it is noted that the two excited states might simultaneously be GSPs.
Intervals of values of one coupling on which a given configuration stays a ground state also appear in \cite[Cor.~2.9, p.~11, and the proof of Lemma~3.8, p.~18]{AD14}.
Part (d) uses \cite[Thm.~1.1]{AD14}; part (e) does not.

The last result concerns which walls a translation-invariant probability measure can see.
Let $s:\R^{E(\Hh)}\to\tS_\Hh$ be Borel with $s(J)\in\tG(J)$ for $\nu$-almost every $J$, let $P_x$ be the law of $(J,\theta^{-x}s(\theta^xJ))$, $Q_N:=N^{-1}\sum_{x=0}^{N-1}P_x$, and let $\Pi$ be a weak limit of $Q_{N_k}$ along some $N_k\to\infty$ (such limits exist).

\begin{proposition}[What invariant measures see]\label{prop:G}
Assume \Lp. Then $\Pi$ is $\theta$-invariant, has $J$-marginal $\nu$, and gives mass $1$ to $\{(J,\sigma):\sigma\in\tG(J)\}$; and for every connected finite $U\subset\Hh$, with $\mathcal V:=s\symdiff\alpha$,
\[
\Pi\big(\sigma|_U\neq\alpha(J)|_U\big)=\lim_{k\to\infty}\frac1{N_k}\sum_{x=0}^{N_k-1}\nu\big(\mathcal V\cap E(U+x)\neq\emptyset\big),
\]
the limit on the right existing.
Consequently, with $B_h[0,N)$ the set of edges whose endpoints have heights at most $h$ and horizontal coordinates in $[0,N)$, $\Pi=\nu(dJ)\,\delta_{\alpha(J)}(d\sigma)$ if and only if $N_k^{-1}\E|\mathcal V\cap B_h[0,N_k)|\to0$ for every $h\ge0$.
In particular, walls of $s$ against $\alpha$ that meet each fixed row band in $o(N)$ edges per length $N$ in expectation are invisible to every such $\Pi$.
\end{proposition}

Compare \cite[Lemma~3.1, p.~14]{ADNS10}: under a horizontally invariant measure, almost surely a horizontally translated event occurs either for no translate or for a set of translates of positive density.

\subsection{Super-satisfaction on walls}\label{sec:intro-III}

An edge $d$ is \emph{super-satisfied with witness} $x$ if $x$ is an endpoint of $d$ and
\[
|J_d|>S^x_d:=\sum_{e\ni x,\ e\neq d}|J_e|
\]
\cite[eq.~(12), p.~12]{AD14}.
If $x$ is not an endpoint of an edge $f$, then no critical droplet of $f$ in a ground state has $d$ on its boundary \cite[Cor.~2.10, p.~12]{AD14}; this is how super-satisfied edges are used to steer critical droplets.

\begin{proposition}[No super-satisfied cycles or bridges]\label{prop:cycle}
Let $J$ be any coupling configuration on a graph.
\begin{enumerate}[label=(\alph*),nosep]
\item Not every edge of a finite cycle is super-satisfied (with any witnesses).
\item If $b=\{u,v\}$ is an edge and $Q$ is a path from $u$ to $v$ not containing $b$, then not every edge of $Q$ is super-satisfied with a witness outside $\{u,v\}$.
\end{enumerate}
\end{proposition}

In the proof of \cite[Prop.~4.10, pp.~30--33]{AD14}, the edges $f_1,\dots,f_n$ next to a piece $D$ of a domain wall are super-satisfied in a suitable order, with $f$ the first edge of a rung (Section~\ref{sec:AD}).
The edges $f,f_1,\dots,f_n$ listed in \cite[p.~33]{AD14} (AIHP p.~53) need not form an acyclic graph: if $D$ passes through the seven faces around a face $Q$ (Example~\ref{ex:cycle}), the four edges of $Q$ belong to this graph, and then the event in \cite[eq.~(41)]{AD14} (eq.~(42) in AIHP) is empty by Proposition~\ref{prop:cycle}(a).
The following repair super-satisfies a spanning forest of the $f_i$ instead.

\begin{proposition}[Spanning-forest repair]\label{prop:forest}
In the setting of \cite[proof of Prop.~4.10]{AD14} (recalled in Section~\ref{sec:AD}), let $U:=\{f_1,\dots,f_n\}$ and let $B\subset U$ be a spanning forest of the graph $(V(U),U)$. Then:
\begin{enumerate}[label=(R\arabic*),nosep]
\item every finite $A$ with $f\in\partial A$ and $\partial A\cap U=\emptyset$ has $e_1\in\partial A$ or $e_2\in\partial A$;
\item every finite $A$ with $f\in\partial A$ and $\partial A\cap B=\emptyset$ also has $\partial A\cap U=\emptyset$, hence $e_1$ or $e_2$ in $\partial A$;
\item $B\cup\{f\}$ is acyclic;
\item $B$ can be listed as $d_1,\dots,d_m$ with endpoints $x(d_i)$ such that $x(d_i)$ is not an endpoint of $f$ nor of any $d_j$ with $j>i$;
\item the conclusion of \cite[Lemma~4.11]{AD14} holds with $B$ and the witnesses $x(d_i)$ in place of $U$ and the witnesses there, and the rest of the proof of \cite[Prop.~4.10]{AD14} goes through with $B$ in place of $U$.
\end{enumerate}
\end{proposition}

Super-satisfaction is also limited when the coupling magnitudes are bounded away from $0$ and $\infty$.

\begin{proposition}[Exit chains]\label{prop:chain}
On $\Z^2$, let $n\ge1$ and $u_k:=\{(k,1),(k+1,1)\}$ for $0\le k\le n-1$.
Suppose that every edge at the vertices $(k,1)$, $0\le k\le n$, has $|J|\in[m,M]$ with $m>0$, and that $u_0,\dots,u_{n-1}$ are all super-satisfied (with any witnesses).
Then $M>(n+1)m$ (so $M>nm$).
\end{proposition}

If a wall runs straight between rows $0$ and $1$, the $u_k$ are the edges above it that a super-satisfaction step must handle (Remark~\ref{rem:chain-reading}); so for laws whose support is contained in $[-M,-m]\cup[m,M]$ the method needs straight stretches shorter than about $2M/m$.
This is a limit of the method, not a statement about any theorem proved with it.
Rigidity of a local pattern can, however, be forced at a bounded ratio by a block argument.

\begin{theorem}[A rigid $3\times3$ block]\label{thm:block}
Let $Q:=\{0,1,2\}^2\subset\Z^2$, with its $12$ internal edges and its $12$ outgoing edges.
Let $m,\eta\ge0$ and $M>\frac53m+\frac83\eta$.
Suppose there is $\tau\in\{\pm1\}^Q$ with $J_{xy}\tau_x\tau_y\in[M-\eta,M]$ for every internal edge $\{x,y\}$, and $|J_e|\le m+\eta$ for every outgoing edge $e$.
Then every $\sigma$ with $\sum_{e\in\partial S}J_e\sigma_e\ge0$ for all $S\subset Q$ has $\sigma_x\tau_x$ constant on $Q$; in particular this holds for every infinite-volume ground state and for every ground state of a finite box containing $Q$ and the endpoints of its outgoing edges, under any boundary condition, whatever the couplings outside $Q$.
For $\eta=0$ the constant $5/3$ cannot be lowered for this block.
\end{theorem}

We have not determined which block shape gives the smallest constant.
Local patterns forced by a window of coupling magnitudes appear in \cite[Prop.~2.1, p.~5, and Prop.~3.3, p.~7]{AH19}, and on strips in \cite[Lemmas~2.4--2.5]{P2}.
Finally, we record that \cite[Lemma~4.2]{AD14} holds for every coupling law without atoms (Lemma~\ref{lem:F}).

\paragraph{Organisation.}
Part~I (Sections~\ref{sec:setting-I}--\ref{sec:cor-proofs}) proves Theorem~\ref{thm:A}, Corollary~\ref{cor:A} and Proposition~\ref{cor:straddle}; the measure-theoretic properties of excitation measures on tori are proved in Appendix~\ref{app:tori} and the lattice topology in Appendix~\ref{app:topology}.
Part~II (Sections~\ref{sec:setting-II}--\ref{sec:G}) proves Propositions~\ref{prop:A}--\ref{prop:G}, with two auxiliary lemmas in Appendix~\ref{app:hp}.
Part~III (Sections~\ref{sec:ss}--\ref{sec:F}) proves Propositions~\ref{prop:cycle}--\ref{prop:chain}, Theorem~\ref{thm:block} and Lemma~\ref{lem:F}.
Part~\ref{part:I} assumes \Hyp\ on $\Z^2$; Part~\ref{part:II} assumes \Lp\ on $\Hh$.
In Part~\ref{part:III}, Propositions~\ref{prop:cycle} and~\ref{prop:chain} and Theorem~\ref{thm:block} are deterministic statements about a fixed coupling configuration; Proposition~\ref{prop:forest} lives inside the proof of \cite[Prop.~4.10]{AD14} under its hypotheses (a continuous law with support $\R$ on $\Hh$, with $|G(J)|<\infty$ assumed for contradiction); Lemma~\ref{lem:F} assumes only that $\mu$ is atomless and $|G(J)|<\infty$ almost surely.
After this introduction the three parts can be read independently.

\part{Pseudo-rungs on a single wall}\label{part:I}

\section{Setting on \texorpdfstring{$\Z^2$}{Z2}}\label{sec:setting-I}

Throughout Part~I we assume \Hyp. We say where its two halves enter: atomlessness gives almost sure uniqueness of finite-volume minimisers (Lemma~\ref{lem:fv}), strict ground-state inequalities (Proposition~\ref{prop:X}), positivity of flexibilities (Lemma~\ref{lem:box}) and distinct pseudo-rung energies (Lemma~\ref{lem:N}); $\supp\mu=\R$ enters only in Steps~2--4 of Section~\ref{sec:proofA}, to give positive mass to configuration-dependent open half-lines and intervals.

\subsection{Lattice, dual lattice, cuts}

Let $V:=\Z^2$ and $E$ its set of nearest-neighbour edges.
For $A\subset V$, $E(A)$ is the set of edges with both endpoints in $A$ and $\partial A$ the set of edges with exactly one endpoint in $A$; $A$ is \emph{connected} if the graph $(A,E(A))$ is.

The dual lattice is $V^*:=\Z^2+(\frac12,\frac12)$.
A dual vertex $p$ is identified with the closed unit square (face) centred at $p$; its four sides are edges of $\Z^2$ and form the set $\partial p\subset E$, a $4$-cycle of $\Z^2$.
Every edge $e$ is a side of exactly two faces, and the dual edge $e^*$ joins them; we identify $e$ with $e^*$ and call it a \emph{bond}.
So the bonds at a dual vertex $p$ are exactly $\partial p$, and two dual vertices are adjacent if and only if their faces share a side; the dual graph is a copy of $\Z^2$, hence simple.
A \emph{dual path} is a finite or infinite sequence of dual vertices in which consecutive ones are adjacent; it is \emph{self-avoiding} if its vertices are distinct.
A finite self-avoiding dual path with at least one edge is identified with its edge set, which determines it up to reversal.
A \emph{dual cycle} is a closed dual path with at least three edges whose vertices are distinct except that the first equals the last.
Since a cut meets every cycle in an even number of edges,
\begin{equation}\label{eq:parity}
|\partial S\cap\partial p|\ \text{is even for every } S\subset V \text{ and every dual vertex } p.
\end{equation}

\begin{lemma}[Lattice topology]\label{lem:J}
\leavevmode
\begin{enumerate}[label=(J\arabic*),nosep]
\item Let $C\subset E$ be finite with $|C\cap\partial p|$ even for every dual vertex $p$. Then $C=\partial U$ for a finite $U\subset V$ contained in the smallest box containing all endpoints of edges of $C$. In particular every dual cycle equals $\partial U$ for some finite nonempty $U$.
\item If $S\subset V$ is finite and nonempty and $S$ and $V\setminus S$ are both connected, then $\partial S$ is the edge set of a dual cycle.
\item Let $P\subset V$ be finite. Then $V\setminus P$ has exactly one infinite connected component $Q$, $\bar P:=V\setminus Q$ is finite, every edge of $\partial\bar P$ joins a vertex of $P$ to a vertex of $Q$, and if $P$ is nonempty and connected, then $\bar P$ and $Q$ are connected.
\end{enumerate}
\end{lemma}

The proof is elementary and is given in Appendix~\ref{app:topology}.

\subsection{States}

Let $\tS:=\{\pm1\}^V/\{\pm1\}$.
We identify $\alpha\in\tS$ with its bond variables $\sigma^\alpha_e:=\alpha_x\alpha_y$, $e=\{x,y\}$; the map $\alpha\mapsto\sigma^\alpha$ is a homeomorphism onto the closed set of $\sigma\in\{\pm1\}^E$ whose product around every face is $1$, and this gives $\tS$ a compact metrisable topology.
For finite $C\subset E$, $E_\alpha(C):=\sum_{e\in C}J_e\sigma^\alpha_e$; flipping the spins of a finite set $S$ changes the energy by $2E_\alpha(\partial S)$, and $\alpha$ is a GSP if $E_\alpha(\partial S)\ge0$ for every finite $S$ \cite[eq.~(9), p.~8]{NS01}.

For $A\subset V$, $\tS_A:=\{\pm1\}^A/\{\pm1\}$ and $\alpha|_A\in\tS_A$ is the restriction.
For $\eta\in\tS_A$ and $e=\{x,y\}\in E(A)$, $\eta_e:=\eta_x\eta_y$, and $H_A(\eta):=-\sum_{e\in E(A)}J_e\eta_e$.
For an edge $e=\{x,y\}$ we write $\tS_{\{x,y\}}=\{+e,-e\}$ according to $\eta_x\eta_y=\pm1$.

Translations $\theta_v$, $v\in\Z^2$, act on couplings by $(\theta_vJ)_{e+v}:=J_e$, on spins by $(\theta_v\alpha)_{x+v}:=\alpha_x$, and on vertex sets, edge sets and paths by adding $v$; $E$ has two $\theta$-orbits, the horizontal and the vertical edges.

\subsection{Tori and excitation measures}\label{sec:tori}

For $L\ge3$ let $B_L:=\{-\lfloor L/2\rfloor,\dots,L-1-\lfloor L/2\rfloor\}^2\subset V$ and let $\mathbb T_L$ be the torus graph on $B_L$, with edges $\{x,x\oplus e_i\}$, where $\oplus$ is addition modulo $L$ with representatives in $B_L$.
A torus edge $\{x,x\oplus e_i\}$ carries the coupling of the edge $\{x,x+e_i\}$ of $\Z^2$, so the torus couplings are i.i.d.\ $\mu$, and $H_L(s):=-\sum_{\{x,y\}}J_{xy}s_xs_y$, the sum over torus edges.
For finite $F\subset V$ we write $L\ge L(F)$ if every vertex within $\ell^\infty$-distance $3$ of $F$ lies in $B_L$ at $\ell^\infty$-distance at least $2$ from $V\setminus B_L$; then the edges, faces and cuts of sets near $F$ are the same in $\mathbb T_L$ and in $\Z^2$.
For a torus configuration $s$ and a set $C$ of torus edges, $E^L_s(C):=\sum_{\{x,y\}\in C}J_{xy}s_xs_y$; torus cuts are also written $\partial S$.

\emph{Finite-volume excitation data} \cite[\S3, pp.~6--7]{NS01}, \cite[eqs.~(6)--(8), pp.~6--7]{ADNS10}.
Let $A\subset V$ be finite with $L\ge L(A)$ and $\eta\in\tS_A$.
Let $s^{A,\eta}$ be a minimiser of $H_L$ over $\{s\in\{\pm1\}^{B_L}:s|_A\in\{\eta,-\eta\}\}$, normalised by $s_0=+1$, and let $\alpha^{A,\eta}_L\in\tS$ be the class of $s^{A,\eta}$ extended by $+1$ to $V\setminus B_L$.
Put
\[
\Delta^L_A(\eta,\eta'):=\big[H_L(s^{A,\eta})-H_A(\eta)\big]-\big[H_L(s^{A,\eta'})-H_A(\eta')\big],\qquad
\Phi^L_A(\eta,\eta'):=\Delta^L_A(\eta,\eta')+H_A(\eta)-H_A(\eta').
\]
For $L<L(A)$ we use fixed defaults (the all-plus class and $\Delta:=0$).
The empty set is included: $\tS_\emptyset$ is a point, and $\alpha_L:=\alpha^\emptyset_L$ is the torus ground state.
Let $\xi^L:=(\alpha^{A,\eta}_L,\Delta^L_A(\eta,\eta'))_{A\text{ finite};\ \eta,\eta'\in\tS_A}$, a point of the Polish space $X:=\prod_A(\tS^{\tS_A}\times\R^{\tS_A\times\tS_A})$, and let $\xi_A$ denote the $A$-block.
Let $K^\sharp_L:=\Law(J,\xi^L)$ on $\R^E\times X$ with $J\sim\nu$, and for $e=\{x,y\}$ let $C^L_e:=\frac12\Delta^L_{\{x,y\}}(+e,-e)$.
Translations act on data by $(\theta_v\xi)^{A+v,\theta_v\eta}:=\theta_v(\alpha^{A,\eta})$ and $\Delta^{\theta_v\xi}_{A+v}(\theta_v\eta,\theta_v\eta'):=\Delta_A(\eta,\eta')$.

\begin{lemma}[Finite volume]\label{lem:fv}
Fix a finite $A\subset V$ and $L\ge L(A)$. For $\nu$-almost every $J$:
\begin{enumerate}[label=(\alph*),nosep]
\item every minimisation of $H_L$ over a nonempty set of the form $\{s|_{A'}\in\{\eta,-\eta\}\}$, $A'\subset B_L$, has a unique minimiser up to global flip;
\item $\alpha^{A,\eta}_L|_A=\eta$; $\Delta^L_A$ is a cocycle; $\xi^L_A$ is a function of $(J_e)_{e\notin E(A)}$; for $B\subset A$ and $\eta_B,\eta'_B\in\tS_B$, if $\eta^*$ (resp.\ $\eta'^*$) is the unique minimiser of $\Phi^L_A(\cdot,\eta_{\mathrm{ref}})$ over the extensions of $\eta_B$ (resp.\ $\eta'_B$), then $\alpha^{B,\eta_B}_L=\alpha^{A,\eta^*}_L$ and $\Phi^L_B(\eta_B,\eta'_B)=\Phi^L_A(\eta^*,\eta'^*)$; and $E_{\alpha_L}(\partial S)\ge0$ for every finite $S$ with $L\ge L(S)$;
\item for $e=\{x,y\}$ with $L\ge L(\{x,y\})$, if $s$ is the torus ground state and $\sigma$ its bond variables, then $\sigma_e=\sgn(J_e-C^L_e)$ and $|J_e-C^L_e|=f^L_e$, where $f^L_e:=\min\{E^L_s(\partial S):S\subset B_L,\ e\in\partial S\}$ is the torus flexibility;
\item $|\Delta^L_A(\eta,\eta')|\le2\sum_{e\in\partial A}|J_e|$.
\end{enumerate}
\end{lemma}

\begin{lemma}[Limits]\label{lem:limits}
The family $(K^\sharp_L)_{L\ge3}$ is tight, every sequence $L_n\to\infty$ has a subsequence along which $K^\sharp_{L_n}$ converges weakly, and every limit has $J$-marginal $\nu$ and is $\theta_v$-invariant for every $v\in\Z^2$.
\end{lemma}

The invariance is attributed to the periodic boundary conditions in \cite[pp.~8, 13]{NS01}.

\begin{definition}\label{def:pem}
A \emph{periodic excitation measure} is a limit $K^\sharp$ as in Lemma~\ref{lem:limits}.
Its regular conditional law $\kappa^\sharp_J$ of $\xi$ given $J$ is the \emph{periodic excitation metastate}, $\alpha:=\alpha^\emptyset\in\tS$ is the GSP carried by $\xi$ \cite[pp.~6--7]{NS01}, \cite[p.~7]{ADNS10}, and for $e=\{x,y\}$ the critical value and the flexibility are
\[
C_e(\alpha):=\tfrac12\Delta_{\{x,y\}}(+e,-e),\qquad F^\alpha_e:=|J_e-C_e(\alpha)|
\]
\cite[eq.~(15), p.~14]{NS01}, \cite[eq.~(9), p.~8]{ADNS10}. We write $\Phi_A(\eta,\eta'):=\Delta_A(\eta,\eta')+H_A(\eta)-H_A(\eta')$.
\end{definition}

\begin{lemma}[Transfer]\label{lem:transfer}
Let $K^\sharp=\lim_nK^\sharp_{L_n}$. If $C\subset\R^E\times X$ is closed and $K^\sharp_{L_n}(C)=1$ for all large $n$, then $K^\sharp(C)=1$. If $O$ is open and $K^\sharp_{L_n}(O)=0$ for all large $n$, then $K^\sharp(O)=0$.
\end{lemma}

\begin{proof}
By the portmanteau theorem, $K^\sharp(C)\ge\limsup_nK^\sharp_{L_n}(C)$ and $K^\sharp(O)\le\liminf_nK^\sharp_{L_n}(O)$.
\end{proof}

A relation among finitely many coordinates (finitely many couplings, $\Delta$'s and bond variables $\sigma^{\alpha^{A,\eta}}_e$, all continuous functions on $\R^E\times X$) is a closed set if it is defined by non-strict inequalities and equalities of continuous functions.

\begin{proposition}[Properties of excitation measures]\label{prop:X}
Let $K^\sharp$ be a periodic excitation measure. $K^\sharp$-almost surely:
\begin{enumerate}[label=(X\arabic*),nosep]
\item $\alpha^{A,\eta}|_A=\eta$ for all finite $A$ and all $\eta$;
\item $\Delta_A(\eta,\eta')+\Delta_A(\eta',\eta'')=\Delta_A(\eta,\eta'')$ for all $A,\eta,\eta',\eta''$; hence $\Phi_A$ is a cocycle too;
\item for every finite $A$, under $K^\sharp$ the family $(J_e)_{e\in E(A)}$ has law $\mu^{\otimes E(A)}$ and is independent of $((J_e)_{e\notin E(A)},\xi_A)$;
\item for every finite \emph{connected} $A$: (a) for each $\eta'$, the map $\eta\mapsto\Phi_A(\eta,\eta')$ is injective on $\tS_A$; (b) for $B\subset A$ and $\eta_B,\eta'_B\in\tS_B$, if $\eta^*,\eta'^*$ are the (unique) minimisers of $\Phi_A(\cdot,\eta_{\mathrm{ref}})$ over the extensions of $\eta_B,\eta'_B$, then $\alpha^{B,\eta_B}=\alpha^{A,\eta^*}$ and $\Phi_B(\eta_B,\eta'_B)=\Phi_A(\eta^*,\eta'^*)$;
\item $\alpha$ is a GSP, and $E_\alpha(\partial S)>0$ for every finite nonempty $S\subset V$.
\end{enumerate}
\end{proposition}

These are the forms of \cite[Lemma~2.4, items~1--4, pp.~7--8, and Prop.~2.5, p.~8]{ADNS10} used here; the proofs are in Appendix~\ref{app:tori}.
Item~(X4) involves minimisers, which is not a closed relation; we prove its limit form for connected $A$ through almost sure uniqueness of the minimisers, and that is all we use.

\begin{lemma}[Box calculus]\label{lem:box}
Let $K^\sharp$ be a periodic excitation measure, $\Lambda\subset V$ finite and connected, and $\Psi_\Lambda(\eta):=\Phi_\Lambda(\eta,\alpha|_\Lambda)$. $K^\sharp$-almost surely:
\begin{enumerate}[label=(\alph*),nosep]
\item $\Psi_\Lambda(\alpha|_\Lambda)=0<\Psi_\Lambda(\eta)$ for every $\eta\neq\alpha|_\Lambda$, and $\alpha=\alpha^{\Lambda,\alpha|_\Lambda}$;
\item for every $e\in E(\Lambda)$, $\sigma^\alpha_e=\sgn(J_e-C_e(\alpha))$ and $2F^\alpha_e=\min\{\Psi_\Lambda(\eta):\eta_e\neq\sigma^\alpha_e\}>0$.
\end{enumerate}
In particular $F^\alpha_e>0$ almost surely for every edge $e$ \cite[Prop.~4, p.~14]{NS01}.
\end{lemma}

Part~(b) is the stability criterion of \cite[Prop.~2.5, p.~8]{ADNS10}; the proof (Appendix~\ref{app:tori}) is the box calculus of \cite[Lemma~2.4]{ADNS10} and \cite[eqs.~(7)--(8), p.~7]{NS01}.

\subsection{The coupled measure}\label{sec:M}

Let $\Omega:=\R^E\times X\times X$ with points $(J,\xi,\xi')$ and $\M$ as in Section~\ref{sec:intro-I}.
Let $\beta:=\alpha^\emptyset(\xi')$, and define $C_e(\beta)$ and $F^\beta_e$ from $\xi'$ as in Definition~\ref{def:pem}; $\varphi(e):=\min(F^\alpha_e,F^\beta_e)$.

\begin{lemma}[The coupled measure]\label{lem:M}
\leavevmode
\begin{enumerate}[label=(\alph*),nosep]
\item $\M$ is $\theta_v$-invariant for every $v\in\Z^2$ \textup{(}also stated in \cite[p.~10]{NS01}\textup{)}.
\item Under $\M$ the law of $(J,\xi)$ is $K^\sharp$ and the law of $(J,\xi')$ is $K'^\sharp$; so every $K^\sharp$-almost sure property of $(J,\xi)$ and every $K'^\sharp$-almost sure property of $(J,\xi')$ holds $\M$-almost surely.
\item \textup{(Product structure.)} Let $\Lambda\subset V$ be finite and $D\subset E(\Lambda)$. Under $\M$, $J_D:=(J_e)_{e\in D}$ has law $\mu^{\otimes D}$ and is independent of $Y:=((J_e)_{e\notin D},\xi_\Lambda,\xi'_\Lambda)$.
\end{enumerate}
\end{lemma}

The proof is in Appendix~\ref{app:tori}.

\subsection{Walls, sides, pseudo-rungs and classes}\label{sec:walls}

Recall $W=\{e:\sigma^\alpha_e\neq\sigma^\beta_e\}$ and $\cW=\{W$ is a single bi-infinite self-avoiding dual path$\}$, i.e.\ the graph formed by $W$ and its dual vertices is connected, $2$-regular and infinite; each condition is a countable combination of finite-dimensional events, so $\cW$ is measurable.
On $\cW$ fix a parametrisation $W=(w_n)_{n\in\Z}$; all definitions below are invariant under shifts and reversals of it.
\emph{$W$-edge $n$} is $\{w_n,w_{n+1}\}$ and $g_n$ denotes its primal edge.
Since the $w_n$ are distinct lattice points, $|w_n|\to\infty$ as $|n|\to\infty$; exactly two $W$-edges, $n-1$ and $n$, meet at $w_n$; for distinct $W$-vertices $u=w_m$, $u'=w_{m'}$, $W[u,u']$ is the subpath between them and has $|m-m'|$ edges; and removing one $W$-edge, or a finite subpath, from $W$ leaves two infinite rays, one in each \emph{end} of $W$.

\emph{Sides.} Fix representatives of $\alpha,\beta$ and put $\tau_x:=\alpha_x\beta_x$, so that $e=\{x,y\}\in W$ if and only if $\tau_x\neq\tau_y$.
Let $X_\pm:=\{x:\tau_x=\pm1\}$ (changing a representative swaps $X_+$ and $X_-$).
Each $g_n$ has one endpoint $x^+_n\in X_+$ and one endpoint $x^-_n\in X_-$.

\emph{Pseudo-rungs.} These were defined in Section~\ref{sec:intro-I}.
The clause ``no edge of $R$ is a $W$-edge'' follows from the condition on interior vertices when $|R|\ge2$; when $|R|=1$ it excludes the $W$-edges themselves, and it is needed in Step~3 of Section~\ref{sec:proofA}, which changes a coupling of $W$ and relies on no pseudo-rung containing it.
A pseudo-rung $R$ \emph{lies on side} $s$ if every edge of $R$ has both endpoints in $X_s$.
Every pseudo-rung lies on exactly one side: an edge of $R$ is not in $W$, so its endpoints have equal $\tau$; for $|R|\ge2$, an interior vertex $r_t$ is not a $W$-vertex, so $\partial r_t\cap W=\emptyset$ and all corners of the face $r_t$ have equal $\tau$; and consecutive edges of $R$ are sides of a common face $r_t$.

\begin{lemma}[Loops are dual cycles]\label{lem:loop}
On $\cW$, for every pseudo-rung $R$, the loop $\cL_R$ is a dual cycle; hence, by \textup{(J1)}, $\cL_R=\partial U_R$ for a finite nonempty $U_R\subset V$. The same holds for the loop of a pattern \textup{(}Definition~\textup{\ref{def:pattern})}.
\end{lemma}

\begin{proof}
$R$ and $\arc(R)$ are self-avoiding dual paths with the same endpoints $r_0\neq r_{|R|}$.
Their other vertices are disjoint (interior vertices of $R$ are not $W$-vertices) and their edge sets are disjoint ($R$ has no $W$-edge).
If both had a single edge, they would be two distinct dual edges joining $r_0$ and $r_{|R|}$, which is impossible in the simple dual graph.
So $R\cup\arc(R)$ is a closed path with at least three edges and no repeated vertex except the closing one.
\end{proof}

\begin{remark}[Classes depend on $(\alpha,\beta)$ only]\label{rem:class}
If a class were allowed to depend on $J$ or on flexibilities, Theorem~\ref{thm:A} would fail for trivial reasons: $\{R:E_R>1\}$ has infimum at least $1$, and so does $\{R:\varphi(b)>1\text{ for some }b\in\arc(R)\}$, by Lemma~\ref{lem:L1} below ($E_R\ge E_R-|S_R|\ge\varphi(b)$).
In the proof, Steps~2--4 change couplings and flexibilities but not $(\alpha,\beta)$, so $\cC$ is unchanged; covariance is used through Lemma~\ref{lem:L2}.
Span and length are translation invariant and measurable, so the examples listed in Section~\ref{sec:intro-I} are classes.
\end{remark}

\section{No translation-covariant finite sets}\label{sec:covariance}

\begin{lemma}[No covariant finite set]\label{lem:L2}
Let $(\Omega_0,\mathfrak F,P)$ carry measurable maps $\theta_v$, $v\in\Z^2$, with $P\circ\theta_v^{-1}=P$, and let $U$ map $\Omega_0$ to subsets of $E$, with $\{e\in U\}$ measurable for every $e$ and $U(\theta_v\omega)=U(\omega)+v$. Then $P(1\le|U|<\infty)=0$.
\end{lemma}

\begin{proof}
Fix $k\ge1$.
Since $\{e+v\in U(\omega)\}=\{e\in U(\theta_{-v}\omega)\}$ and $|U(\theta_{-v}\omega)|=|U(\omega)|$, invariance gives $P(e+v\in U,|U|=k)=P(e\in U,|U|=k)$ for all $e$ and $v$.
With $h$ a horizontal and $v_0$ a vertical edge,
\begin{align*}
kP(|U|=k)&=\E\big[|U|\1\{|U|=k\}\big]=\sum_{e\in E}P(e\in U,|U|=k)\\
&=\sum_{v\in\Z^2}\big[P(h\in U,|U|=k)+P(v_0\in U,|U|=k)\big].
\end{align*}
The left side is at most $k$, so both terms vanish and $P(|U|=k)=0$.
\end{proof}

Lemma~\ref{lem:L2} is applied under $\M$ (Lemma~\ref{lem:M}(a)) to covariant maps of $(J,\xi,\xi')$; it replaces \cite[Lemma~1, pp.~15--16]{NS01}, which concerns rungs between two walls.

\begin{lemma}[No ties and no minimiser]\label{lem:N}
Let $\cC$ be a pseudo-rung class. $\M$-almost surely:
\begin{enumerate}[label=(\roman*),nosep]
\item distinct finite dual paths have distinct energies $\sum_{e}J_e\sigma^\alpha_e$; in particular distinct pseudo-rungs have distinct energies;
\item if $\cC\neq\emptyset$, then $E'_\cC$ is not attained;
\item for every rational $q$, the set $U_q:=\bigcap\{R:R\in\cC,\ E_R<q\}$ \textup{(}$:=\emptyset$ if there is no such $R$\textup{)} is empty.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For distinct $P,P'\in\cP$, $E_P-E_{P'}=\sum_{e\in P\setminus P'}J_e\sigma^\alpha_e-\sum_{e\in P'\setminus P}J_e\sigma^\alpha_e$, so $\{E_P=E_{P'}\}\subset\bigcup_{t\in\{\pm1\}^{P\symdiff P'}}\{\sum_{e\in P\symdiff P'}t_eJ_e=0\}$, which is $\nu$-null because $P\symdiff P'\neq\emptyset$ and $\mu$ is atomless. There are countably many pairs.

(ii) On $\{\cC\neq\emptyset,\ E'_\cC\text{ attained}\}$ the minimiser $R^*$ is unique by (i).
Let $U:=R^*$ on this event and $U:=\emptyset$ elsewhere.
$U$ is covariant (by the covariance of $\cC$ and of energies), measurable ($\{e\in U\}=\bigcup_{P\ni e}(\{P\in\cC\}\cap\bigcap_{P'\in\cP}\{P'\notin\cC\text{ or }E_P\le E_{P'}\})$), finite, and nonempty on the event. By Lemma~\ref{lem:L2} the event is null.

(iii) $U_q$ is covariant and measurable by the same argument, and finite because it is contained in any member of the family. By Lemma~\ref{lem:L2} it is almost surely empty.
\end{proof}

\begin{lemma}[Flexible wall bonds in both ends]\label{lem:E}
For rational $q>0$ let $W_q:=\{b\in W:\varphi(b)>q\}$. $\M$-almost surely on $\cW$: for every rational $q>0$, either $W_q=\emptyset$ or each of the two ends of $W$ contains infinitely many bonds of $W_q$; and $W_q\neq\emptyset$ for all small enough rational $q$.
\end{lemma}

\begin{proof}
Let $\mathrm{Ext}_q:=\{b\in W_q:\ \text{one of the two rays of }W\setminus\{b\}\text{ contains no bond of }W_q\}$.
In a parametrisation an element of $\mathrm{Ext}_q$ is the largest or the smallest element of $W_q$, so $|\mathrm{Ext}_q|\le2$.
$\mathrm{Ext}_q$ is defined without a parametrisation and $\varphi$ is covariant ($F^\alpha_{e+v}(\theta_v\omega)=F^\alpha_e(\omega)$), so $\mathrm{Ext}_q$ is covariant; it is measurable.
By Lemma~\ref{lem:L2}, $\mathrm{Ext}_q=\emptyset$ almost surely.
If $W_q\neq\emptyset$ had only finitely many bonds in one end, its extreme bond in that end would lie in $\mathrm{Ext}_q$.
The last claim holds because $W\neq\emptyset$ and $\varphi>0$ (Lemma~\ref{lem:box}).
\end{proof}

\section{The pocket identity}\label{sec:pocket}

\begin{lemma}[Droplet bound]\label{lem:droplet}
$K^\sharp$-almost surely, for every finite $S\subset V$ and every $b\in\partial S$, $0<F^\alpha_b\le E_\alpha(\partial S)$.
\end{lemma}

\begin{proof}
Positivity is Lemma~\ref{lem:box}(b).
For fixed $(S,b)$ the relation $|J_b-C_b(\alpha)|\le\sum_{e\in\partial S}J_e\sigma^\alpha_e$ is closed in finitely many coordinates.
For $L\ge L(S\cup b)$, Lemma~\ref{lem:fv}(c) gives $|J_b-C^L_b|=f^L_b\le E^L_s(\partial S)=E_{\alpha_L}(\partial S)$, where $S$ is read as a torus vertex set whose torus cut is $\partial S\ni b$.
Apply Lemma~\ref{lem:transfer}; there are countably many pairs $(S,b)$.
\end{proof}

\begin{lemma}[Pocket identity]\label{lem:L1}
$\M$-almost surely on $\cW$, for every pseudo-rung $R$:
\begin{enumerate}[label=(\roman*),nosep]
\item $E_R+S_R>0$ and $E_R-S_R>0$, so $E_R>|S_R|\ge0$;
\item for every bond $b\in\cL_R=R\cup\arc(R)$, $F^\alpha_b\le E_R+S_R$ and $F^\beta_b\le E_R-S_R$; so $\varphi(b)\le E_R-|S_R|$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:loop}, $\cL_R=\partial U_R$, and $E_\alpha(\cL_R)=E_R+S_R$, $E_\beta(\cL_R)=E_R-S_R$.
Apply (X5) and Lemma~\ref{lem:droplet} with $S=U_R$ to $(J,\xi)$ and to $(J,\xi')$, using Lemma~\ref{lem:M}(b).
\end{proof}

\section{The rigid corridor}\label{sec:corridor}

\begin{definition}[Pattern]\label{def:pattern}
A \emph{pattern} $\pi=(w,R)$ consists of a self-avoiding dual path $w=(p_0,\dots,p_n)$ and a self-avoiding dual path $R=(r_0,\dots,r_k)$, $k\ge1$, with $r_0=p_i$ and $r_k=p_j$ for some $1\le i<j\le n-1$, $r_1,\dots,r_{k-1}\notin\{p_0,\dots,p_n\}$, and no edge of $R$ an edge of $w$ (Figure~\ref{fig:pattern}). We use:
\begin{itemize}[nosep]
\item the \emph{end bonds} $b_1:=\{p_0,p_1\}$ and $b_4:=\{p_{n-1},p_n\}$;
\item the pieces $w_1:=(p_0,\dots,p_i)$, $\arc:=(p_i,\dots,p_j)$ and $w_2:=(p_j,\dots,p_n)$ of $w$;
\item the \emph{loop} $\cL:=\arc\cup R$, a dual cycle by the argument of Lemma~\ref{lem:loop}, so $\cL=\partial U_\cL$ by (J1);
\item the \emph{interior vertices} $I:=\{p_1,\dots,p_{n-1}\}\cup\{r_1,\dots,r_{k-1}\}$;
\item the \emph{corridor} $T:=\big(\bigcup_{p\in I}\partial p\big)\setminus(w\cup R)$, with $V(T)$ the set of endpoints of its edges;
\item the bonds next to the corridor, $N_T:=\{e\in E\setminus T:\ e\text{ has an endpoint in }V(T)\}$;
\item for a state with bond variables $\sigma$, the \emph{corridor margin}
\[
\mg(\sigma):=\min_{(V_0,T_0)}\Big[\min_{f\in T_0}J_f\sigma_f-\sum_{e\in N_T,\ e\cap V_0\neq\emptyset}|J_e|\Big],
\]
the minimum over the connected components $(V_0,T_0)$ of the graph $(V(T),T)$, with $\mg:=+\infty$ if $T=\emptyset$; note $\mg(\sigma)<0$ if some edge of $T$ is unsatisfied;
\item the set $F(\pi)$ of corners of faces of $w\cup R$ together with their nearest neighbours; $L\ge L(\pi)$ means $L\ge L(F(\pi)\cup U_\cL)$ (by (J1), $U_\cL$ lies in the box spanned by the endpoints of the edges of $\cL$).
\end{itemize}
\end{definition}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.85,every node/.style={font=\small}]
\fill[black!8] (3,0) rectangle (7,2);
\foreach \x in {1,...,9} {\draw[black!45,line width=0.6pt] (\x,0) -- (\x,-0.4);}
\foreach \x in {1,2,4,5,6,8,9} {\draw[black!45,line width=0.6pt] (\x,0) -- (\x,0.4);}
\draw[black!45,line width=0.6pt] (3,1) -- (2.6,1) (3,1) -- (3.4,1) (7,1) -- (6.6,1) (7,1) -- (7.4,1);
\draw[black!45,line width=0.6pt] (3,2) -- (2.6,2) (3,2) -- (3,2.4) (7,2) -- (7.4,2) (7,2) -- (7,2.4);
\foreach \x in {4,5,6} {\draw[black!45,line width=0.6pt] (\x,2) -- (\x,2.4) (\x,2) -- (\x,1.6);}
\draw[dotted,line width=0.8pt] (-0.8,0) -- (0,0) (10,0) -- (10.8,0);
\draw[line width=1.2pt] (0,0) -- (10,0);
\draw[line width=1.2pt,dashed] (3,0) -- (3,2) -- (7,2) -- (7,0);
\foreach \x in {0,...,10} {\fill (\x,0) circle (1.6pt);}
\foreach \p in {(3,1),(3,2),(4,2),(5,2),(6,2),(7,2),(7,1)} {\fill \p circle (1.6pt);}
\node[above] at (0.5,0.05) {$b_1$};
\node[above] at (9.5,0.05) {$b_4$};
\node[below] at (1.5,-0.45) {$w_1$};
\node[below] at (5,-0.45) {$\arc$};
\node[below] at (8.5,-0.45) {$w_2$};
\node[above] at (5,2.4) {$R$};
\node at (5,1) {$U_\cL$};
\node[below] at (3,-0.45) {$p_i$};
\node[below] at (7,-0.45) {$p_j$};
\end{tikzpicture}
\caption{A pattern $\pi=(w,R)$ in the dual picture: a wall segment $w$ (solid) from the end bond $b_1$ to the end bond $b_4$, and a pseudo-rung $R$ (dashed) joining two interior vertices $p_i,p_j$ of $w$. The loop $\cL=\arc\cup R$ bounds the shaded pocket $U_\cL$, whose flip costs $2(E_R+S_R)$ in $\alpha$ and $2(E_R-S_R)$ in $\beta$ (Lemma~\ref{lem:L1}). The grey stubs are the corridor $T$: the bonds at interior vertices of $w$ and $R$ that are not in $w\cup R$. Theorem~\ref{thm:L3} bounds the flexibility of every bond of $\arc\cup R$ below by the smallest of the corridor margin, the larger flexibility of $b_1,b_4$, and the energy of the loop.}
\label{fig:pattern}
\end{figure}

\begin{lemma}[Finite volume]\label{lem:corridor-fv}
Let $\pi$ be a pattern, $L\ge L(\pi)$, $J$ arbitrary, $s$ any ground state of $H_L$, $\sigma$ its bond variables, and $f_e:=\min\{E^L_s(\partial S):S\subset B_L,\ e\in\partial S\}$. Then for every $e\in\arc\cup R$,
\[
f_e\ \ge\ \min\big(\mg(\sigma),\ \max(f_{b_1},f_{b_4}),\ E_s(\cL)\big).
\]
\end{lemma}

\begin{proof}
Let $S$ attain $f_e=E^L_s(\partial S)$, with $e\in\partial S$. Since $s$ is a ground state,
\begin{equation}\label{eq:gs-torus}
E^L_s(\partial S')\ge0\qquad\text{for every }S'\subset B_L .
\end{equation}

\emph{Case 1: $\partial S\cap T\neq\emptyset$.}
Pick $f\in\partial S\cap T_0$ for a component $(V_0,T_0)$ and let $S_1:=S\cup V_0$.
Compare $\partial S$ with $\partial S_1$ edge by edge: edges that do not touch $V_0$ have the same status in both; edges of $T_0$ are not in $\partial S_1$; the remaining edges touching $V_0$ are not in $T$ (a $T$-edge touching $V_0$ belongs to $T_0$), so they lie in $N_T$. Therefore
\[
E^L_s(\partial S)-E^L_s(\partial S_1)\ \ge\ \sum_{f'\in T_0\cap\partial S}J_{f'}\sigma_{f'}-\sum_{e'\in N_T,\ e'\cap V_0\neq\emptyset}|J_{e'}| .
\]
If $\min_{T_0}J\sigma\ge0$, the first sum is at least $\min_{T_0}J\sigma$ (it has at least one term and all are nonnegative), and with \eqref{eq:gs-torus}, $f_e\ge E^L_s(\partial S_1)+\mg(\sigma)\ge\mg(\sigma)$.
If $\min_{T_0}J\sigma<0$, then $\mg(\sigma)<0\le f_e$.

\emph{Case 2: $\partial S\cap T=\emptyset$.}
At every $p\in I$, the edges of $\partial p\cap\partial S$ are edges of $w\cup R$, and there is an even number of them by \eqref{eq:parity}.
The edges of $w\cup R$ at a vertex $p\in I$ are: (type I) for $p=p_t$, $1\le t\le n-1$, $t\notin\{i,j\}$, exactly the two $w$-edges at $p$ (an $R$-edge at $p$ would make $p$ an endpoint of $R$); (type II) for $p=r_t$, $1\le t\le k-1$, exactly the two $R$-edges at $p$; (type III) for $p\in\{p_i,p_j\}$, the two $w$-edges and the one $R$-edge at $p$.
Each of the four paths $w_1,\arc,w_2,R$ has at least one edge, and any two consecutive edges of one of them meet at a vertex of type I or II, where they are the only $(w\cup R)$-edges.
So each of the four paths is contained in $\partial S$ or disjoint from it; write $x_P\in\{0,1\}$ accordingly.
Parity at $p_i$ and $p_j$ gives $x_{w_1}+x_\arc+x_R\equiv0\equiv x_\arc+x_{w_2}+x_R\pmod2$, so $x_{w_1}=x_{w_2}$ and $(x_{w_1},x_\arc,x_{w_2},x_R)$ is one of $(0,0,0,0)$, $(0,1,0,1)$, $(1,1,1,0)$, $(1,0,1,1)$; that is, $\partial S\cap(w\cup R)$ is $\emptyset$, $\cL$, $w$ or $w_1\cup R\cup w_2$.
Since $e\in\partial S\cap(\arc\cup R)$, only the last three are possible.
If $\partial S\cap(w\cup R)=\cL$, then $\cL=\partial U_\cL$ is a torus cut ($L\ge L(\pi)$) contained in $\partial S$; with $S':=S\symdiff U_\cL$, $\partial S'=\partial S\symdiff\cL=\partial S\setminus\cL$, and by \eqref{eq:gs-torus} $f_e=E_s(\cL)+E^L_s(\partial S')\ge E_s(\cL)$.
Otherwise $b_1\in w_1\subset\partial S$ and $b_4\in w_2\subset\partial S$, so $f_e=E^L_s(\partial S)\ge\max(f_{b_1},f_{b_4})$.
\end{proof}

\begin{theorem}[Rigid corridor]\label{thm:L3}
Let $K^\sharp$ be a periodic excitation measure. $K^\sharp$-almost surely, for every pattern $\pi$ and every $e\in\arc\cup R$,
\[
F^\alpha_e\ \ge\ \min\big(\mg(\sigma^\alpha),\ \max(F^\alpha_{b_1},F^\alpha_{b_4}),\ E_\alpha(\cL)\big).
\]
Under $\M$ the same holds for $\beta$. On $\cW$, if moreover $w\subset W$ and $R$ is a pseudo-rung, then $T\cap W=\emptyset$, so $\mg(\sigma^\alpha)=\mg(\sigma^\beta)=:\mg$, and $E_\alpha(\cL)=E_R+S_R$, $E_\beta(\cL)=E_R-S_R$.
\end{theorem}

\begin{proof}
For fixed $(\pi,e)$ the relation is closed in finitely many coordinates: $J$ on $T\cup N_T\cup\cL\cup\{e,b_1,b_4\}$, $\sigma^\alpha$ on these edges, and $C_e,C_{b_1},C_{b_4}$; $\min$, $\max$ and $|\cdot|$ are continuous.
For $L\ge L(\pi)$, Lemma~\ref{lem:fv}(c) gives $f^L_x=|J_x-C^L_x|$ for $x\in\{e,b_1,b_4\}$, and Lemma~\ref{lem:corridor-fv} applies to the almost surely unique torus ground state, whose bond variables near $F(\pi)$ are those of $\alpha_L$.
Apply Lemma~\ref{lem:transfer}; there are countably many pairs $(\pi,e)$.
The statement for $\beta$ follows from Lemma~\ref{lem:M}(b).
On $\cW$ with $w\subset W$ and $R$ a pseudo-rung, every edge of $T$ is a side of a face $p\in I$; for $p=p_t$ interior to $w$ the only $W$-edges in $\partial p$ are its two $W$-edges, which lie in $w$, and for $p=r_t$, $p$ is not a $W$-vertex, so $\partial p\cap W=\emptyset$. Hence $T\cap W=\emptyset$ and $\sigma^\alpha=\sigma^\beta$ on $T$.
\end{proof}

No hypothesis ``$T$ satisfied'' is needed; the bound is useful once $\mg$ is large, which Step~2 of Section~\ref{sec:proofA} arranges by raising the corridor couplings.
Case~1 of Lemma~\ref{lem:corridor-fv} does not depend on where $e$ sits relative to the components of $T$, so the corridor may contain cycles.

\section{Reconstruction, update rules and resampling}\label{sec:resampling}

Fix a finite connected box $\Lambda\subset V$. Let $X_\Lambda:=\tS^{\tS_\Lambda}\times\R^{\tS_\Lambda\times\tS_\Lambda}$, $\Omega_\Lambda:=\R^E\times X_\Lambda\times X_\Lambda$ with points $\hat\omega=(J,\zeta,\zeta')$, where $\zeta=(\alpha^{\Lambda,\eta},\Delta_\Lambda(\eta,\eta'))_{\eta,\eta'}$ and $\zeta'$ likewise, and $P_\Lambda:=\Law_\M(J,\xi_\Lambda,\xi'_\Lambda)$.

\begin{definition}[Reconstruction]\label{def:recon}
For $\hat\omega\in\Omega_\Lambda$ and its first factor $\zeta$, let $\hat\Phi(\eta,\eta'):=\Delta_\Lambda(\eta,\eta')+H_\Lambda(\eta)-H_\Lambda(\eta')$ with the couplings $J$ of $\hat\omega$; let $\hat\eta$ be the minimiser of $\hat\Phi(\cdot,\eta_{\mathrm{ref}})$, ties broken by a fixed order of $\tS_\Lambda$; let $\hat\alpha:=\alpha^{\Lambda,\hat\eta}$ with bond variables $\hat\sigma$; and for $e\in E(\Lambda)$ let $\hat F^\alpha_e:=\frac12\min\{\hat\Phi(\eta,\hat\eta):\eta_e\neq\hat\eta_e\}$.
The second factor gives $\hat\beta$ and $\hat F^\beta_e$ in the same way.
\end{definition}

All of these are Borel functions of $\hat\omega$.
Every function of $(J,\alpha,\beta)$ is defined on $\Omega_\Lambda$ by substituting $(J,\hat\alpha,\hat\beta)$: $W$, $\cW$, $\PR$, $\cC$, $E_R$, $S_R$, $E'_\cC$, $\mg$, $U_q$; for $e\in E(\Lambda)$, $\hat F^\alpha_e$, $\hat F^\beta_e$ and $\hat\varphi(e)$ are defined directly.

\begin{lemma}[Reconstruction is exact]\label{lem:recon}
$\M$-almost surely, the reconstruction from $(J,\xi_\Lambda,\xi'_\Lambda)$ gives $\hat\alpha=\alpha$, $\hat\beta=\beta$, $\hat F^\alpha_e=F^\alpha_e$ and $\hat F^\beta_e=F^\beta_e$ for $e\in E(\Lambda)$.
Fix a pseudo-rung class $\cC$, and let $\Omega^{\mathrm{good}}_\Lambda$ be the set of $\hat\omega\in\Omega_\Lambda$ satisfying:
\begin{enumerate}[label=(G\arabic*),nosep]
\item for both factors, $\Delta_\Lambda$ is a cocycle, $\alpha^{\Lambda,\eta}|_\Lambda=\eta$ for every $\eta$, and $\eta\mapsto\hat\Phi(\eta,\eta')$ is injective for every $\eta'$ (so $\hat\eta$ is the unique minimiser and $\hat\alpha|_\Lambda=\hat\eta$);
\item $\hat\alpha$ and $\hat\beta$ are GSPs of $J$ with $E_{\hat\alpha}(\partial S)>0$ and $E_{\hat\beta}(\partial S)>0$ for every finite nonempty $S$;
\item for every pattern $\pi$ with $F(\pi)\subset\Lambda$ \textup{(}so $T\cup N_T\cup w\cup R\subset E(\Lambda)$\textup{)} and every $e\in\arc\cup R$, Theorem~\ref{thm:L3} holds for $(J,\hat\alpha,\hat F^\alpha)$ and for $(J,\hat\beta,\hat F^\beta)$;
\item Lemma~\ref{lem:N}(i)--(ii) hold for $(J,\hat\alpha,\hat\beta)$ and $\cC$.
\end{enumerate}
Then $P_\Lambda(\Omega^{\mathrm{good}}_\Lambda)=1$.
\end{lemma}

\begin{proof}
(X1), (X2), (X4a) and Lemma~\ref{lem:box}(a) give (G1) and $\hat\alpha=\alpha$, $K^\sharp$-almost surely; Lemma~\ref{lem:box}(b) gives $\hat F^\alpha_e=F^\alpha_e$, since $\sigma^\alpha_e=\hat\eta_e$ for $e\in E(\Lambda)$.
The same holds for $(J,\xi')$ under $K'^\sharp$, and Lemma~\ref{lem:M}(b) transfers both to $\M$.
Then (G2)--(G4) are (X5), Theorem~\ref{thm:L3} and Lemma~\ref{lem:N}, which hold $\M$-almost surely.
Each of (G1)--(G4) is a countable intersection of Borel conditions, and $\{(J,\xi,\xi'):(J,\xi_\Lambda,\xi'_\Lambda)\notin\Omega^{\mathrm{good}}_\Lambda\}$ is contained in an $\M$-null set.
\end{proof}

\begin{lemma}[Update rules]\label{lem:L4}
Let $\hat\omega=(J,\zeta,\zeta')\in\Omega^{\mathrm{good}}_\Lambda$, $D\subset E(\Lambda)$, $J'$ equal to $J$ off $D$, and $\hat\omega':=(J',\zeta,\zeta')$.
For the first factor write $\sigma:=\hat\sigma(\hat\omega)$ and $d_f:=(J'_f-J_f)\sigma_f$ for $f\in D$.
\begin{enumerate}[label=(\alph*),nosep]
\item \textup{(Raising.)} If $d_f\ge0$ for all $f\in D$, then $\hat\alpha(\hat\omega')=\hat\alpha(\hat\omega)$ and $\hat F^\alpha_e(\hat\omega')\ge\hat F^\alpha_e(\hat\omega)$ for all $e\in E(\Lambda)$.
\item \textup{(Lowering one coupling.)} If $D=\{f\}$ and $d_f=-t$ with $0\le t<\hat F^\alpha_f(\hat\omega)$, then $\hat\alpha(\hat\omega')=\hat\alpha(\hat\omega)$ and $\hat F^\alpha_e(\hat\omega)-t\le\hat F^\alpha_e(\hat\omega')\le\hat F^\alpha_e(\hat\omega)$ for all $e\in E(\Lambda)$.
\end{enumerate}
The same holds for the second factor, with $\hat\sigma$ the bond variables of $\hat\beta$.
\end{lemma}

\begin{proof}
Let $\hat\eta:=\hat\eta(\hat\omega)$, $\Psi(\eta):=\hat\Phi(\eta,\hat\eta)(\hat\omega)$ and $\Psi'(\eta):=\hat\Phi(\eta,\hat\eta)(\hat\omega')$; both use the same $\Delta_\Lambda\in\zeta$.
By (G1), $\Psi(\hat\eta)=0<\Psi(\eta)$ for $\eta\neq\hat\eta$, and $\sigma_f=\hat\eta_f$ for $f\in E(\Lambda)$.
Since $H_\Lambda(\eta;J')-H_\Lambda(\eta;J)=-\sum_{f\in D}(J'_f-J_f)\eta_f$,
\begin{equation}\label{eq:update}
\Psi'(\eta)=\Psi(\eta)-\sum_{f\in D}(J'_f-J_f)(\eta_f-\hat\eta_f)=\Psi(\eta)+2\sum_{f\in D:\ \eta_f\neq\sigma_f}d_f .
\end{equation}
(a) $\Psi'\ge\Psi$, so $\Psi'(\eta)>0=\Psi'(\hat\eta)$ for $\eta\neq\hat\eta$. By the cocycle property, $\hat\Phi(\cdot,\eta_{\mathrm{ref}})(\hat\omega')=\Psi'+\mathrm{const}$, so $\hat\eta(\hat\omega')=\hat\eta$, and since $\zeta$ is unchanged, $\hat\alpha(\hat\omega')=\alpha^{\Lambda,\hat\eta}=\hat\alpha(\hat\omega)$. Then $\hat F^\alpha_e(\hat\omega')=\frac12\min\{\Psi'(\eta):\eta_e\neq\sigma_e\}\ge\hat F^\alpha_e(\hat\omega)$.

(b) Here $\Psi'(\eta)=\Psi(\eta)-2t\1\{\eta_f\neq\sigma_f\}$. If $\eta_f\neq\sigma_f$, then $\Psi(\eta)\ge2\hat F^\alpha_f(\hat\omega)>2t$, so $\Psi'(\eta)>0$; if $\eta_f=\sigma_f$ and $\eta\neq\hat\eta$, then $\Psi'(\eta)=\Psi(\eta)>0$. Conclude as in (a); the bounds $\Psi-2t\le\Psi'\le\Psi$ give the bounds on flexibilities.
\end{proof}

By Lemma~\ref{lem:box}(b), $\sigma^\alpha_e=\sgn(J_e-C_e(\alpha))$: the state is stable at $e$ exactly when $J_e\sigma_e>C_e\sigma_e$, which is the stability criterion of \cite[Prop.~2.5, p.~8]{ADNS10}.
Lemma~\ref{lem:L4} records how the reconstructed state and flexibilities respond when couplings in the box move while the box data stay fixed; this is \cite[eqs.~(7)--(8), p.~7]{NS01} and \cite[Lemma~2.4, item~4]{ADNS10} in the form needed here.

\begin{lemma}[Resampling]\label{lem:resample}
Fix $\Lambda$ and $D\subset E(\Lambda)$; write $\hat\omega=(j,y)$ with $j:=J_D\in\R^D$ and $y:=((J_e)_{e\notin D},\zeta,\zeta')$.
Let $\hat G,\hat G^*\subset\Omega_\Lambda$ be Borel with $P_\Lambda(\hat G)>0$.
Suppose that to every $\hat\omega=(j,y)\in\hat G\cap\Omega^{\mathrm{good}}_\Lambda$ a Borel set $I(\hat\omega)\subset\R^D$ with $\mu^{\otimes D}(I(\hat\omega))>0$ is assigned such that $(j',y)\in\hat G^*$ whenever $j'\in I(\hat\omega)$ and $(j',y)\in\Omega^{\mathrm{good}}_\Lambda$.
Then $P_\Lambda(\hat G^*)>0$.
In particular this applies when $I(\hat\omega)=\prod_{f\in D}I_f(\hat\omega)$ with each $I_f(\hat\omega)$ a nonempty open interval or open half-line, since then $\mu^{\otimes D}(I)>0$ by $\supp\mu=\R$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:M}(c), $P_\Lambda=\mu^{\otimes D}\otimes Q$ with $Q:=\Law_\M(y)$.
For Borel $A\subset\Omega_\Lambda$ put $A_y:=\{j:(j,y)\in A\}$; by Fubini, $y\mapsto\mu^{\otimes D}(A_y)$ is measurable and $P_\Lambda(A)=\int Q(dy)\,\mu^{\otimes D}(A_y)$.
The set $Y_{\mathrm{good}}:=\{y:\mu^{\otimes D}((\Omega^{\mathrm{good}}_\Lambda)_y)=1\}$ has $Q(Y_{\mathrm{good}})=1$, and $Y_1:=\{y:\mu^{\otimes D}(\hat G_y)>0\}$ has $Q(Y_1)>0$.
For $y\in Y_1\cap Y_{\mathrm{good}}$, $(\hat G\cap\Omega^{\mathrm{good}}_\Lambda)_y$ has positive measure, so it contains some $j$; then $\hat G^*_y\supset I((j,y))\cap(\Omega^{\mathrm{good}}_\Lambda)_y$, so $\mu^{\otimes D}(\hat G^*_y)\ge\mu^{\otimes D}(I((j,y)))>0$.
Hence $P_\Lambda(\hat G^*)\ge\int_{Y_1\cap Y_{\mathrm{good}}}Q(dy)\,\mu^{\otimes D}(\hat G^*_y)>0$.
\end{proof}

The set $I(\hat\omega)$ may depend on the whole configuration, including the current values $J_D$; no measurable selection is needed, and symmetry of $\mu$ is not used.
The product of the two metastates enters only through Lemma~\ref{lem:M}(c): the $\Lambda$-data of both states have conditional laws given $J$ that do not depend on $J_{E(\Lambda)}$, and they are conditionally independent.
After a resampling, the new state and flexibilities are read off from the unchanged $\Lambda$-data and the new couplings (Definition~\ref{def:recon}).

\section{Straddling pseudo-rungs}\label{sec:L5}

\begin{proof}[Proof of Proposition~\textup{\ref{cor:straddle}(i)}]
Fix $(\alpha,\beta)\in\cW$, $i<j$ and a side $s$.

\emph{$s$-corners.} For $n\in\Z$, the face $w_n$ has exactly two $W$-edges, $g_{n-1}$ and $g_n$; its two other sides are not in $W$, so their endpoints have equal $\tau$. Let $K_n$ be the set of corners of $w_n$ in $X_s$, and label the corners $c_1,c_2,c_3,c_4$ in cyclic order.
If $g_{n-1}=c_1c_2$ and $g_n=c_3c_4$ are opposite sides, then $\tau(c_2)=\tau(c_3)\neq\tau(c_1)=\tau(c_4)$, and $K_n$ is the pair of endpoints of one non-$W$ side, containing one endpoint of each of $g_{n-1},g_n$.
If $g_{n-1}=c_1c_2$ and $g_n=c_2c_3$ are adjacent sides, then $\tau(c_1)=\tau(c_3)=\tau(c_4)\neq\tau(c_2)$; if $\tau(c_2)=s$ then $K_n=\{c_2\}$, and otherwise $K_n=\{c_1,c_4,c_3\}$, joined by the non-$W$ sides $c_1c_4$ and $c_4c_3$.
In every case $K_n$ is nonempty, connected by non-$W$ sides of $w_n$, and contains $x^s_{n-1}$ and $x^s_n$.
Consequently, for $a<b$ the set $P_{a,b}:=\bigcup_{a\le n\le b}K_n\subset X_s$ is connected ($K_n$ and $K_{n+1}$ share $x^s_n$), and likewise $\mathcal K_s:=\bigcup_{n\in\Z}K_n$ is connected and infinite, since $|x^s_n|\ge|w_n|-1\to\infty$. The same holds for the side $-s$.

\emph{The circuit.} Let $P:=P_{i-1,j+1}$ and let $Q,\bar P$ be as in (J3): $Q$ and $\bar P$ are connected, $\bar P$ is finite, and every edge of $\partial\bar P$ joins $P$ to $Q$.
$\mathcal K_{-s}\subset X_{-s}\subset V\setminus P$ is connected and infinite, so $\mathcal K_{-s}\subset Q$.
By (J2), $\gamma:=\partial\bar P$ is a dual cycle.
For $i-1\le n\le j$, $g_n$ joins $x^s_n\in P\subset\bar P$ to $x^{-s}_n\in\mathcal K_{-s}\subset Q$, so $g_n\in\gamma$; hence $A^+:=W[w_{i-1},w_{j+1}]\subset\gamma$.
Every edge of $\gamma$ has its $\bar P$-endpoint in $P\subset X_s$, so every edge of $\gamma$ not in $W$ has both endpoints in $X_s$.

\emph{The excursion.} $\gamma\setminus A^+$ is a self-avoiding dual path $c_0=w_{j+1},c_1,\dots,c_N=w_{i-1}$ meeting the vertices of $A^+$ only at its two ends.
Let $0=t_0<t_1<\dots<t_r=N$ be the indices at which $c_t$ is a $W$-vertex, $c_{t_k}=w_{n_k}$; then $n_0=j+1$, $n_r=i-1$, and $n_k\notin[i-1,j+1]$ for $0<k<r$, since $w_{i-1},\dots,w_{j+1}$ lie on $A^+$.
Each segment $R_k:=(c_{t_k},\dots,c_{t_{k+1}})$ is either a single $W$-edge, in which case $|n_{k+1}-n_k|=1$, or a pseudo-rung: its interior vertices are not $W$-vertices, its endpoints are distinct $W$-vertices because $\gamma$ is a cycle, and if it is a single edge, that edge is not a $W$-edge.
Let $k^*:=\min\{k\ge1:n_k\le i-1\}$, which exists since $n_r=i-1$.
Then $n_{k^*-1}\ge j+1$: for $k^*-1=0$ this is $n_0=j+1$, and otherwise $n_{k^*-1}\notin[i-1,j+1]$ and $n_{k^*-1}>i-1$ by minimality.
So $n_{k^*-1}-n_{k^*}\ge j-i+2\ge3$, $R_{k^*-1}$ is not a $W$-edge, and $R:=R_{k^*-1}$ is a pseudo-rung with endpoints $w_{n_{k^*}}$, $n_{k^*}<i$, and $w_{n_{k^*-1}}$, $n_{k^*-1}>j$. Its edges are edges of $\gamma$ not in $W$, so it lies on side $s$.
\end{proof}

The argument fills the holes of the set $P$ of $s$-corners along the enlarged arc, so that the boundary of the filled set is a single dual cycle, and enlarges the arc by one edge at each end to obtain strict straddling.

\begin{proof}[Proof of Proposition~\textup{\ref{cor:straddle}(ii)}]
On the full-measure event of Lemma~\ref{lem:L1}, let $A$ be a finite arc and $R$ a pseudo-rung with $\arc(R)\supset A$. For $b\in A\subset\cL_R$, Lemma~\ref{lem:L1} gives $\varphi(b)\le E_R-|S_R|\le E_R$, so $E_R\ge\max_{b\in A}\varphi(b)$.
The sets $\{R:\arc(R)\supset W[w_{-k},w_k]\}$ are nonempty by part~(i) and decrease in $k$, so the infima increase and $E_\infty$ exists in $(0,\infty]$.
Changing the parametrisation by a shift $c$ replaces $W[w_{-k},w_k]$ by $W[w_{-k+c},w_{k+c}]$, which lies between $W[w_{-k+|c|},w_{k-|c|}]$ and $W[w_{-k-|c|},w_{k+|c|}]$; a reversal changes nothing. So $E_\infty$ does not depend on the parametrisation.
Every bond $b\in W$ lies in $W[w_{-k},w_k]$ for large $k$, so $E_\infty\ge\varphi(b)$, and $\varphi(b)>0$ by Lemma~\ref{lem:box}.
\end{proof}

\section{Proof of Theorem~\ref*{thm:A}}\label{sec:proofA}

Fix a pseudo-rung class $\cC$. Let $G_0:=\cW\cap\{\cC\neq\emptyset\}\cap\{E'_\cC>0\}$, and suppose $\M(G_0)>0$; we derive a contradiction.
Write $E':=E'_\cC$ and $\delta_R:=E_R-E'$ for $R\in\cC$.
Let $\Omega_{\mathrm{full}}$ be an $\M$-full event on which Lemmas~\ref{lem:box}, \ref{lem:L1}, \ref{lem:N} and~\ref{lem:E} and Theorem~\ref{thm:L3} (for both states) hold.

\emph{Step~1 (choose the pattern).}
Let $\omega\in G_0\cap\Omega_{\mathrm{full}}$.
By Lemma~\ref{lem:E}, choose a rational $q>0$ with $W_q\neq\emptyset$; then each end of $W$ contains infinitely many bonds of $W_q$.
By Lemma~\ref{lem:N}(ii), $E_R>E'$ for every $R\in\cC$; since $E'>0$, there is $R\in\cC$ with $0<\delta_R<\min(q/3,E')$.
Let $u,u'$ be the endpoints of $R$.
Removing the edges of $\arc(R)$ from $W$ leaves two rays, starting at $u$ and at $u'$, each containing all but finitely many edges of one end of $W$; choose $b_1\in W_q$ on the ray at $u$ and $b_4\in W_q$ on the ray at $u'$, and let $w$ be the minimal subpath of $W$ containing $b_1$, $\arc(R)$ and $b_4$, oriented from $b_1$ to $b_4$.
Then $(w,R)$ is a pattern with end bonds $b_1,b_4$: the endpoints of $R$ are vertices of $w$ other than its end vertices, since $b_1,b_4$ lie strictly outside $\arc(R)$; the interior vertices of $R$ are not $W$-vertices; and $R$ has no $W$-edge.
So $G_0\cap\Omega_{\mathrm{full}}\subset\bigcup_{\pi,q}G_1(\pi,q)$, where for a pattern $\pi=(w,R)$ and rational $q>0$
\[
G_1(\pi,q):=\cW\cap\big\{w\subset W,\ R\in\cC,\ \varphi(b_1)>q,\ \varphi(b_4)>q,\ 0<E_R-E'<\min(q/3,E')\big\}.
\]
The union is countable, so $\M(G_1(\pi,q))>0$ for some $(\pi,q)$, which we fix.
Fix a box $\Lambda\supset F(\pi)$; then $T\cup N_T\cup w\cup R\subset E(\Lambda)$ and (G3) covers $\pi$.
Let $\hat G_1\subset\Omega_\Lambda$ be $G_1(\pi,q)$ with every object replaced by its reconstruction, intersected with $\Omega^{\mathrm{good}}_\Lambda$.
By Lemma~\ref{lem:recon}, $\M$-almost surely $(J,\xi_\Lambda,\xi'_\Lambda)\in\hat G_1$ if and only if $\omega\in G_1(\pi,q)$, so $P_\Lambda(\hat G_1)=\M(G_1(\pi,q))>0$.

From now on all objects are reconstructions on $\Omega_\Lambda$, the hats are dropped, and every event is a subset of $\Omega^{\mathrm{good}}_\Lambda$.
We write $E':=E'_\cC$, $\delta:=E_R-E'$ for the fixed $R$, $\sigma_f:=\sigma^\alpha_f=\sigma^\beta_f$ for $f\notin W$, and $\mg:=\mg(\sigma^\alpha)=\mg(\sigma^\beta)$ (Theorem~\ref{thm:L3}).

\emph{Step~2 (rigidify the corridor upward).}
Take $D:=T$. For $\hat\omega\in\hat G_1$ let $K(\hat\omega):=\sum_{e\in N_T}|J_e|$ and
\[
I(\hat\omega):=\prod_{f\in T}\big\{x\in\R:\ x\sigma_f>\max(q+K(\hat\omega),J_f\sigma_f)\big\},
\]
a product of open half-lines. Let $\hat\omega':=(J'_T,y)$ with $J'_T\in I(\hat\omega)$ and $\hat\omega'\in\Omega^{\mathrm{good}}_\Lambda$. Then:
\begin{itemize}[nosep]
\item \emph{States unchanged.} $d_f=(J'_f-J_f)\sigma_f>0$ and $\sigma^\alpha_f=\sigma^\beta_f=\sigma_f$ on $T$, so Lemma~\ref{lem:L4}(a) applies to both factors. Hence $W$, $\cW$, $\PR$ and $\cC$ are unchanged, and $w\subset W$, $R\in\cC$ still hold.
\item \emph{Flexibilities do not drop} (Lemma~\ref{lem:L4}(a)), so $\varphi(b_1),\varphi(b_4)>q$.
\item \emph{$\mg>q$.} Each component bracket in $\mg(\hat\omega')$ is at least $\min_{f\in T}J'_f\sigma_f-K(\hat\omega')$; $K(\hat\omega')=K(\hat\omega)$ because $N_T\cap T=\emptyset$, and $J'_f\sigma_f>q+K(\hat\omega)$.
\item \emph{Energies.} $E_R$ is unchanged ($R\cap T=\emptyset$), and so is $S_R$ ($\arc\subset W$, $W\cap T=\emptyset$). Every $R'\in\cC$ has $E_{R'}(\hat\omega')=E_{R'}(\hat\omega)+\sum_{f\in R'\cap T}(J'_f-J_f)\sigma_f\ge E_{R'}(\hat\omega)$, so $E'(\hat\omega')\ge E'(\hat\omega)>0$. Since $R\in\cC$ and the infimum is not attained ((G4) at $\hat\omega'$), $E'(\hat\omega')<E_R$. Hence $\delta(\hat\omega')\in(0,\delta(\hat\omega)]$ and $\delta(\hat\omega')<\min(q/3,E'(\hat\omega'))$.
\end{itemize}
So $\hat\omega'\in\hat G_2$, where
\[
\hat G_2:=\Omega^{\mathrm{good}}_\Lambda\cap\cW\cap\big\{w\subset W,\ R\in\cC,\ \varphi(b_1)>q,\ \varphi(b_4)>q,\ \mg>q,\ 0<\delta<\min(q/3,E')\big\},
\]
and Lemma~\ref{lem:resample} gives $P_\Lambda(\hat G_2)>0$.
The resampling must be upward: a move allowed to go down could lower some $E_{R'}$ and with it $E'$, lower flexibilities, or change a state.

\emph{Step~3 (tune the arc sum).}
On $\hat G_2$, $E_R>|S_R|$ (Lemma~\ref{lem:L1}, through (G2) applied to $U_\cL$).
Partition $\hat G_2$ into $\hat G_2^{\mathrm{small}}:=\{|S_R|<E'\}$, $\hat G_2^\alpha:=\{S_R\ge E'\}$ and $\hat G_2^\beta:=\{-S_R\ge E'\}$; one of them has positive probability.
If it is $\hat G_2^{\mathrm{small}}$, put $\hat G_3:=\hat G_2^{\mathrm{small}}$ and go to Step~4; there $\varphi(b_1),\varphi(b_4)>q>2\delta$ and $\mg>q>2\delta$.
Otherwise let $\gamma$ be the state whose arc sum is $+|S_R|$ ($\gamma=\alpha$ on $\hat G_2^\alpha$, $\gamma=\beta$ on $\hat G_2^\beta$) and $\bar\gamma$ the other; on $\hat G_2^\gamma$, $|S_R|\ge E'$.
Let $b$ be the first edge of the arc; it is fixed by $\pi$, and $b\in W\cap E(\Lambda)$. Take $D:=\{b\}$ and
\[
I(\hat\omega):=\big\{J_b-t\sigma^\gamma_b:\ t\in(|S_R|-E',\delta)\big\},
\]
a nonempty open interval because $|S_R|-E'<E_R-E'=\delta$. Let $\hat\omega'=(J'_b,y)$ with $J'_b=J_b-t\sigma^\gamma_b\in I(\hat\omega)$ and $\hat\omega'\in\Omega^{\mathrm{good}}_\Lambda$. Then:
\begin{itemize}[nosep]
\item \emph{$\gamma$ is unchanged.} By Theorem~\ref{thm:L3} ((G3) at $\hat\omega$) for $\gamma$, $\pi$ and $e=b\in\arc$,
\[
F^\gamma_b\ge\min\big(\mg,\max(F^\gamma_{b_1},F^\gamma_{b_4}),E_\gamma(\cL)\big),
\]
where $\mg>q>\delta$, $F^\gamma_{b_1}\ge\varphi(b_1)>q>\delta$ and $E_\gamma(\cL)=E_R+|S_R|\ge E_R=E'+\delta>\delta$. So $F^\gamma_b>\delta>t$, and Lemma~\ref{lem:L4}(b) applies with $d_b=-t$; in particular $F^\gamma_e(\hat\omega')\ge F^\gamma_e(\hat\omega)-t$ for $e\in E(\Lambda)$.
\item \emph{$\bar\gamma$ is unchanged.} $\sigma^{\bar\gamma}_b=-\sigma^\gamma_b$ because $b\in W$, so $(J'_b-J_b)\sigma^{\bar\gamma}_b=t>0$ and Lemma~\ref{lem:L4}(a) applies; $F^{\bar\gamma}_e$ does not decrease.
\item \emph{Pseudo-rung energies are unchanged.} $W$ and $\cC$ are unchanged, and no pseudo-rung contains $b\in W$. So every $E_{R'}$, and hence $E'$ and $\delta$, is unchanged.
\item \emph{The arc sum is small.} The new arc sum in $\gamma$ is $|S_R|-t\in(|S_R|-\delta,E')$, and $|S_R|-\delta\ge E'-\delta>-E'$ because $\delta<E'$; so $|S_R(\hat\omega')|<E'$.
\item \emph{Margins.} $\varphi(b_1),\varphi(b_4)>q-\delta>2\delta$, by the first two items, $t<\delta$ and $q>3\delta$. Also $\mg(\hat\omega')\ge\mg(\hat\omega)-t>q-\delta>2\delta$: $\min_TJ\sigma$ is unchanged, $|J'_b|\le|J_b|+t$, and $b$ is counted at most once in each component's $N_T$-sum.
\end{itemize}
So $\hat\omega'\in\hat G_3$, where
\[
\hat G_3:=\Omega^{\mathrm{good}}_\Lambda\cap\cW\cap\big\{w\subset W,\ R\in\cC,\ \varphi(b_1)>2\delta,\ \varphi(b_4)>2\delta,\ \mg>2\delta,\ \delta>0,\ |S_R|<E'\big\},
\]
and Lemma~\ref{lem:resample} gives $P_\Lambda(\hat G_3)>0$; also $\hat G_2^{\mathrm{small}}\subset\hat G_3$.

This step is where a single wall differs from two walls.
If $|S_R|\ge E'$, the pocket $\cL_R$ is a droplet through every bond of $R$ whose cost in $\bar\gamma$ is $E_R-|S_R|\le\delta$, so by Lemma~\ref{lem:L1}, $F^{\bar\gamma}_a\le\delta$ for every bond $a$ of $R$, and lowering a rung coupling by more than $\delta$ would carry it past its critical value and change $\bar\gamma$.

\emph{Step~4 (lower the rung).}
On $\hat G_3$, let $a$ be the first edge of $R$; it is fixed by $\pi$, and $a\notin W$, so $\sigma^\alpha_a=\sigma^\beta_a=\sigma_a$. Take $D:=\{a\}$ and
\[
I(\hat\omega):=\big\{J_a-d\sigma_a:\ d\in(\delta,\min(2\delta,E_R-|S_R|))\big\},
\]
a nonempty open interval because $\delta>0$ and $E_R-|S_R|>E_R-E'=\delta$.
Here the fact that the infimum is not attained enters: if $\delta$ were $0$ the interval would be empty, and $\delta>0$ holds on $\hat G_3$ because (G4) was imposed at every earlier stage.
Let $\hat\omega'=(J'_a,y)$ with $J'_a=J_a-d\sigma_a$ and $\hat\omega'\in\Omega^{\mathrm{good}}_\Lambda$. Then:
\begin{itemize}[nosep]
\item \emph{Both states are unchanged.} For $\gamma\in\{\alpha,\beta\}$, Theorem~\ref{thm:L3} at $\hat\omega$ with $e=a\in R$ gives $F^\gamma_a\ge\min(\mg,\max(F^\gamma_{b_1},F^\gamma_{b_4}),E_\gamma(\cL))$, where $\mg>2\delta>d$, $F^\gamma_{b_1}\ge\varphi(b_1)>2\delta>d$ and $E_\gamma(\cL)=E_R\pm S_R\ge E_R-|S_R|>d$. So $F^\gamma_a>d$, and Lemma~\ref{lem:L4}(b) applies to both factors.
\item \emph{$R$ drops below the old infimum.} $W$ and $\cC$ are unchanged, $E_R(\hat\omega')=E_R-d<E_R-\delta=E'(\hat\omega)$, and every $R'\in\cC$ with $a\notin R'$ has $E_{R'}(\hat\omega')=E_{R'}(\hat\omega)\ge E'(\hat\omega)$.
\end{itemize}
Hence, for every rational $q'\in(E_R(\hat\omega'),E'(\hat\omega))$, the family $\{R'\in\cC:E_{R'}(\hat\omega')<q'\}$ contains $R$ and each of its members contains $a$, i.e.\ $a\in U_{q'}(\hat\omega')$.
So $\hat\omega'\in\hat G_4:=\Omega^{\mathrm{good}}_\Lambda\cap\bigcup_{q'\in\mathbb Q}\{a\in U_{q'}\}$, and Lemma~\ref{lem:resample} gives $P_\Lambda(\hat G_4)>0$.

\emph{Step~5 (contradiction).}
By Lemma~\ref{lem:recon}, $\M\big(\bigcup_{q'\in\mathbb Q}\{a\in U_{q'}\}\big)\ge P_\Lambda(\hat G_4)>0$ for the true objects, so $\M(U_{q'}\neq\emptyset)>0$ for some rational $q'$, contradicting Lemma~\ref{lem:N}(iii). Hence $\M(G_0)=0$.

\emph{Conclusion.} $\M$-almost surely on $\cW\cap\{\cC\neq\emptyset\}$, $E'_\cC\le0$. Since $E_R>0$ for every pseudo-rung (Lemma~\ref{lem:L1}), $E'_\cC=0$, and the infimum is not attained by Lemma~\ref{lem:N}(ii) (or because every value is positive). \qed

\begin{remark}[Scope]\label{rem:scope}
The torus construction is used in two places: Lemma~\ref{lem:droplet} and Theorem~\ref{thm:L3} are transferred from finite volume through Lemma~\ref{lem:transfer}, and translation invariance comes from Lemma~\ref{lem:limits}.
For other translation-invariant excitation measures, such as averages over translates \cite[\S2.3]{NS01} or the measure $\mu^*$ of \cite[\S3.2]{ADNS10}, Lemma~\ref{lem:droplet} and Theorem~\ref{thm:L3} would have to be derived again from infinite-volume properties; we do not do this.
\end{remark}

\section{Proof of Corollary~\ref*{cor:A}}\label{sec:cor-proofs}

(a) Apply Theorem~\ref{thm:A} to the class $\PR$, which is nonempty on $\cW$ by Proposition~\ref{cor:straddle}(i).

(b) Fix $k\ge1$. The class $\cC_k:=\{R\in\PR:\spn(R)\ge k\}$ is nonempty on $\cW$ (apply Proposition~\ref{cor:straddle}(i) to any arc with $k$ edges), so Theorem~\ref{thm:A} gives $\inf_{\cC_k}E_R=0$.
For $\ell\ge1$, $\cC_{k,\ell}:=\{R\in\cC_k:|R|\le\ell\}$ is a class. Let $\ell(k):=\min\{\ell:\cC_{k,\ell}\neq\emptyset\}$; it is finite because $\cC_k=\bigcup_\ell\cC_{k,\ell}\neq\emptyset$, and it is a translation-invariant function of $(\alpha,\beta)$.
For $\ell\ge\ell(k)$, $\cC_{k,\ell}\neq\emptyset$ and Theorem~\ref{thm:A} gives infimum $0$.
Theorem~\ref{thm:A} is applied to the countably many classes $\cC_k$ and $\cC_{k,\ell}$; since the infimum is not attained, there are infinitely many such pseudo-rungs, with energies tending to $0$.

(c) Fix $k\ge1$ and a rational $\varepsilon>0$. By (b) there is $R$ with $\spn(R)\ge k$ and $E_R<\varepsilon$. By Lemma~\ref{lem:L1}, $|S_R|<E_R<\varepsilon$, and for $b\in\arc(R)$, $F^\alpha_b\le E_R+S_R<2\varepsilon$, $F^\beta_b\le E_R-S_R<2\varepsilon$ and $F^\alpha_b+F^\beta_b\le2E_R<2\varepsilon$.
For $b\in W$, $\sigma^\alpha_b=-\sigma^\beta_b$, and by Lemma~\ref{lem:box}(b), $\sigma^\alpha_b=\sgn(J_b-C_b(\alpha))$ and $\sigma^\beta_b=\sgn(J_b-C_b(\beta))$; so $J_b$ lies strictly between $C_b(\alpha)$ and $C_b(\beta)$ and $|C_b(\alpha)-C_b(\beta)|=F^\alpha_b+F^\beta_b<2\varepsilon$.
The arc has $\spn(R)\ge k$ bonds; there are countably many pairs $(k,\varepsilon)$, and every $\varepsilon>0$ exceeds a rational one.

(d) By Lemma~\ref{lem:L1}, $E_R-|S_R|=\min(E_R+S_R,E_R-S_R)=\min(E_\alpha(\cL_R),E_\beta(\cL_R))>0$ and $\varphi(b)\le E_R-|S_R|$ for $b\in\cL_R$. Since $E_R-|S_R|\le E_R$, (a) gives infimum $0$, which is not attained because every value is positive. \qed

\part{Half-plane critical contours}\label{part:II}

\section{Setting in the half-plane}\label{sec:setting-II}

Throughout Part~II, $\mu$ satisfies \Lp\ unless stated otherwise, and $E:=E(\Hh)$.
We write $\mathbb P,\mathbb E$ for probability and expectation under $\nu$ (and under $\nu\otimes\mu$ when an independent $J'_b$ is added).

\subsection{Lattice, dual, windows}

Horizontal edges are $h_{x,y}:=\langle(x,y),(x+1,y)\rangle$ and vertical edges $v_{x,y}:=\langle(x,y),(x,y+1)\rangle$, $x\in\Z$, $y\ge0$; both have \emph{height} $y$.
Row $k$ is $R_k:=\{h_{x,k}:x\in\Z\}$ and the vertical row is $R'_k:=\{v_{x,k}:x\in\Z\}$.
For $V\subset\Hh$, $E(V)$ is the set of edges with both endpoints in $V$ and $\partial V$ the set of edges with exactly one endpoint in $V$.
A \emph{window} is a finite $U\subset\Hh$; it is \emph{connected} if $(U,E(U))$ is. We write $U_j:=[-j,j]\times[0,j]$ (connected windows exhausting $\Hh$) and $U+t:=\{(x+t,y):(x,y)\in U\}$.
$\mathrm{dist}_\Hh$ is the graph distance, and for edges $e,f$, $d(e,f):=\min\{\mathrm{dist}_\Hh(u,w):u\in e,\ w\in f\}$.

For $V\subset\Hh$, $\tS_V:=\{\pm1\}^V/\{\pm1\}$; for $\alpha\in\tS_V$ and $e=\langle u,w\rangle\in E(V)$, $\alpha_e:=\alpha_u\alpha_w$ and the restriction $\alpha|_U\in\tS_U$ ($U\subset V$) are well defined. $\tS_\Hh$ is compact metrisable. The \emph{interface} of $\alpha,\beta\in\tS_\Hh$ is $\alpha\symdiff\beta:=\{e\in E:\alpha_e\neq\beta_e\}$.

\begin{lemma}\label{lem:fact-conn}
If $U$ is connected, then $\alpha|_U\neq\beta|_U$ if and only if $(\alpha\symdiff\beta)\cap E(U)\neq\emptyset$. For every $U$, $(\alpha\symdiff\beta)\cap E(U)\neq\emptyset$ implies $\alpha|_U\neq\beta|_U$.
\end{lemma}

\begin{proof}
Pick representatives. If $\alpha_e=\beta_e$ on $E(U)$, then $\alpha_u\beta_u=\alpha_w\beta_w$ for every $\langle u,w\rangle\in E(U)$, so $\alpha\beta$ is constant on each component of $(U,E(U))$; if $U$ is connected, $\alpha|_U=\pm\beta|_U$. If $\alpha_e\neq\beta_e$ for some $e\in E(U)$, the restrictions differ modulo flip.
\end{proof}

\emph{Dual half-plane} \cite[pp.~2--3]{ADNS10}. $\Hh^*$ has vertices $(x+\frac12,y-\frac12)$, $(x,y)\in\Hh$; $X^*:=\{(x+\frac12,-\frac12):x\in\Z\}$, and the \emph{plaquette vertices} are $p_{x,y}:=(x+\frac12,y+\frac12)$, $y\ge0$.
The dual edge $h^*_{x,y}$ joins $(x+\frac12,y-\frac12)$ to $(x+\frac12,y+\frac12)$, and $v^*_{x,y}$ joins $(x-\frac12,y+\frac12)$ to $(x+\frac12,y+\frac12)$. Hence:
\begin{itemize}[nosep]
\item every point of $X^*$ has degree $1$ in $\Hh^*$ (its only edge is $h^*_{x,0}$), and no dual edge joins two points of $X^*$;
\item horizontal dual edges (duals of vertical edges) lie at heights at least $\frac12$;
\item $p_{x,y}$ is incident exactly to the duals of the four edges of the plaquette with corners $(x,y),(x+1,y),(x,y+1),(x+1,y+1)$, namely $h_{x,y},h_{x,y+1},v_{x,y},v_{x+1,y}$;
\item two dual edges share a dual vertex if and only if their primal edges lie on a common plaquette; then $|d(e,b)-d(f,b)|\le1$ for every edge $b$, since every endpoint of $f$ is within distance $1$ of an endpoint of $e$.
\end{itemize}
A set $\Gamma\subset E$ is identified with the subgraph of $\Hh^*$ formed by $\{e^*:e\in\Gamma\}$ and their endpoints; degree, component, path, cycle and ray refer to this subgraph.
A set of dual edges \emph{lies in a horizontal strip} if the heights of its dual vertices are bounded, and \emph{in a vertical strip} if their horizontal coordinates are bounded.

\emph{Translations.} $\theta(x,y):=(x+1,y)$, $(\theta J)_e:=J_{\theta^{-1}e}$, $(\theta\alpha)_z:=\alpha_{\theta^{-1}z}$; then $(\theta^{-x}\alpha)|_U$ corresponds to $\alpha|_{U+x}$ under the shift, and $\nu$ is $\theta$-invariant.

\subsection{Couplings attached to an edge}

For an edge $b$ let $\Omega_b:=\R^{E\setminus\{b\}}$, $\nu_b:=\mu^{\otimes(E\setminus\{b\})}$ and $J_{\neq b}:=(J_e)_{e\neq b}\in\Omega_b$; for $\omega\in\Omega_b$ and $t\in\R$, $(\omega,t)\in\R^E$ is the configuration with $J_b=t$, and $J(b,t):=(J_{\neq b},t)$.
For $b=\langle x,y\rangle$, $S^x_b$, $S_b$ and $\widehat S_b$ are as in Section~\ref{sec:intro-II}; they are functions of $J_{\neq b}$, and $\widehat S_b$ is a sum of at most $6$ terms, so
\begin{equation}\label{eq:Shat}
\Pp(\widehat S_b>M)\le6\mu(|J|>M/6).
\end{equation}

\subsection{Ground states}

Every GSP lies in $\tG(J)$. The set $\{(J,\sigma):\sigma\in\tG(J)\}$ is closed in $\R^E\times\tS_\Hh$ (an intersection of closed conditions on finitely many coordinates), and $\sigma\in\tG(\theta J)$ if and only if $\theta^{-1}\sigma\in\tG(J)$.
In the definition of $\tG^{\pm b}(J_{\neq b})$, $b\notin\partial S$ if and only if $S\cap\{x,y\}\in\{\emptyset,\{x,y\}\}$, so these conditions do not involve $J_b$.

\begin{lemma}[Single-site stability {\cite[Prop.~2.6, p.~9]{ADNS10}, \cite[eq.~(9), p.~10]{AD14}}]\label{lem:single-site}
If $\sigma$ satisfies $\sum_{f\ni v}J_f\sigma_f\ge0$ at a vertex $v$, and $e\ni v$ has $|J_e|>\sum_{f\ni v,f\neq e}|J_f|$, then $\sigma_e=\sgn J_e$.
\end{lemma}

\begin{proof}
Otherwise $\sum_{f\ni v}J_f\sigma_f\le-|J_e|+\sum_{f\ni v,f\neq e}|J_f|<0$.
\end{proof}

\subsection{ADNS boxes and excitation measures}

For $n\ge1$, $\Lambda_n:=[-n,n]\times[0,2n]$. The \emph{cylinder graph} $G_n$ has vertex set $\Lambda_n$ and edge set $E_n:=E(\Lambda_n)\cup\{w_0,\dots,w_{2n}\}$, where the wrap edge $w_y$ joins $(n,y)$ and $(-n,y)$ and carries the coupling $J_{w_y}:=J_{h_{n,y}}$ \cite[\S1.2]{P3} ($h_{n,y}\notin E(\Lambda_n)$). Since $2n+1\ge3$, $G_n$ is simple and connected. The periodic energy is $H_n(\sigma):=-\sum_{e\in E_n}J_e\sigma_e$, $\sigma\in\{\pm1\}^{\Lambda_n}$; top and bottom are free.
For $S\subset\Lambda_n$ let $\partial_nS$ be its edge boundary in $G_n$ and $\sigma^S$ the configuration $\sigma$ with the spins of $S$ flipped; then
\begin{equation}\label{eq:flip}
H_n(\sigma^S)-H_n(\sigma)=2\sum_{e\in\partial_nS}J_e\sigma_e .
\end{equation}
The cylinder edges of $G_n$ in row $k$, $w_k$ included, form $R^n_k$.

\emph{Excitation measures} \cite[Def.~7.3]{P3}, after \cite[pp.~6--7]{ADNS10}. For finite $A\subset\Lambda_n$ not meeting the left, right and top layers and $\eta_A\in\tS_A$, $\alpha^{\eta_A}_n$ is the class of the minimisers of $H_n$ subject to $\sigma|_A\in\{\eta_A,-\eta_A\}$, and $\Dext_n(\eta_A,\eta'_A)$ is the exterior energy difference; $K^\#_n$ is the joint law of $J$ and of all these data, and $K^\#$ denotes any subsequential limit (in finite-dimensional distributions). For $A=\{x,y\}$ and $b=\langle x,y\rangle$ the two classes of $\tS_A$ are written $\pm b$, the excited states are $\alpha^{\pm b}$, and $C_b:=\frac12\Dext(+b,-b)$ \cite[eq.~(9), p.~8]{ADNS10}. We write $\alpha^{\pm b}_n$ and $\alpha_n$ for the excited states and the GSP of $\Lambda_n$.

\subsection{Cited inputs}

\begin{enumerate}[label=(I\arabic*),nosep]
\item \cite[Thm.~1.1, p.~4; Thm.~1.2, p.~4; Thm.~2.2, p.~5]{ADNS10}, as summarised in \cite[\S7.1]{P3}. The laws $K_n$ of $(J,\alpha_n)$ converge in finite-dimensional distributions to $K=\nu(dJ)\,\delta_{\alpha(J)}(d\alpha)$ for a Borel map $\alpha:\R^E\to\tS_\Hh$, fixed once and for all, with $\alpha(J)$ a GSP for $\nu$-almost every $J$. The $(J,\alpha^{\eta_\emptyset})$-marginal of any $K^\#$ is a subsequential limit of $(K_n)$, hence equals $K$: $K^\#$-almost surely, $\alpha^{\eta_\emptyset}=\alpha(J)$.
\item \cite[Lemma~7.1]{P3}. $\alpha(\theta J)=\theta\alpha(J)$ $\nu$-almost surely; applying this at $\theta^tJ\sim\nu$ and at $\theta^{-1}J\sim\nu$ gives $\alpha(\theta^tJ)=\theta^t\alpha(J)$ $\nu$-almost surely for every $t\in\Z$.
\item \cite[Lemma~7.6]{P3}, from \cite[Lemma~2.4, p.~7]{ADNS10}. The $J$-marginal of $K^\#$ is $\nu$, and $K^\#$-almost surely, for every finite $A$:
(K1) $\sum_{e\in\partial S}J_e\alpha^{\eta_A}_e>0$ for every $\eta_A$ and every finite nonempty $S\subset\Hh\setminus A$;
(K3) the data for $A$ together with $J_{E\setminus E(A)}$ are independent of $J_{E(A)}$;
(K4) for $A'\subset A$, $\alpha^{\eta_{A'}}=\alpha^{\eta^*_A}$ for $\eta^*_A$ a minimiser of $\eta_A\mapsto\Dext(\eta_A,\eta_0)+h(\eta_A,\eta_0,J_A)$ over the $\eta_A$ extending $\eta_{A'}$, where $h(\eta,\eta',J_A):=H_{J_A}(\eta)-H_{J_A}(\eta')$ and $H_{J_A}(\eta):=-\sum_{e\in E(A)}J_e\eta_e$; for connected $A$ the minimiser is almost surely unique;
(K5) $|\Dext(\eta_A,\eta'_A)|\le2\sum_{e\in\partial A}|J_e|$.
\item \cite[paragraph after Lemma~7.4]{P3}. $(K^\#_n)$ is tight.
\item \cite[Cor.~1.8(i)]{P3}. $\Pp(\alpha_n|_U\neq\alpha(J)|_U)\to0$ for every window $U$.
\item \cite[Thm.~1.1, p.~3]{AD14}, for a continuous coupling law with support $\R$ \cite[p.~2]{AD14}. On $\Hh$ (\cite{AD14} write $\Z\times\mathbb N$), $|G(J)|$ is either $2$ with $\nu$-probability one or $\infty$ with $\nu$-probability one.
\end{enumerate}
An event that depends on $J$ only has the same probability under $K^\#$ and under $\nu$.
The results of \cite{P3} cited here are stated there for symmetric atomless laws with unbounded support, which includes \Lp.

\begin{remark}[Points inherited from \cite{ADNS10}]\label{rem:inherited}
The results of Part~II that involve $\alpha$, the excited states or $\Gamma_b$ rest on \cite[Thm.~2.2]{ADNS10} through (I1)--(I5) and take as given the points recorded in \cite[Remark~7.7]{P3}; the statements of Proposition~\ref{prop:D} about $G(J)$ alone (the first sentences of (D1) and of (D2)) and the lemmas of Section~\ref{sec:lemmas-II} do not use \cite[Thm.~2.2]{ADNS10}.
\end{remark}

\begin{remark}[What the arguments use]\label{rem:uses}
Beyond (I1)--(I6), the arguments below use: that $\mu$ is atomless (Lemma~\ref{lem:fv-hp}, Propositions~\ref{prop:A} and~\ref{prop:B}); that $m_M>0$ and $\mu((-\infty,-M))>0$ for every $M$ (Propositions~\ref{prop:A} and~\ref{prop:C}); that $\supp\mu=\R$ (the identification $C_b=\widehat C_b(J_{\neq b})$ in Proposition~\ref{prop:A}, and Proposition~\ref{prop:E}(b)--(e)); and \cite[Thm.~1.1]{AD14} (Proposition~\ref{prop:E}(d) only).
Symmetry enters through (I1)--(I5) and the constant in Proposition~\ref{prop:C}; without it the argument of Proposition~\ref{prop:C}(i) gives $\varepsilon/(\mu((M,\infty))\mu((-\infty,-M)))$ in place of $\varepsilon/m_M^2$.
The first sentence of (D2) uses no input from \cite{ADNS10} and only that $\supp\mu$ is unbounded.
\end{remark}

\section{Finite-volume and topological lemmas}\label{sec:lemmas-II}

\begin{lemma}[Approximation and bounded densities]\label{lem:bd}
Let $\mathcal S:=\R^E\times\tS_\Hh$.
\begin{enumerate}[label=(\alph*),nosep]
\item For every window $U$, every Borel $F:\R^E\to\tS_U$ and every $\varepsilon>0$ there are a finite $E'\subset E$ and a Borel $f:\R^{E'}\to\tS_U$ with $\nu(f(J_{E'})\neq F(J))<\varepsilon$.
\item Let $P,P_1,P_2,\dots$ be Borel probability measures on $\mathcal S$ with $J$-marginal $\nu$ and $P_k\to P$ weakly (equivalently, in finite-dimensional distributions). Then for every window $U$ and every Borel $F:\R^E\to\tS_U$, $P_k(\sigma|_U\neq F(J))\to P(\sigma|_U\neq F(J))$.
\item Consequently, if every subsequence of a sequence $(P_n)$ of such measures has a further subsequence converging to the law of $(J,\mathsf G(J))$, $J\sim\nu$, for a Borel $\mathsf G:\R^E\to\tS_\Hh$, then $P_n(\sigma|_U\neq\mathsf G(J)|_U)\to0$ for every window $U$.
\end{enumerate}
\end{lemma}

This is the argument of \cite[Lemma~10.1]{P3}; the proof is in Appendix~\ref{app:hp}.

\begin{lemma}[Finite volume, one bond]\label{lem:fv-hp}
Let $n\ge1$ and $b=\langle x,y\rangle\in E_n$. Write $H_n(\sigma)=-J_b\sigma_b+H'_n(\sigma)$, so that $H'_n$ does not involve $J_b$; let $\Sigma^t:=\{\sigma\in\{\pm1\}^{\Lambda_n}:\sigma_x\sigma_y=t\}$, $t=\pm1$, and compute $S^x_b,S_b,\widehat S_b$ in $G_n$. For $\nu$-almost every $J$:
\begin{enumerate}[label=(\roman*),nosep]
\item for $t=\pm1$ the minimisers of $H_n$ on $\Sigma^t$ form one class $\alpha^{tb}_n\in\tS_{\Lambda_n}$, the minimisers of $H_n$ form one class $\alpha_n$, and $\alpha^{\pm b}_n$ are functions of $J_{\neq b}$;
\item with $a^t:=\min_{\Sigma^t}H'_n$ and $C_{n,b}:=(a^+-a^-)/2$ (a function of $J_{\neq b}$): $\alpha_n=\alpha^{+b}_n$ if $J_b>C_{n,b}$, $\alpha_n=\alpha^{-b}_n$ if $J_b<C_{n,b}$, $J_b\neq C_{n,b}$, and $|C_{n,b}|\le S_b\le\widehat S_b$;
\item for $t=\pm1$, $\sigma^t$ a representative of $\alpha^{tb}_n$, and every $S\subset\Lambda_n$ with $S\notin\{\emptyset,\Lambda_n\}$ and $S\cap\{x,y\}\in\{\emptyset,\{x,y\}\}$: $\sum_{e\in\partial_nS}J_e\sigma^t_e>0$;
\item if the representatives satisfy $\sigma^+_x=\sigma^-_x$ and $D:=\{z\in\Lambda_n:\sigma^+_z\neq\sigma^-_z\}$, then $x\notin D\ni y$, the induced subgraphs $G_n[D]$ and $G_n[\Lambda_n\setminus D]$ are connected, and $\Gamma_{n,b}:=\{e\in E_n:(\alpha^{+b}_n)_e\neq(\alpha^{-b}_n)_e\}=\partial_nD$.
\end{enumerate}
When $\{x,y\}$ avoids the left, right and top layers, $\alpha^{\pm b}_n$ are the excited states of $K^\#_n$, and
\[
\Dext_n(+b,-b)=a^+-a^-=2C_{n,b}.
\]
\end{lemma}

\begin{proof}
(i) There are finitely many configurations. Let $\sigma,\sigma'\in\Sigma^t$ with $\sigma'\notin\{\sigma,-\sigma\}$. Since $G_n$ is connected and $\sigma\sigma'$ is not constant, some edge $f$ has $\sigma_f\neq\sigma'_f$, and $f\neq b$ because $\sigma_b=\sigma'_b=t$. Then $H'_n(\sigma)-H'_n(\sigma')=-\sum_{e\neq b}J_e(\sigma_e-\sigma'_e)$ has coefficient $\mp2$ on $J_f$; given the other couplings it vanishes for exactly one value of $J_f$, which has $\mu$-probability $0$, and by Fubini a tie has probability $0$.
On $\Sigma^t$, $H_n=-J_bt+H'_n$, so the constrained minimisers of $H_n$ and $H'_n$ coincide; they form one class almost surely, and this class depends only on $J_{\neq b}$. The same argument without the constraint ($f$ may now be $b$) gives a unique class $\alpha_n$.

(ii) $\min_{\Sigma^+}H_n=-J_b+a^+$ and $\min_{\Sigma^-}H_n=J_b+a^-$, so $\alpha_n\in\Sigma^+$ if and only if $J_b>C_{n,b}$. $C_{n,b}$ is a function of $J_{\neq b}$, independent of $J_b$, so $\Pp(J_b=C_{n,b})=0$. Flipping the spin at $x$ is a bijection $\Sigma^+\to\Sigma^-$ and, by \eqref{eq:flip} applied to $H'_n$, changes $H'_n$ by $2\sum_{f\ni x,f\neq b}J_f\sigma_f$, of absolute value at most $2S^x_b$. Hence $a^-\le a^++2S^x_b$ and $a^+\le a^-+2S^x_b$, so $|C_{n,b}|\le S^x_b$; the same with $y$.

(iii) Flipping $S$ preserves $\sigma_x\sigma_y$, so $(\sigma^t)^S\in\Sigma^t$, and it is not $\pm\sigma^t$ since $S\notin\{\emptyset,\Lambda_n\}$. By (i) it is not a minimiser, so $H_n((\sigma^t)^S)>H_n(\sigma^t)$, which is the claim by \eqref{eq:flip}.

(iv) $\sigma^+_x\sigma^+_y=1$, $\sigma^-_x\sigma^-_y=-1$ and $\sigma^+_x=\sigma^-_x$ give $\sigma^-_y=-\sigma^+_y$, so $y\in D$ and $x\notin D$. Writing $\sigma^-=\tau\sigma^+$ with $\tau=-1$ on $D$ and $+1$ off $D$, $\sigma^-_e\neq\sigma^+_e$ if and only if $e$ has exactly one endpoint in $D$; so $\Gamma_{n,b}=\partial_nD$.
For connectivity we use the argument of Arguin and Hanson \cite[Lemma~3.1, p.~6]{AH19}. Let $B$ be a component of $G_n[D]$ not containing $y$, or of $G_n[\Lambda_n\setminus D]$ not containing $x$. Then $B\cap\{x,y\}=\emptyset$, $B\neq\emptyset$ and $B\neq\Lambda_n$. An edge of $\partial_nB$ joins $B$ to a vertex outside $B$, which cannot lie on the same side of $D$ as $B$; so $\partial_nB\subset\partial_nD$ and $\sigma^-_e=-\sigma^+_e$ on $\partial_nB$. By (iii) for $t=+1$ and $t=-1$, $\sum_{\partial_nB}J_e\sigma^+_e>0$ and $\sum_{\partial_nB}J_e\sigma^-_e=-\sum_{\partial_nB}J_e\sigma^+_e>0$, a contradiction.

For the last sentence: with $A=\{x,y\}$, $H_{J_A}(\pm b)=\mp J_b$, so $H_n(\alpha^{\pm b}_n)-H_{J_A}(\pm b)=a^\pm$ and $\Dext_n(+b,-b)=a^+-a^-$.
\end{proof}

\begin{lemma}[Minimal cuts]\label{lem:bonds}
Let $G=(V,E_G)$ be a finite connected graph and $\emptyset\neq D\subsetneq V$ with $G[D]$ and $G[V\setminus D]$ connected. If $S\subset V$ and $\emptyset\neq\partial S\subseteq\partial D$, then $S\in\{D,V\setminus D\}$; in particular $\partial S=\partial D$.
\end{lemma}

\begin{proof}
An edge with both endpoints in $D$ is not in $\partial D$, hence not in $\partial S$, so its endpoints lie on the same side of $S$. As $G[D]$ is connected, $D\subset S$ or $D\cap S=\emptyset$; likewise for $V\setminus D$. So $S\in\{\emptyset,D,V\setminus D,V\}$, and $\partial S\neq\emptyset$ excludes $\emptyset$ and $V$.
\end{proof}

The faces of $G_n$ are the plaquettes $Q_{x,y}$ ($-n\le x\le n$, $0\le y\le2n-1$) with $\partial Q_{x,y}:=\{h^n_{x,y},h^n_{x,y+1},v_{x,y},v_{x\oplus1,y}\}$, where $x\oplus1:=x+1$ for $x<n$, $n\oplus1:=-n$ and $h^n_{x,y}$ is the cylinder edge from $(x,y)$ to $(x\oplus1,y)$ (so $h^n_{n,y}=w_y$), together with $f_{\mathrm{bot}}$ and $f_{\mathrm{top}}$, with $\partial f_{\mathrm{bot}}:=R^n_0$ and $\partial f_{\mathrm{top}}:=R^n_{2n}$.
Each edge lies in exactly two face boundaries. The \emph{dual} $G_n^*$ has the faces as vertices and, for each $e\in E_n$, a dual edge $e^*$ joining the two faces whose boundaries contain $e$. For $F\subset E_n$, $F^*:=\{e^*:e\in F\}$; for a subgraph $Z$ of $G^*_n$, $Z^\circ:=\{e:e^*\in Z\}$.

\begin{lemma}[The dual of a minimal cut of the cylinder]\label{lem:cyl}
\leavevmode
\begin{enumerate}[label=(\alph*),nosep]
\item The face boundaries span the cycle space of $G_n$ over $\mathrm{GF}(2)$.
\item For every cycle $Z$ of $G_n^*$, $Z^\circ=\partial_nS$ for some $\emptyset\neq S\subsetneq\Lambda_n$.
\item If $\emptyset\neq D\subsetneq\Lambda_n$ and $G_n[D]$, $G_n[\Lambda_n\setminus D]$ are connected, then $(\partial_nD)^*$ is the edge set of a cycle of $G_n^*$; in particular every face has $0$ or $2$ edges of $\partial_nD$ on its boundary.
\item Under the hypothesis of (c), if $Z$ is a cycle of $G_n^*$ with $Z^\circ\subseteq\partial_nD$, then $Z^\circ=\partial_nD$.
\end{enumerate}
\end{lemma}

The proof is in Appendix~\ref{app:hp}.

\emph{Local correspondence.} Let $F\subset E$ be finite. For $n\ge n_0(F)$, every edge of $F$ and every edge on a plaquette meeting $F$ lies in $E(\Lambda_n)$, has height at most $2n-2$ and has endpoints with $|x|\le n-1$. For such $n$ put $\iota(p_{x,y}):=Q_{x,y}$ for the plaquette vertices involved and $\iota(u):=f_{\mathrm{bot}}$ for $u\in X^*$. Then $\partial Q_{x,y}$ is the set of the four edges of the plaquette $p_{x,y}$ (no wrap edge occurs), and $e^*$ joins $u$ and $u'$ in $\Hh^*$ if and only if it joins $\iota(u)$ and $\iota(u')$ in $G_n^*$.
Consequently a finite simple cycle of plaquette vertices of $\Hh^*$ in this range is mapped to a cycle of $G_n^*$, and a finite simple path of $\Hh^*$ whose end vertices are distinct points of $X^*$ and whose internal vertices are plaquette vertices is mapped to a cycle of $G_n^*$ through $f_{\mathrm{bot}}$. (Such a path has at least two internal vertices, since $p_{x,0}$ is adjacent to only one point of $X^*$; so its image has length at least $3$ and passes once through $f_{\mathrm{bot}}$.)

\begin{lemma}[One end]\label{lem:one-end}
If $\Gamma\subset E$ is finite, the graph $(\Hh,E\setminus\Gamma)$ has exactly one infinite component $C_\infty$, and all other components are finite and finitely many.
\end{lemma}

\begin{proof}
Choose $r$ with every edge of $\Gamma$ inside $B_r:=[-r,r]\times[0,r]$. The vertices outside $B_r$ induce a connected subgraph of $(\Hh,E\setminus\Gamma)$: a vertex $(x,y)$ with $y>r$ joins $(x,r+1)$ vertically, row $r+1$ is a path, and a vertex $(x,y)$ with $y\le r$ and $|x|>r$ joins $(x,r+1)$ through vertices with the same $|x|>r$; none of these edges is in $\Gamma$. So $\Hh\setminus B_r$ lies in one component $C_\infty$, which is infinite, and every other component lies in $B_r$.
\end{proof}

\section{Excited states: proof of Proposition~\ref*{prop:A}}\label{sec:A}

\subsection{Essential values}

Fix $b=\langle x,y\rangle$ and the Borel version $\alpha$ of (I1). For $\omega\in\Omega_b$, a window $U$ and $s\in\tS_U$ put
\[
g^{+,U}_s(\omega):=\frac{\mu(\{t>S_b(\omega):\alpha(\omega,t)|_U=s\})}{\mu((S_b(\omega),\infty))},\qquad
g^{-,U}_s(\omega):=\frac{\mu(\{t<-S_b(\omega):\alpha(\omega,t)|_U=s\})}{\mu((-\infty,-S_b(\omega)))} .
\]
The denominators equal $m_{S_b(\omega)}>0$. By Tonelli, applied to $(\omega,t)\mapsto\1\{t>S_b(\omega)\}\1\{\alpha(\omega,t)|_U=s\}$, each $g^{\pm,U}_s$ is Borel.
Say that $\omega$ has a \emph{$+$essential value on $U$} if $g^{+,U}_s(\omega)=1$ for some (necessarily unique) $s=:a^{+,U}(\omega)$.
If $\omega$ has $+$essential values on every $U_j$, they are consistent, $a^{+,U_{j+1}}(\omega)|_{U_j}=a^{+,U_j}(\omega)$, because $\mu$-almost every $t>S_b(\omega)$ satisfies both $\alpha(\omega,t)|_{U_{j+1}}=a^{+,U_{j+1}}(\omega)$ and $\alpha(\omega,t)|_{U_j}=a^{+,U_j}(\omega)$, and this set of $t$ has positive measure.
Then there is a unique $a\in\tS_\Hh$ with $a|_{U_j}=a^{+,U_j}(\omega)$ for all $j$, and we set $A^{+b}(\omega):=a$; otherwise $A^{+b}(\omega)$ is the all-plus class. $A^{-b}$ is defined in the same way from $g^-$.
The set of $\omega$ with essential values on all $U_j$ is Borel, and on it each edge value $A^{+b}(\omega)_e$ is a Borel function of the $g$'s; so $A^{\pm b}$ are Borel.
The definition uses $\alpha$ only. If $\alpha'=\alpha$ $\nu$-almost everywhere, then by Fubini, for $\nu_b$-almost every $\omega$, $\alpha'(\omega,t)=\alpha(\omega,t)$ for $\mu$-almost every $t$, so the $g$'s, and hence $A^{\pm b}$, agree $\nu_b$-almost everywhere. In particular $A^{\pm b}$ do not depend on any excitation metastate.

\subsection{Proof}

Let $K^\#$ be any subsequential limit of the periodic excitation measures.

\emph{Step~1 (structure under $K^\#$).} Take $A=\{x,y\}$ in (I3); $E(A)=\{b\}$ and $A$ is connected. By (K3), $J_b$ is independent of $\mathcal Z:=(\alpha^{+b},\alpha^{-b},C_b,J_{\neq b})$, and $J_b\sim\mu$. By (K4) with $A'=\emptyset$ and $\eta_0=-b$, $\alpha^{\eta_\emptyset}=\alpha^{\eta^*}$ where $\eta^*$ minimises $\eta\mapsto\Dext(\eta,-b)+h(\eta,-b,J_b)$. Its value at $-b$ is $0$, and at $+b$ it is $2C_b+H_{J_A}(+b)-H_{J_A}(-b)=2C_b-2J_b$. The minimiser is almost surely unique, so almost surely $J_b\neq C_b$, and $\alpha^{\eta_\emptyset}=\alpha^{+b}$ if $J_b>C_b$, $\alpha^{\eta_\emptyset}=\alpha^{-b}$ if $J_b<C_b$. By (I1), $\alpha^{\eta_\emptyset}=\alpha(J)$ $K^\#$-almost surely.

\emph{Step~2 (bounds and boundary values).} For $n$ large, $\{x,y\}$ avoids the sides and the top of $\Lambda_n$, where the cylinder values of $S^x_b,S^y_b$ agree with those of $\Hh$. The events $\{|\Dext_n(+b,-b)|\le2S_b\}$ (Lemma~\ref{lem:fv-hp}(ii) and its last sentence), $\{(\alpha^{\pm b}_n)_b=\pm1\}$, and, for each finite $S\subset\Hh$ with $\{x,y\}\subset S$, $\{\sum_{e\in\partial S}J_e(\alpha^{\pm b}_n)_e\ge0\}$ (Lemma~\ref{lem:fv-hp}(iii), once $S\subset\Lambda_n$ lies away from the sides and top, so that $S\neq\Lambda_n$ and $\partial_nS=\partial S$) have $K^\#_n$-probability $1$. Each is a closed condition on finitely many coordinates, so by the portmanteau theorem it has $K^\#$-probability $1$. Thus $K^\#$-almost surely: $|C_b|\le S_b\le\widehat S_b$; $\alpha^{\pm b}_b=\pm1$; and $\sum_{\partial S}J_e\alpha^{\pm b}_e\ge0$ for every finite $S\supseteq\{x,y\}$ (countably many $S$). With (K1) for $A=\{x,y\}$: $\sum_{\partial S}J_e\alpha^{\pm b}_e>0$ for every finite nonempty $S$ with $S\cap\{x,y\}=\emptyset$.

\emph{Step~3 (identification).} Let $\mathcal E:=\{J_b>S_b(J_{\neq b})\text{ and }\alpha(J_{\neq b},J_b)\neq\alpha^{+b}\}$. On $\{J_b>S_b\}$, $J_b>C_b$ by Step~2, so $\alpha(J)=\alpha^{+b}$ $K^\#$-almost surely by Step~1, i.e.\ $K^\#(\mathcal E)=0$. Since $J_b\sim\mu$ is independent of $\mathcal Z$ and $\mathcal E$ is a measurable event of $(\mathcal Z,J_b)$, Fubini gives, for $\Law(\mathcal Z)$-almost every $w=(a^+,a^-,c,\omega)$,
\[
\mu(\{t>S_b(\omega):\alpha(\omega,t)\neq a^+\})=0 .
\]
Then $g^{+,U}_{a^+|_U}(\omega)=1$ for every window $U$, so $\omega$ has the $+$essential value $a^+|_U$ on every $U_j$ and $A^{+b}(\omega)=a^+$. Hence $\alpha^{+b}=A^{+b}(J_{\neq b})$ $K^\#$-almost surely. The same argument with $\{J_b<-S_b\}$ gives $\alpha^{-b}=A^{-b}(J_{\neq b})$.

\emph{Step~4 (consequences for $\nu$).} By Steps~1--3, $K^\#$-almost surely $\alpha(J)\in\{A^{+b}(J_{\neq b}),A^{-b}(J_{\neq b})\}$, with $\alpha(J)=A^{+b}$ on $\{J_b>S_b\}$ and $\alpha(J)=A^{-b}$ on $\{J_b<-S_b\}$ (as $|C_b|\le S_b$). These events depend on $J$ only, so they hold $\nu$-almost surely. By Step~2 and $\alpha^{\pm b}=A^{\pm b}(J_{\neq b})$, the properties in (iii) hold $K^\#$-almost surely; they depend on $J_{\neq b}$ only, so they hold $\nu_b$-almost surely. Since $A^{+b}_b=1\neq-1=A^{-b}_b$, $b\in\Gamma_b$.

\emph{Step~5 (the critical value).} By Steps~1 and~3 and $\alpha^{\pm b}_b=\pm1$, $K^\#$-almost surely $\alpha(J)_b=\sgn(J_b-C_b)$. By Fubini, for $\Law(\mathcal Z)$-almost every $w=(a^+,a^-,c,\omega)$, $\alpha(\omega,t)_b=\sgn(t-c)$ for $\mu$-almost every $t$. Define, for $\omega\in\Omega_b$,
\begin{align*}
\widehat C_b(\omega)&:=\inf\{q\in\mathbb Q:\mu(\{t>q:\alpha(\omega,t)_b=-1\})=0\},\\
\check C_b(\omega)&:=\sup\{q\in\mathbb Q:\mu(\{t<q:\alpha(\omega,t)_b=+1\})=0\}.
\end{align*}
They are Borel (Tonelli for each $q$; countable infimum and supremum). For $w$ as above, $\mu(\{t>q:\alpha(\omega,t)_b=-1\})$ equals $\mu((q,c))$ if $q<c$ and $0$ if $q\ge c$. Hence $\widehat C_b(\omega)\le c$; and if $q>\widehat C_b(\omega)$ is rational, there is a rational $q'<q$ with $\mu((q',c))=0$, so $\mu((q,c))=0$; letting $q\downarrow\widehat C_b(\omega)$, $\mu((\widehat C_b(\omega),c))=0$. Symmetrically $\check C_b(\omega)\ge c$ and $\mu((c,\check C_b(\omega)))=0$. Since $\supp\mu=\R$, a nonempty open interval has positive $\mu$-measure, so $\widehat C_b(\omega)=c=\check C_b(\omega)$. Thus $C_b=\widehat C_b(J_{\neq b})$ $K^\#$-almost surely, for every $K^\#$.
If $J_b>\widehat C_b(J_{\neq b})$ then $K^\#$-almost surely $J_b>C_b$ and $\alpha(J)=A^{+b}$; likewise for $J_b<\widehat C_b$; these events depend on $J$ only, so they hold $\nu$-almost surely.
Steps~1--5 prove (i)--(iii).

\emph{Step~6 (finite volume, (iv)).} By (I4) every subsequence of $(K^\#_n)$ has a further subsequence converging to some $K^\#$, and the law of $(J,\alpha^{+b}_n,\alpha^{-b}_n,\alpha_n)$ is the image of $K^\#_n$ under a continuous projection. By Step~3 and (I1), the image of $K^\#$ is the law of $(J,A^{+b}(J_{\neq b}),A^{-b}(J_{\neq b}),\alpha(J))$, the same for every $K^\#$; hence the laws converge along the full sequence. Lemma~\ref{lem:bd}(c), applied separately to $(J,\alpha^{+b}_n)$ and $(J,\alpha^{-b}_n)$, gives the convergence in probability on windows.

\emph{Step~7 ((v), the resampling form).}
($\Rightarrow$) Write $F=\{b_1,\dots,b_k\}$ and let $J^{(i)}$ be $J$ with the couplings on $b_1,\dots,b_i$ replaced by those of $J'$. Each $J^{(i)}\sim\nu$, and $J^{(i-1)},J^{(i)}$ agree off $b_i$. By part~(ii) of the proposition applied to $J^{(i-1)}$ and to $J^{(i)}$, almost surely both $\alpha(J^{(i-1)})$ and $\alpha(J^{(i)})$ lie in $\{A^{+b_i},A^{-b_i}\}(J^{(i)}_{\neq b_i})$, so $\alpha(J^{(i-1)})\symdiff\alpha(J^{(i)})\subset\Gamma_{b_i}(J^{(i)}_{\neq b_i})$, which is almost surely finite since $J^{(i)}_{\neq b_i}\sim\nu_{b_i}$. If $\alpha(J)_e\neq\alpha(J^{(k)})_e$, then $\alpha(J^{(i-1)})_e\neq\alpha(J^{(i)})_e$ for some $i$; so $\alpha(J)\symdiff\alpha(J^{(k)})$ is contained in the finite union.
($\Leftarrow$) Take $F=\{b\}$ and $J^{(1)}:=(J_{\neq b},J'_b)$. By part~(ii) of the proposition, almost surely on $\mathcal G:=\{J_b>S_b(J_{\neq b}),\ J'_b<-S_b(J_{\neq b})\}$, $\alpha(J)=A^{+b}(J_{\neq b})$ and $\alpha(J^{(1)})=A^{-b}(J_{\neq b})$, so $\alpha(J)\symdiff\alpha(J^{(1)})=\Gamma_b(J_{\neq b})$. Given $J_{\neq b}$, $\mathcal G$ has conditional probability $m_{S_b}\mu((-\infty,-S_b))=m_{S_b}^2>0$. So
\[
\Pp\big(\alpha(J)\symdiff\alpha(J^{(1)})\text{ infinite}\big)\ge\E\big[\1\{\Gamma_b\text{ infinite}\}\,m_{S_b}^2\big],
\]
and the left side is $0$. Hence $\Gamma_b$ is almost surely finite. \qed

\begin{remark}
Compare \cite[pp.~1--2]{ANS20}, where the critical value is described as depending on $\alpha$ and on all couplings except the one at the edge; Proposition~\ref{prop:A} states that the excited states themselves are functions of $J_{\neq b}$. We are not aware of an earlier statement of this.
The bound $|C_b|\le S_b$ is the excitation-metastate analogue of \cite[Cor.~2.8, p.~11]{AD14}; compare \cite[Prop.~2.6 and Fig.~1, p.~9]{ADNS10}.
\end{remark}

\section{Shape of critical contours: proof of Proposition~\ref*{prop:B}}\label{sec:B}

Fix $b$; $\Gamma_{n,b}$ is defined for $n\ge n_b$, with $b\in E(\Lambda_n)$.

\emph{Convergence on finite sets.} For $n$ large $F\subset E(\Lambda_n)$, and $\Gamma_{n,b}\cap F\neq\Gamma_b\cap F$ requires $\alpha^{+b}_n|_U\neq A^{+b}|_U$ or $\alpha^{-b}_n|_U\neq A^{-b}|_U$, where $U$ is the set of endpoints of $F$. Apply Proposition~\ref{prop:A}(iv).

(a) Fix a plaquette vertex $p$ and let $E_p$ be its four primal edges. By Lemma~\ref{lem:fv-hp}(iv) and Lemma~\ref{lem:cyl}(c) with the local correspondence, $|\Gamma_{n,b}\cap E_p|\in\{0,2\}$ for $n$ large. So $\Pp(|\Gamma_b\cap E_p|\notin\{0,2\})\le\Pp(\Gamma_{n,b}\cap E_p\neq\Gamma_b\cap E_p)\to0$.
For three distinct edges $f_1,f_2,f_3\in R_0$, for $n$ large they lie in $R^n_0=\partial f_{\mathrm{bot}}$, and by Lemma~\ref{lem:cyl}(c) at most two edges of $\partial f_{\mathrm{bot}}$ lie in $\Gamma_{n,b}$; so $\Pp(f_1,f_2,f_3\in\Gamma_b)\le\Pp(\Gamma_{n,b}\cap\{f_i\}\neq\Gamma_b\cap\{f_i\})\to0$. Countably many plaquettes and triples give (a). A point of $X^*$ has degree $1$ if and only if its edge $h_{x,0}$ lies in $\Gamma_b$.

\emph{Finite components.} Let $Q$ be a finite component of $\Gamma_b$. By (a), its plaquette vertices have degree $2$ in $Q$ and its $X^*$-vertices degree at most $1$; a finite connected graph of maximum degree $2$ is a cycle or a path, and the end vertices of a path have degree $1$, hence lie in $X^*$. $Q$ is not a single edge (its plaquette end would have degree $1$). So $Q$ is a simple cycle of plaquette vertices or a simple path between two distinct points of $X^*$ through plaquette vertices.

\emph{Claim: $\nu$-almost surely every finite component of $\Gamma_b$ contains $b^*$.} Let $F\subset E$ be finite and $\mathcal E_F:=\{\Gamma_b$ has a finite component $Q\subset F$ with $b\notin Q\}$, an event of $J_{\neq b}$. On the almost sure event of (a), such a $Q$ has one of the two shapes above. For $n\ge n_0(F)$, on $\mathcal E_F\cap\{\Gamma_{n,b}\cap F=\Gamma_b\cap F\}$ we have $Q\subseteq\Gamma_{n,b}$, and by the local correspondence $Q=Z^\circ$ for a cycle $Z$ of $G^*_n$; Lemma~\ref{lem:fv-hp}(iv) and Lemma~\ref{lem:cyl}(d) give $\Gamma_{n,b}=Q$, contradicting $b\in\Gamma_{n,b}=\partial_nD$. So $\Pp(\mathcal E_F)\le\Pp(\Gamma_{n,b}\cap F\neq\Gamma_b\cap F)\to0$, hence $\Pp(\mathcal E_F)=0$ for every $F$.

(b) Let $F$ be finite and $n$ large. On $\{Q_b\subset F\}\cap\{\Gamma_{n,b}\cap F=\Gamma_b\cap F\}$, $Q_b\subseteq\Gamma_{n,b}$ and, as above, $\Gamma_{n,b}=Q_b$. Hence for every finite $F'$,
\[
\Pp(Q_b\subset F,\ \Gamma_b\cap F'\neq Q_b\cap F')\le\Pp(\Gamma_{n,b}\cap F\neq\Gamma_b\cap F)+\Pp(\Gamma_{n,b}\cap F'\neq\Gamma_b\cap F')\to0,
\]
so $\Gamma_b=Q_b$ almost surely on $\{Q_b\subset F\}$; a union over an exhausting sequence of $F$ gives $\Gamma_b=Q_b$ almost surely on $\{Q_b\text{ finite}\}$, with the shape identified above. Finally, $\Pp(\Gamma_b\text{ finite},\ \Gamma_{n,b}\neq\Gamma_b)\le\Pp(\Gamma_b\text{ finite},\ \Gamma_b\not\subset F)+\Pp(\Gamma_{n,b}\cap F\neq\Gamma_b\cap F)$, since on $\{\Gamma_b\subset F\}\cap\{\Gamma_{n,b}\cap F=\Gamma_b\cap F\}$, $\Gamma_{n,b}=\Gamma_b$ by the previous sentence; choose $F$ large, then $n$ large.

(c) By the claim, if $Q_b$ is infinite, $\Gamma_b$ has no finite component. An infinite connected graph of maximum degree $2$ is a ray or a doubly infinite path, and the initial vertex of a ray has degree $1$, hence is a point of $X^*$. By (a) at most two points of $X^*$ have degree $1$, so there are at most two rays.

(d) Let $x_b$ be the larger absolute horizontal coordinate of the endpoints of $b$, and $d_n$ the graph distance between edges in $G_n$. For $n\ge n(r,b)$ and every edge $e$ with $d(e,b)\le r+1$ or $d_n(e,b)\le r+1$, $d_n(e,b)=d(e,b)$: a $G_n$-path from $b$ of length at most $r+1$ that avoids wrap edges is an $\Hh$-path, one that uses a wrap edge has length at least $n-x_b-1>r+1$, and $\Hh$-paths of length at most $r+1$ from $b$ stay in $\Lambda_n$ away from its top.
($\Leftarrow$) Suppose $\Gamma_b$ is almost surely finite and let $\varepsilon>0$. Choose $r_0$ with $\Pp(\Gamma_b\not\subset\{d\le r_0\})<\varepsilon$ and, by (b), $n_1\ge n(r_0,b)$ with $\Pp(\Gamma_{n,b}\neq\Gamma_b)<\varepsilon$ for $n\ge n_1$. On $\{\Gamma_{n,b}=\Gamma_b\subset\{d\le r_0\}\}$, $D_n\le r_0$, so $\Pp(D_n>r_0)<2\varepsilon$ for $n\ge n_1$. Each $D_n$ is finite, so for the finitely many $n_b\le n<n_1$ some $r_1$ has $\Pp(D_n>r_1)<\varepsilon$. With $r=\max(r_0,r_1)$, $\sup_n\Pp(D_n>r)<2\varepsilon$.
($\Rightarrow$) Suppose $(D_n)$ is tight; given $\varepsilon$, pick $r$ with $\sup_n\Pp(D_n>r)<\varepsilon$ and let $F:=\{e:d(e,b)=r+1\}$ (finite). For $n\ge n(r,b)$, on $\{D_n\le r\}$, $\Gamma_{n,b}\cap F=\emptyset$, so $\Pp(\Gamma_b\cap F\neq\emptyset)\le\varepsilon+\Pp(\Gamma_{n,b}\cap F\neq\Gamma_b\cap F)\to\varepsilon$. On $\{\Gamma_b\cap F=\emptyset\}$, $Q_b\subset\{d\le r\}$, because $d(b,b)=0$, $d$ changes by at most $1$ between dual-adjacent edges, and $Q_b$ is connected. So $\Pp(Q_b\text{ infinite})\le\varepsilon$ for every $\varepsilon$, $Q_b$ is almost surely finite, and $\Gamma_b=Q_b$ by (b). \qed

Compare \cite[p.~12, proof of Cor.~2.9]{ADNS10}, where the components through $b$ of critical contours are described as loops or doubly infinite paths; in the half-plane with free bottom, Proposition~\ref{prop:B} also has paths and rays ending on $X^*$.
The finite-volume connectivity in Lemma~\ref{lem:fv-hp}(iv) is \cite[Lemma~3.1, p.~6]{AH19}.

\section{Soft locality: proof of Proposition~\ref*{prop:C}}\label{sec:C}

(i) By Lemma~\ref{lem:bd}(a) with $F:=\alpha(\cdot)|_U$ there are a finite $E'$ and a Borel $f$ with $\Pp(f(J_{E'})\neq\alpha(J)|_U)<\varepsilon$; set $E_*:=E'$. For $t\in\Z$ put $f_t(J):=\theta^t[f((\theta^{-t}J)_{E'})]\in\tS_{U+t}$, a function of $J_{E'+t}$. By (I2) and the $\theta$-invariance of $\nu$, $\Pp(f_t(J)\neq\alpha(J)|_{U+t})=\Pp(f(J_{E'})\neq\alpha(J)|_U)<\varepsilon$.
Fix $t$ and $b\notin E'+t$, let $J'_b\sim\mu$ be independent of $J$, and $J':=(J_{\neq b},J'_b)\sim\nu$. Since $b\notin E'+t$, $f_t(J')=f_t(J)$, so
\[
\Pp\big(\alpha(J)|_{U+t}\neq\alpha(J')|_{U+t}\big)\le\Pp\big(\alpha(J)|_{U+t}\neq f_t(J)\big)+\Pp\big(\alpha(J')|_{U+t}\neq f_t(J')\big)<2\varepsilon .
\]
Let $\mathcal G:=\{\widehat S_b\le M\}\cap\big(\{J_b>M,\ J'_b<-M\}\cup\{J_b<-M,\ J'_b>M\}\big)$. On $\mathcal G$, $|J_b|>M\ge\widehat S_b\ge S_b$ and likewise for $J'_b$, so by Proposition~\ref{prop:A}(ii), applied to $J$ and to $J'$, which share $J_{\neq b}$, almost surely $\{\alpha(J),\alpha(J')\}=\{A^{+b},A^{-b}\}(J_{\neq b})$. By Lemma~\ref{lem:fact-conn}, on $\mathcal G\cap\{\Gamma_b\cap E(U+t)\neq\emptyset\}$, $\alpha(J)|_{U+t}\neq\alpha(J')|_{U+t}$. Since $J_b,J'_b$ are independent of $J_{\neq b}$, $\Gamma_b$ and $\widehat S_b$ are functions of $J_{\neq b}$, and $\mu$ is symmetric,
\[
\Pp\big(\mathcal G\cap\{\Gamma_b\cap E(U+t)\neq\emptyset\}\big)=2m_M^2\,\Pp\big(\widehat S_b\le M,\ \Gamma_b\cap E(U+t)\neq\emptyset\big).
\]
Hence $\Pp(\widehat S_b\le M,\ \Gamma_b\cap E(U+t)\neq\emptyset)\le\varepsilon/m_M^2$, and \eqref{eq:Shat} bounds $\Pp(\widehat S_b>M)$.

(ii) Take $E'$ and $f$ as in (i). By (I5) there is $N$ such that for $n\ge N$, $E'\cup E(U)\subset E(\Lambda_n)$ and $\Pp(\alpha_n|_U\neq\alpha(J)|_U)<\varepsilon$, so $\Pp(\alpha_n|_U\neq f(J_{E'}))<2\varepsilon$. Fix $n\ge N$, a cylinder edge $b\notin E'$ (a wrap edge $w_y$ carries $J_{h_{n,y}}$, and $h_{n,y}\notin E(\Lambda_n)\supset E'$), and $J'$ as above, agreeing with $J$ off $b$; $\alpha_n(J')$ is the GSP of $\Lambda_n$ at $J'$. Then $f(J'_{E'})=f(J_{E'})$ and $(J',\alpha_n(J'))$ has the law of $(J,\alpha_n(J))$, so $\Pp(\alpha_n(J)|_U\neq\alpha_n(J')|_U)<4\varepsilon$. On $\mathcal G$, with $\widehat S_b$ computed in $G_n$, Lemma~\ref{lem:fv-hp}(ii) gives $\{\alpha_n(J),\alpha_n(J')\}=\{\alpha^{+b}_n,\alpha^{-b}_n\}(J_{\neq b})$, so on $\mathcal G\cap\{\Gamma_{n,b}\cap E(U)\neq\emptyset\}$, $\alpha_n(J)|_U\neq\alpha_n(J')|_U$. As in (i), $2m_M^2\,\Pp(\widehat S_b\le M,\ \Gamma_{n,b}\cap E(U)\neq\emptyset)<4\varepsilon$, and \eqref{eq:Shat} holds in $G_n$ as well.

For every $\eta>0$ there is a finite $E_*$ with $\sup_t\sup_{b\notin E_*+t}\Pp(\Gamma_b\cap E(U+t)\neq\emptyset)\le\eta$: choose $M$ with $6\mu(|J|>M/6)<\eta/2$, then $\varepsilon<m_M^2\eta/2$ in (i).

(iii) Let $\eta>0$. Apply (i) in this form to $U:=\{(0,k),(1,k)\}$: there is a finite $E_*$ with $\Pp(h_{t,k}\in\Gamma_b)\le\eta$ whenever $b\notin E_*+t$. The set $\{t:b\in E_*+t\}$ has at most $|E_*|$ elements. Hence $\E|\Gamma_b\cap\{h_{x,k}:|x|\le N\}|\le|E_*|+(2N+1)\eta$, and $\limsup_NN^{-1}\E|\cdots|\le2\eta$ for every $\eta$. For vertical edges use $U:=\{(0,k),(0,k+1)\}$.

(iv) Let $U$ be a window, $F\subset E$ finite, and $U'\supset U$ a connected window. By Proposition~\ref{prop:A}(ii), almost surely $\alpha(J)\in\{A^{+b_t},A^{-b_t}\}$, so by Lemma~\ref{lem:fact-conn}
\[
\Pp\big(A^{+b_t}|_U\neq\alpha(J)|_U\ \text{or}\ A^{-b_t}|_U\neq\alpha(J)|_U\big)\le\Pp\big(A^{+b_t}|_{U'}\neq A^{-b_t}|_{U'}\big)=\Pp\big(\Gamma_{b_t}\cap E(U')\neq\emptyset\big).
\]
By (i) with the window $U'$, for every $\eta>0$ there is a finite $E_*$ with $\Pp(\Gamma_{b_t}\cap E(U')\neq\emptyset)\le\eta$ once $b_t\notin E_*$, i.e.\ for $|t|$ large. For bounded $\phi$ of $(J_F,\sigma|_U,\sigma'|_U)$, $|\E\phi(J_F,A^{+b_t}|_U,A^{-b_t}|_U)-\E\phi(J_F,\alpha|_U,\alpha|_U)|\le2\|\phi\|_\infty\eta$. By Proposition~\ref{prop:A}(i), under $K^\#$ the triple $(J,\alpha^{+b_t},\alpha^{-b_t})$ has the law of $(J,A^{+b_t},A^{-b_t})$. Ces\`aro averages of a convergent sequence converge to the same limit. \qed

\section{Blocking: proof of Proposition~\ref*{prop:D}}\label{sec:D}

\emph{Proof of (D1).} For $\sigma\in G(J)$ the condition $\sum_{f\ni v}J_f\sigma_f\ge0$ holds at every $v$ (take $S=\{v\}$ in the definition of $G(J)$), and Lemma~\ref{lem:single-site} applies.
By Proposition~\ref{prop:A}(iii), $\nu$-almost surely for every $b$ (countably many), $A^{\pm b}$ satisfy $\sum_{f\ni v}J_fA^{\pm b}_f>0$ at every vertex $v\notin\{x,y\}$ (take $S=\{v\}$); by Lemma~\ref{lem:single-site}, $A^{+b}_e=A^{-b}_e=\sgn J_e$, so $e\notin\Gamma_b$. \qed

This is \cite[eq.~(9), p.~10, and Cor.~2.10, p.~12]{AD14}, applied to $A^{\pm b}$; as there, the blocking vertex $v$ is not an endpoint of $b$.

\emph{Proof of (D2).} Since $\supp\mu$ is unbounded, $\mu(|J|>L)>0$ for every $L$, and $\mu(|J|\le K)>0$ for some $K$, which we fix. For every $L$ there is $T>L$ with $\mu(|J|\in(L,T])>0$, since $\mu(|J|\in(L,T])\uparrow\mu(|J|>L)$ as $T\to\infty$.

\emph{Blocking rows.} Fix integers $a\le a'$. Define thresholds backwards: $T_{a'+1}:=K$ and, for $x=a',a'-1,\dots,a$, $L_x:=T_{x+1}+2K$ and $T_x>L_x$ with $\mu(|J|\in(L_x,T_x])>0$. For $y\ge1$ let $\mathcal R_y(a,a')$ be the event that $|J_{h_{x,y}}|\in(L_x,T_x]$ for $a\le x\le a'$, $|J_{h_{a'+1,y}}|\le K$, and, for $a\le x\le a'$, the two vertical edges $v_{x+1,y}$ and $v_{x+1,y-1}$ at $(x+1,y)$ have $|J|\le K$.
On $\mathcal R_y(a,a')$, for each $a\le x\le a'$ the edge $h_{x,y}$ satisfies, at its endpoint $(x+1,y)$ (whose edges are $h_{x,y},h_{x+1,y},v_{x+1,y},v_{x+1,y-1}$), $\sum_{f\ni(x+1,y),f\neq h_{x,y}}|J_f|\le T_{x+1}+2K=L_x<|J_{h_{x,y}}|$: every $h_{x,y}$, $a\le x\le a'$, is blocked at $(x+1,y)$ (a \emph{magnitude chain} decreasing to the right).
$\mathcal R_y(a,a')$ depends on the horizontal edges of row $y$ and the vertical edges between rows $y-1,y$ and $y,y+1$, so $\mathcal R_y$ and $\mathcal R_{y'}$ are independent when $|y-y'|\ge2$; each has the same probability $\mu(|J|\le K)^{1+2(a'-a+1)}\prod_{x=a}^{a'}\mu(|J|\in(L_x,T_x])>0$. By the second Borel--Cantelli lemma applied to $(\mathcal R_{2j}(a,a'))_{j\ge1}$, almost surely $\mathcal R_y(a,a')$ occurs for infinitely many $y$. Intersecting over the countably many pairs $(a,a')$: almost surely, for all $a\le a'$, blocked rows over $[a,a']$ occur at arbitrarily large heights.

\emph{Blocking columns.} Fix $k\ge0$. Define $T_{k+1}:=K$ and, for $y=k,k-1,\dots,0$, $L_y:=T_{y+1}+2K$ and $T_y>L_y$ with $\mu(|J|\in(L_y,T_y])>0$. For $x\in\Z$ let $\mathcal C_x(k)$ be the event that $|J_{v_{x,y}}|\in(L_y,T_y]$ for $0\le y\le k$, $|J_{v_{x,k+1}}|\le K$, and, for $0\le y\le k$, the two horizontal edges $h_{x-1,y+1}$ and $h_{x,y+1}$ at $(x,y+1)$ have $|J|\le K$.
On $\mathcal C_x(k)$, for each $0\le y\le k$ the edge $v_{x,y}$ is blocked at its upper endpoint $(x,y+1)$, whose edges are $v_{x,y},v_{x,y+1},h_{x-1,y+1},h_{x,y+1}$: $\sum_{f\ni(x,y+1),f\neq v_{x,y}}|J_f|\le T_{y+1}+2K=L_y<|J_{v_{x,y}}|$.
$\mathcal C_x(k)$ depends on the edges of column $x$ and on the horizontal edges between columns $x-1,x$ and $x,x+1$; so $\mathcal C_x$ and $\mathcal C_{x'}$ are independent when $|x-x'|\ge2$, and by horizontal invariance all have the same positive probability. By the second Borel--Cantelli lemma along $x=2j$ and along $x=-2j$, $j\ge1$, almost surely blocked columns occur at arbitrarily large positive and negative $x$; intersect over $k$.

\emph{Crossing arguments.} Let $\Gamma$ be $\sigma\symdiff\sigma'$ ($\sigma,\sigma'\in G(J)$), or $\Gamma_b$; in the latter case use only blocked edges whose blocking vertex is not an endpoint of $b$, which holds for rows above the height of $b$ plus one and for columns with $|x|$ larger than the horizontal positions of $b$ plus one. By (D1), blocked edges are not in $\Gamma$. Let $C$ be an infinite component of $\Gamma$.
\begin{itemize}[nosep]
\item \emph{$C$ lies in no vertical strip.} Suppose all dual vertices of $C$ have horizontal coordinates in $[a+\frac12,a'+\frac12]$. Each such column contains finitely many dual vertices below any height, so $C$ has dual vertices at arbitrarily large heights. Let $h_0$ be the height of some dual vertex of $C$, and pick a blocked row $y$ over $[a,a']$ with $y-\frac12>h_0$ (and above $b$). A path in $C$ from height $h_0$ to a vertex above $y+\frac12$ has a step from height $y-\frac12$ to $y+\frac12$; it is a vertical dual edge at horizontal coordinate $x+\frac12\in[a+\frac12,a'+\frac12]$, i.e.\ $h^*_{x,y}$ with $a\le x\le a'$. But $h_{x,y}$ is blocked, so $h_{x,y}\notin\Gamma$: a contradiction.
\item \emph{$C$ lies in no horizontal strip.} Suppose all dual vertices of $C$ have height at most $k+\frac12$. Each height level contains finitely many dual vertices in any bounded horizontal range, so $C$ has dual vertices with arbitrarily large $|$horizontal coordinate$|$; say arbitrarily large positive (the other case is symmetric). Let $x_0+\frac12$ be the horizontal coordinate of some vertex of $C$ and pick a blocked column $x>x_0+1$ for $k$ (away from $b$). A path in $C$ from $x_0+\frac12$ to a vertex beyond $x+\frac12$ uses an edge between horizontal coordinates $x-\frac12$ and $x+\frac12$. Such an edge is horizontal, hence at a height $y+\frac12$ with $y\ge0$ ($X^*$ has no horizontal dual edges) and $y\le k$; it is $v^*_{x,y}$. But $v_{x,y}$ is blocked: a contradiction.
\end{itemize}
The almost sure event used (blocked rows and columns, and (D1)) does not depend on $\sigma,\sigma'$, so the statement holds simultaneously for all pairs; for $\Gamma_b$ it holds for all $b$ (countably many). \qed

\section{Coexistence interval: proof of Proposition~\ref*{prop:E}}\label{sec:E}

\begin{lemma}\label{lem:I-bounds}
For $\sigma\in\tG^{+b}\cup\tG^{-b}$, $-\max(S^x_b,S^y_b)\le I(\sigma)\le\min(S^x_b,S^y_b)$. In particular $I(\sigma)$ is finite, and $I(A^{\pm b})$ is a Borel function of $J_{\neq b}$.
\end{lemma}

\begin{proof}
Upper bound: take $A=\{x\}$ or $A=\{y\}$. Lower bound: let $A$ be finite with $x\in A$, $y\notin A$, and $A':=A\cup\{y\}$; then $b\notin\partial A'$, so $\sum_{\partial A'}J_e\sigma_e\ge0$. Edges not containing $y$ are in $\partial A$ if and only if they are in $\partial A'$. For $f\ni y$, $f\neq b$, with other endpoint $z$: if $z\in A$ then $f\in\partial A\setminus\partial A'$, and if $z\notin A$ then $f\in\partial A'\setminus\partial A$; and $b\in\partial A\setminus\partial A'$. Hence
\[
\sum_{\partial A\setminus\{b\}}J_e\sigma_e=\sum_{\partial A'}J_e\sigma_e+\sum_{f\ni y,f\neq b,z\in A}J_f\sigma_f-\sum_{f\ni y,f\neq b,z\notin A}J_f\sigma_f\ge-S^y_b .
\]
The case $y\in A$, $x\notin A$ gives $\ge-S^x_b$. Measurability: an infimum over countably many $A$ of functions of $J_{\neq b}$ and $A^{\pm b}(J_{\neq b})$.
\end{proof}

By Proposition~\ref{prop:A}(iii) and Lemma~\ref{lem:I-bounds}, $c^\pm_b$ are $\nu_b$-almost surely finite Borel functions of $J_{\neq b}$; they are the critical values of \cite[Lemma~2.6, eq.~(6), p.~8]{AD14} (where $\sigma_eC_e(J,\sigma)=-\inf\cdots$) applied to $A^{\pm b}$.

(a) Let $\omega$ be in the full-measure set of Proposition~\ref{prop:A}(iii), so that $A^{+b}\in\tG^{+b}$. For $\sigma:=A^{+b}(\omega)$, $\sigma\in\tG(J(b,t))$ if and only if $\sum_{\partial S}J(b,t)_e\sigma_e\ge0$ for every finite $S$. For $S$ with $b\notin\partial S$ this holds because $\sigma\in\tG^{+b}$, and it does not involve $t$. For $S$ with $b\in\partial S$ the sum is $t+\sum_{\partial S\setminus\{b\}}J_e\sigma_e$, which is nonnegative for all such $S$ if and only if $t\ge-I(\sigma)=c^+_b$. Likewise for $A^{-b}$, where $\sigma_b=-1$ and the condition reads $-t+\sum_{\partial S\setminus\{b\}}J_e\sigma_e\ge0$ for all such $S$, i.e.\ $t\le I(\sigma)=c^-_b$.

(b) By Proposition~\ref{prop:A}(ii), $\nu$-almost surely $J_b>\widehat C_b$ implies $\alpha(J)=A^{+b}(J_{\neq b})$. By (I1), $\alpha(J)$ is a GSP, so $\alpha(J)\in\tG(J)=\tG(J(b,J_b))$, and (a) gives $J_b\ge c^+_b$. Hence $\Pp(\widehat C_b<J_b<c^+_b)=0$. As $J_b\sim\mu$ is independent of the $J_{\neq b}$-measurable $\widehat C_b,c^+_b$, this probability is $\E[\mu((\widehat C_b,c^+_b))]$ (with $(u,v):=\emptyset$ if $u\ge v$), so $\mu((\widehat C_b,c^+_b))=0$ almost surely; a nonempty open interval has positive measure, so $c^+_b\le\widehat C_b$ almost surely. Symmetrically, $J_b<\widehat C_b$ implies $\alpha(J)=A^{-b}\in\tG(J)$, hence $J_b\le c^-_b$, so $\mu((c^-_b,\widehat C_b))=0$ and $\widehat C_b\le c^-_b$ almost surely.

(c) Suppose $\Gamma_b$ is finite. By Lemma~\ref{lem:one-end}, $(\Hh,E\setminus\Gamma_b)$ has one infinite component $C_\infty$ and finitely many finite ones. Choose representatives $\sigma^\pm$ of $A^{\pm b}$; on each component of $(\Hh,E\setminus\Gamma_b)$, $\sigma^+\sigma^-$ is constant (it is preserved along edges not in $\Gamma_b$), so after flipping $\sigma^-$ if necessary, $\sigma^+=\sigma^-$ on $C_\infty$. Then $D:=\{z:\sigma^+_z\neq\sigma^-_z\}$ is a union of finite components, hence finite, and, as in Lemma~\ref{lem:fv-hp}(iv), $\partial D=\Gamma_b\ni b$. $D$ is one of the sets in the infimum defining $I$, and $A^{-b}_e=-A^{+b}_e$ on $\partial D$, so
\[
c^+_b=-I(A^{+b})\ge-\sum_{\partial D\setminus\{b\}}J_eA^{+b}_e=\sum_{\partial D\setminus\{b\}}J_eA^{-b}_e\ge I(A^{-b})=c^-_b .
\]
With (b), $c^+_b=\widehat C_b=c^-_b$, and both inequalities are equalities.

(d) On $\{c^+_b<J_b<c^-_b\}$, (a) gives $A^{+b},A^{-b}\in\tG(J)$; they are distinct classes ($A^{+b}_b=1\neq-1=A^{-b}_b$), so $G(J)$ contains the four configurations $\pm\sigma^+,\pm\sigma^-$ and $|G(J)|\ge4$. Since $J_b$ is independent of the $J_{\neq b}$-measurable $c^\pm_b$, $\Pp(c^+_b<J_b<c^-_b)=\E[\mu((c^+_b,c^-_b))]>0$ when $\Pp(c^-_b>c^+_b)>0$. So $|G(J)|=2$ almost surely fails, and (I6), whose hypothesis is met by \Lp, gives $|G(J)|=\infty$ almost surely. By (c), $\Gamma_b$ is infinite almost surely on $\{c^-_b>c^+_b\}$.

(e) If $|G(J)|=2$ almost surely, the first part of the proof of (d) gives $\E[\mu((c^+_b,c^-_b))]=0$, so $c^-_b\le c^+_b$ almost surely; with (b), $c^+_b=\widehat C_b=c^-_b$. This does not use (I6). \qed

Proposition~\ref{prop:E}(a) is the monotonicity of \cite[Lemma~2.5, p.~8]{AD14} made explicit for the pair $A^{\pm b}$, and it identifies the set of $t$ at which both excited states are ground states as $[c^+_b,c^-_b]$; this set contains $\widehat C_b$ and is $\mu$-null if and only if $c^+_b=c^-_b$.

\section{What invariant measures see: proof of Proposition~\ref*{prop:G}}\label{sec:G}

Limits $\Pi$ exist by tightness: the $J$-marginal is fixed and $\tS_\Hh$ is compact.

\emph{Invariance.} $\theta$ acts continuously on $\mathcal S$ by $(J,\sigma)\mapsto(\theta J,\theta\sigma)$. With $J':=\theta J\sim\nu$, $\theta_*P_x$ is the law of $(J',\theta^{1-x}s(\theta^{x-1}J'))$, i.e.\ $\theta_*P_x=P_{x-1}$. Hence $\theta_*Q_N-Q_N=N^{-1}(P_{-1}-P_{N-1})$, of total variation at most $2/N$. For bounded continuous $\phi$, $\int\phi\,d\theta_*\Pi=\lim_k\int\phi\circ\theta\,dQ_{N_k}=\lim_k\int\phi\,dQ_{N_k}=\int\phi\,d\Pi$.

\emph{Marginal.} Each $P_x$ has $J$-marginal $\nu$, and projections are continuous.

\emph{Support.} For $\nu$-almost every $J$, $s(\theta^xJ)\in\tG(\theta^xJ)$ (as $\theta^xJ\sim\nu$), i.e.\ $\theta^{-x}s(\theta^xJ)\in\tG(J)$ by covariance. So each $P_x$, and $Q_N$, gives mass $1$ to the closed set $\{\sigma\in\tG(J)\}$, and by the portmanteau theorem so does $\Pi$.

\emph{The identity.} By (I2), $\alpha(J)=\theta^{-x}\alpha(\theta^xJ)$ $\nu$-almost surely. With $J'':=\theta^xJ\sim\nu$, the event $\{\theta^{-x}s(\theta^xJ)|_U\neq\alpha(J)|_U\}$ equals $\{s(J'')|_{U+x}\neq\alpha(J'')|_{U+x}\}$, and since $U+x$ is connected, Lemma~\ref{lem:fact-conn} turns it into $\{\mathcal V(J'')\cap E(U+x)\neq\emptyset\}$. Hence
\[
Q_N\big(\sigma|_U\neq\alpha(J)|_U\big)=\frac1N\sum_{x=0}^{N-1}\nu\big(\mathcal V\cap E(U+x)\neq\emptyset\big).
\]
Lemma~\ref{lem:bd}(b) with $P_k:=Q_{N_k}$, $P:=\Pi$ (all with $J$-marginal $\nu$) and $F:=\alpha(\cdot)|_U$ gives $Q_{N_k}(\sigma|_U\neq\alpha(J)|_U)\to\Pi(\sigma|_U\neq\alpha(J)|_U)$.

The event $\{\sigma|_U\neq\alpha(J)|_U\}$ is not a continuity set ($\alpha$ depends on infinitely many couplings), which is why Lemma~\ref{lem:bd} is needed, and why the identity is stated along the subsequence $N_k$ that defines $\Pi$. Connectedness of $U$ is used only in Lemma~\ref{lem:fact-conn}.

\emph{The density criterion.} Every edge $e$ lies in $E(U+x)$ for at most $|E(U)|$ values of $x$. For $U\subset U_j$, $\bigcup_{x<N}E(U+x)\subset B_j[-j,N+j)$, and $|B_j[-j,N+j)\setminus B_j[0,N)|\le c_j$ for a constant $c_j$. Hence
\begin{equation}\label{eq:density}
\sum_{x=0}^{N-1}\1\{\mathcal V\cap E(U+x)\neq\emptyset\}\le\sum_{x=0}^{N-1}|\mathcal V\cap E(U+x)|\le|E(U_j)|\big(|\mathcal V\cap B_j[0,N)|+c_j\big).
\end{equation}
($\Leftarrow$) If $N_k^{-1}\E|\mathcal V\cap B_j[0,N_k)|\to0$ for every $j$, then by \eqref{eq:density} and the identity, $\Pi(\sigma|_U\neq\alpha(J)|_U)=0$ for every connected $U$; since $\{\sigma\neq\alpha(J)\}=\bigcup_j\{\sigma|_{U_j}\neq\alpha(J)|_{U_j}\}$, $\Pi(\sigma\neq\alpha(J))=0$, and with the marginal, $\Pi=\nu\,\delta_\alpha$.
($\Rightarrow$) Suppose $\Pi=\nu\,\delta_\alpha$. For an edge $e$, the set $U_e$ of its two endpoints is a connected window with $E(U_e+x)=\{e+x\}$, where $e+x$ is the horizontal translate of $e$ by $x$; so the identity gives
\[
\frac1{N_k}\sum_{x=0}^{N_k-1}\nu(e+x\in\mathcal V)\to\Pi\big(\sigma|_{U_e}\neq\alpha(J)|_{U_e}\big)=0 .
\]
Let $E_h$ be the set of the $2h+1$ edges whose endpoints have heights at most $h$ and whose left (resp.\ lower) endpoint has horizontal coordinate $0$. Then $B_h[0,N)\subset\{e+x:e\in E_h,\ 0\le x<N\}$, so
\[
\frac1{N_k}\E|\mathcal V\cap B_h[0,N_k)|\le\sum_{e\in E_h}\frac1{N_k}\sum_{x=0}^{N_k-1}\nu(e+x\in\mathcal V)\to0 .
\]
The estimate \eqref{eq:density} also gives a rate in the other direction: if $\Pi(\sigma|_{U_j}\neq\alpha(J)|_{U_j})=c>0$ for some $j$, then, by the identity, $\liminf_kN_k^{-1}\E|\mathcal V\cap B_j[0,N_k)|\ge c/|E(U_j)|$.
For the last sentence: if $\E|\mathcal V\cap B_h[0,N)|=o(N)$ for every $h$, the criterion holds along every $N_k$. (For instance, if $|\mathcal V\cap B_h|<\infty$ almost surely, then $N^{-1}|\mathcal V\cap B_h[0,N)|\to0$ almost surely, and it is bounded by $N^{-1}|B_h[0,N)|\le2h+1$, so the expectation tends to $0$ by dominated convergence.) \qed

\part{Super-satisfaction on walls}\label{part:III}

\section{Super-satisfied cycles and bridges}\label{sec:ss}

\begin{proof}[Proof of Proposition~\textup{\ref{prop:cycle}}]
(a) For an edge $d$ of the cycle $C$ with witness $x(d)$, let $\pi(d)$ be the other edge of $C$ at $x(d)$. Then $|J_d|>S^{x(d)}_d\ge|J_{\pi(d)}|$. Iterating $\pi$ from any edge of $C$ gives a sequence along which $|J|$ strictly decreases; $C$ is finite, so the sequence is eventually periodic, and some $d$ satisfies $|J_d|>\dots>|J_d|$.

(b) Write $Q=(q_0=u,q_1,\dots,q_m=v)$ with edges $d_i=\{q_{i-1},q_i\}$, and suppose every $d_i$ is super-satisfied with a witness $x(d_i)\notin\{u,v\}$. If $m=1$, $d_1$ has no admissible witness. Otherwise $x(d_1)=q_1$ and $x(d_m)=q_{m-1}$. Let $i\ge2$ be the first index with $x(d_i)=q_{i-1}$; then $x(d_{i-1})=q_{i-1}$ as well, and both inequalities $|J_{d_{i-1}}|>S^{q_{i-1}}_{d_{i-1}}\ge|J_{d_i}|$ and $|J_{d_i}|>S^{q_{i-1}}_{d_i}\ge|J_{d_{i-1}}|$ hold, a contradiction.
\end{proof}

Part~(b) is why the witness of a super-satisfied edge must avoid the endpoints of the edge whose critical droplet it is meant to block, as in \cite[Cor.~2.10]{AD14}: a path of edges around that edge cannot be blocked otherwise.

\section{The spanning-forest repair}\label{sec:AD}

\subsection{The setting of \texorpdfstring{\cite[\S4.3.3]{AD14}}{AD, Section 4.3.3}}

We recall the objects of \cite[pp.~21--33]{AD14} that we need; page numbers refer to arXiv:1110.6913v1, and the acyclicity statement is on p.~33 there and on p.~53 of the journal version.
Arguin and Damron work on $\Hh$ (they write $\Z\times\mathbb N$) with a continuous coupling law with support $\R$, assume for contradiction that $|G(J)|<\infty$ and that two independent uniform samples from $G(J)$ differ with positive probability \cite[(26), p.~21]{AD14}, and build from the two-replica measure a translation-invariant measure $\tM$ on $(J,\sigma,\sigma',(C_e),(C'_e))$ on $\Z^2$ by adding the critical values and averaging vertical translates \cite[(27)--(30), pp.~22--23]{AD14}.
The flexibilities are $F_e:=|J_e-C_e|$ and $F'_e:=|J_e-C'_e|$ \cite[p.~24]{AD14}, and $\tilde F_e:=\min(F_e,F'_e)$ \cite[p.~30]{AD14}.
Domain walls are the components of $\sigma\symdiff\sigma'$ in the dual lattice; $\tM$-almost surely each dual vertex of a domain wall has degree two and each domain wall is a doubly infinite dual path \cite[Prop.~4.7(3), p.~26]{AD14}.
A \emph{rung} is a self-avoiding finite dual path from a dual vertex of one domain wall to a dual vertex of a different one, with no other vertex on a domain wall \cite[Def.~4.8, p.~27]{AD14}.

In the proof of \cite[Prop.~4.10, pp.~30--33]{AD14}, $g$ is the edge from the origin to $(1,0)$ and $f$ the edge from $(1,0)$ to $(1,1)$, so that $g^*$ and $f^*$ share the dual vertex $z=(\frac12,\frac12)$.
On an event $E_3$ of positive $\tM$-probability, the following deterministic data occur \cite[pp.~31--32]{AD14}: a box $B(0;N)$; restrictions $\sigma_N,\sigma'_N$ of $\sigma,\sigma'$ to it; edges $e_1,e_2$ with $\tilde F_{e_1},\tilde F_{e_2}>\varepsilon$; and a rung $R$ whose first dual edge is $f^*$, starting at $z$ on the domain wall $D_0$ of $g^*$; and $B(0;N/2)$ contains $R$, $e_1^*$, $e_2^*$ and the piece of $D_0$ between $e^*_1$ and $e^*_2$, which contains $g^*$.
Let $D$ be the set of edges of $B(0;N)$ in $\sigma_N\symdiff\sigma'_N$ connected to $g^*$ by dual paths in $\sigma_N\symdiff\sigma'_N$ inside $B(0;N)$, and let $f^*_1,\dots,f^*_n$ be the dual edges with both endpoints in $B(0;N)$ that are incident to $D$, not in $\sigma_N\symdiff\sigma'_N$ and not equal to $f^*$ \cite[p.~32]{AD14}; we call them \emph{exits}.
Arguin and Damron order the $f_i$ so that each $f_i$ has an endpoint $x_i$ touching none of $f_{i+1},\dots,f_n,f$, show that the $f_i$ can be made super-satisfied with these witnesses with positive probability \cite[(41) and Lemma~4.11, pp.~33--37]{AD14}, and conclude from \cite[Lemma~3.3, p.~15]{AD14} that then $\tilde F_f\ge\min(\tilde F_{e_1},\tilde F_{e_2})$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.0,every node/.style={font=\small}]
\draw[black!25,line width=0.5pt] (-0.6,-0.6) grid (3.6,3.6);
\draw[line width=2pt,black!55] (1,1) rectangle (2,2);
\node at (1.5,1.5) {$Q$};
\draw[line width=1.1pt,dashed] (1.5,3.6) -- (1.5,2.5) -- (2.5,2.5) -- (2.5,1.5) -- (2.5,0.5) -- (1.5,0.5) -- (0.5,0.5) -- (0.5,1.5) -- (-0.6,1.5);
\foreach \p in {(1.5,2.5),(2.5,2.5),(2.5,1.5),(2.5,0.5),(1.5,0.5),(0.5,0.5),(0.5,1.5)} {\fill \p circle (1.8pt);}
\node[above left] at (1.5,2.5) {N};
\node[above right] at (2.5,2.5) {NE};
\node[right] at (2.5,1.5) {E};
\node[below right] at (2.5,0.5) {SE};
\node[below] at (1.5,0.5) {S};
\node[below left] at (0.5,0.5) {SW};
\node[above left] at (0.5,1.5) {W};
\node[black!60] at (0.5,2.5) {NW};
\end{tikzpicture}
\caption{Example~\ref{ex:cycle}. The piece $D$ of the domain wall (dashed, in the dual lattice) passes through the seven faces around the face $Q$ and skips the north-west one. The four sides of $Q$ (thick) are exits of $D$ and form a cycle of $\Z^2$, which cannot consist of super-satisfied edges (Proposition~\ref{prop:cycle}(a)).}
\label{fig:cycle}
\end{figure}

\begin{example}[A cycle of exits]\label{ex:cycle}
Let $Q$ be a face in $B(0;N)$, together with its eight neighbouring faces, such that $f$ is not a side of $Q$, and suppose that $D$ passes through the seven faces $\mathrm N,\mathrm{NE},\mathrm E,\mathrm{SE},\mathrm S,\mathrm{SW},\mathrm W$ around $Q$ in this order (a dual path that skips only $\mathrm{NW}$) but not through $Q$ (Figure~\ref{fig:cycle}).
Every dual edge at $Q$ joins $Q$ to a face of $D$, so $Q$ lies on no domain wall of $\sigma_N\symdiff\sigma'_N$ (it would otherwise be connected to $D$), and none of the four dual edges $Q$--$\mathrm N$, $Q$--$\mathrm E$, $Q$--$\mathrm S$, $Q$--$\mathrm W$ is in the interface.
They are incident to $D$ and differ from $f^*$, so the four sides of $Q$ are exits and form a $4$-cycle of $\Z^2$.
By Proposition~\ref{prop:cycle}(a), the event in \cite[eq.~(41)]{AD14} is then empty.
The face $Q$ cannot have $f$ as a side: otherwise $Q$ would be the endpoint of $f^*$ other than $z$, all four neighbours of $Q$ would lie on $D\subset D_0$, and the rung $R$, which starts with $f^*$, could not reach a different domain wall.
\end{example}

The definition of $E_3$ constrains $D$ near $g^*$ and between $e^*_1$ and $e^*_2$, but not the shape of $D$ elsewhere in $B(0;N)$; the repair below does not assume that the graph with edges $f,f_1,\dots,f_n$ is acyclic.
We build the order directly from the forest in (R4), so (R5) does not use the ordering of \cite[p.~33]{AD14}.

\subsection{Proof of Proposition~\ref*{prop:forest}}

Throughout, $U=\{f_1,\dots,f_n\}$ and $B\subset U$ is a spanning forest of $(V(U),U)$: an acyclic subset with the same connected components.

\emph{(R1).} Let $A$ be finite with $f\in\partial A$ and $\partial A\cap U=\emptyset$. Every dual vertex has even degree in the dual of the cut $\partial A$, so this dual graph is an edge-disjoint union of dual cycles; let $Z$ be the one through $f^*$.
At $z$, $Z$ leaves along a dual edge other than $f^*$. The dual edges at $z$ are $D$-edges, exits (excluded, since $\partial A\cap U=\emptyset$) and $f^*$; all have both endpoints in $B(0;N)$ because $z\in B(0;N/2)$. So $Z$ continues along $D$.
At each subsequent vertex of $D$ inside $B(0;N/2)$ the same alternatives hold (the vertex has degree two in $D$, and its other two dual edges are exits), so $Z$ follows $D$.
$D$ is a simple dual path through $z$ containing $e^*_1$ on one side of $z$ and $e^*_2$ on the other, all inside $B(0;N/2)$; hence $Z$ traverses $e^*_1$ or $e^*_2$, i.e.\ $e_1\in\partial A$ or $e_2\in\partial A$.

\emph{(R2).} For $u\in U\setminus B$, the endpoints of $u$ are joined by a path in $B$, which closes a cycle $C\subset B\cup\{u\}$. $|C\cap\partial A|$ is even, and $C\setminus\{u\}\subset B$ misses $\partial A$, so $u\notin\partial A$. Hence $\partial A\cap U=\emptyset$, and (R1) applies.

So \cite[Lemma~3.3]{AD14} applies with $B$ in place of $U$: with witnesses $x(d)$ that are not endpoints of $f$, on $\{|J_d|>S^{x(d)}_d\ \forall d\in B\}$ we have $\tilde F_f\ge\min(\tilde F_{e_1},\tilde F_{e_2})$, $\tM$-almost surely (through the closed-event argument of \cite[p.~33]{AD14}).

\emph{(R3).} Suppose $B\cup\{f\}$ contains a cycle $C$; since $B$ is acyclic, $f\in C$. No primal edge of $C$ is an interface edge (exits and $f^*$ are not in $\sigma\symdiff\sigma'$), so no domain wall crosses $C$. By the Jordan curve theorem, $C$ encloses finitely many faces. $D_0$ is infinite and connected and does not cross $C$, so $D_0$ lies outside $C$; $f^*$ crosses $C$ exactly once, at $f$, so the other endpoint $z'$ of $f^*$ lies inside $C$.
Every dual edge of $R$ other than $f^*$ avoids crossing $C$: crossing an edge $u\in B$ would use $u^*$, which has an endpoint on $D\subset D_0$, while the only vertex of $R$ on $D_0$ is $z$, which $R$ leaves through $f^*$.
So the endpoint of $R$ on the other domain wall $D_1$ lies inside $C$ (if $R=f^*$, it is $z'$). But $D_1$ is infinite \cite[Prop.~4.7(3)]{AD14} and does not cross $C$: a contradiction.

\emph{(R4).} In each component tree of the forest $B\cup\{f\}$ choose a root: an endpoint of $f$ if the component contains $f$, any vertex otherwise. Give each $d\in B$ its \emph{depth}, the distance from the root to its farther endpoint, and let $x(d)$ be that farther endpoint. List $B$ by decreasing depth as $d_1,\dots,d_m$ (ties in any order).
The edges at $x(d_i)$ in $B\cup\{f\}$ are $d_i$ and the edges to the children of $x(d_i)$, whose depths exceed that of $d_i$, so they come earlier in the list; hence $x(d_i)$ is not an endpoint of any $d_j$ with $j>i$.
If $x(d_i)$ were an endpoint of $f$: it is not the root, so it would be the other endpoint of $f$, whose unique edge towards the root is $f$; then $d_i=f$, which is impossible since $f\notin B$. In a component without $f$ no vertex is an endpoint of $f$.

\emph{(R5).} Run the induction of \cite[proof of Lemma~4.11, pp.~33--37]{AD14} over $d_1,\dots,d_m$ instead of $f_1,\dots,f_n$, with the following changes.
The set $S$ of \cite[p.~33]{AD14}, whose couplings are bounded by $\lambda$, becomes the set of edges other than those of $B\cup\{f\}$ that are edges of $B(0;N)$ or have an endpoint $x(d)$ for some $d\in B$.
It contains $U\setminus B$ and the edges at a witness on the boundary of $B(0;N)$ that leave the box.
$S$ is finite, so $\lambda$ can be chosen as in \cite[p.~33]{AD14}.
Nothing else in the induction is affected by this choice of $S$: the check \cite[(47), p.~36]{AD14} is unchanged because $d_q\notin S$; the cylinder approximations of \cite[pp.~34--36]{AD14} are taken with $l\ge j\ge N+2$, so that $B(0;j)$ contains every edge of $S$; and the boundary of $\{|J_e|\le\lambda\ \forall e\in S\}$ lies in $\bigcup_{e\in S}\{|J_e|=\lambda\}$, which is $\tM$-null because the coupling law is continuous.
Take $b_0:=\lambda$ and windows $|J_{d_i}|\in[a_i,b_i]$ with $a_i>4b_{i-1}$, as in \cite[pp.~33 and 37]{AD14}.
By the choice of $S$, the other edges at $x_i:=x(d_i)$ are in $S$ ($|J|\le\lambda$) or in $B\cup\{f\}$; by (R4) they are earlier $d_j$ ($|J|\le b_{i-1}$), not later ones, and not $f$. There are at most three of them, so $S^{x_i}_{d_i}\le3b_{i-1}<a_i\le|J_{d_i}|$, as in \cite[p.~34]{AD14}.
The monotonicity check \cite[(47), p.~36]{AD14} is unchanged: $d^*_q$ is adjacent to $D$, so no $(j,l)$-rung containing $f^*$ contains $d^*_q$, raising $J_{d_q}\sigma_{d_q}$ only raises energies of rungs not containing $f^*$, and it does not lower $\tilde F_{e_1},\tilde F_{e_2}$.
Each window step uses \cite[Lemma~3.4, p.~15]{AD14} with $\mu([a_q,\infty))>0$, which holds since $\supp\mu=\R$, and then a large $b_q$.
The conclusion is $\tM\big(E_3\cap\bigcap_{d\in B}\{|J_d|>S^{x(d)}_d\}\big)>0$, and with (R2) the rest of the proof of \cite[Prop.~4.10]{AD14} (from ``Let $U$ be the set of all $f_i$'s'', p.~33) runs with $B$ in place of $U$. \qed

\section{Exit chains and a rigid block}\label{sec:block}

\begin{proof}[Proof of Proposition~\textup{\ref{prop:chain}}]
For $0\le k\le n$, the edges at $(k,1)$ are $u_{k-1}$, $u_k$, $p_k:=\{(k,1),(k,2)\}$ and $w_k:=\{(k,0),(k,1)\}$, where we put $u_{-1}:=\{(-1,1),(0,1)\}$ and $u_n:=\{(n,1),(n+1,1)\}$. Say that $u_k$ is $\mathsf L$ if its witness is $(k,1)$ and $\mathsf R$ if it is $(k+1,1)$.
If $u_{k-1}$ is $\mathsf R$ and $u_k$ is $\mathsf L$, both use $(k,1)$, and $|J_{u_{k-1}}|>|J_{u_k}|$ and $|J_{u_k}|>|J_{u_{k-1}}|$, which is impossible. So the pattern is $\mathsf L^p\mathsf R^q$ with $p+q=n$.
Along the $\mathsf L$-run, $|J_{u_k}|>|J_{u_{k-1}}|+|J_{p_k}|+|J_{w_k}|\ge|J_{u_{k-1}}|+2m$, and $|J_{u_0}|>|J_{u_{-1}}|+|J_{p_0}|+|J_{w_0}|\ge3m$; so $|J_{u_{p-1}}|>(2p+1)m$ if $p\ge1$.
Symmetrically, along the $\mathsf R$-run, $|J_{u_k}|>|J_{u_{k+1}}|+2m$ and $|J_{u_{n-1}}|>3m$, so $|J_{u_p}|>(2q+1)m$ if $q\ge1$.
Since $\max(p,q)\ge n/2$, $M>(n+1)m$.
\end{proof}

\begin{remark}[Reading for walls]\label{rem:chain-reading}
Suppose a wall runs straight between rows $0$ and $1$ over this stretch, i.e.\ the dual path crosses the edges $w_0,\dots,w_n$. The faces $[k,k+1]\times[0,1]$ lie on the wall, and their top sides $u_k$ are the exits above it; $p_k$ is not incident to the wall, so the vertices $(k,1)$, $1\le k\le n-1$, meet exactly two exits, $u_{k-1}$ and $u_k$.
A super-satisfaction step of the kind in \cite[Lemma~4.11]{AD14}, or in the repair of Proposition~\ref{prop:forest}, super-satisfies every exit, or every edge of a spanning forest $B$ of the exits.
Such a $B$ omits at most one $u_k$: if $u_i\notin B$, the endpoints of $u_i$ are joined by a path in $B$; since the vertices $(k,1)$, $1\le k\le n-1$, meet no other exits, this path runs along the $u$-path from $(i,1)$ to $(0,1)$ and from $(i+1,1)$ to $(n,1)$, and therefore contains every $u_j$ with $j\neq i$; so two omitted edges $u_i,u_j$ would give $u_j\in B$.
The longer remaining run has $n'\ge(n-1)/2$ edges, and Proposition~\ref{prop:chain} applied to it gives $M>(n'+1)m\ge\frac{n+1}2m$.
So for laws with $\supp\mu\subset[-M,-m]\cup[m,M]$, $m>0$, this super-satisfaction step cannot be carried out across a straight stretch with more than about $2M/m$ exits.
When $0\in\supp|J|$ (for instance for $\mu$ uniform on $[-1,1]$) the chain bound gives no contradiction, and the argument says nothing either way.
This is a limit of the method only; it says nothing about the theorems proved with it, which may assume laws for which it does not arise (\cite{AD14} assume support $\R$).
\end{remark}

For the block, let $Q=\{0,1,2\}^2$. For $\emptyset\neq S\subsetneq Q$ let $e(S):=|E(Q)\cap\partial S|$ and let $r(S)$ be the number of outgoing edges at $S$ (a corner of $Q$ has $2$, a side midpoint $1$, the centre $0$), so that $r(S)+r(Q\setminus S)=12$.

\begin{lemma}[Isoperimetry of the $3\times3$ block]\label{lem:iso}
For $\emptyset\neq S\subsetneq Q$, $e(S)\ge\frac35\min(r(S),r(Q\setminus S))$, with equality exactly when $S$ or $Q\setminus S$ is a side row of three vertices.
\end{lemma}

\begin{proof}
The grid graph $(Q,E(Q))$ is $2$-edge-connected, since each edge lies on a unit square, and $E(Q)\cap\partial S$ is an edge-disjoint union of minimal cuts (inclusion-minimal nonempty cuts), each of size at least $2$.
The minimal cuts of a connected plane graph are the edge sets of the cycles of its dual. The dual of $(Q,E(Q))$ has the four unit squares and the outer face $O$ as vertices; the squares form a $4$-cycle (no triangles), and each square has two outer sides, giving two dual edges to $O$.
If $e(S)=2$, the cut is one minimal cut, a dual $2$-cycle between a square and $O$ through the square's two outer sides; these meet at a corner of $Q$ and cut it off, so $\min r=2$ and the ratio is $1$.
If $e(S)=3$, the cut is one minimal cut (minimal cuts have size at least $2$), a dual $3$-cycle $O$--$X$--$Y$--$O$ through adjacent squares $X,Y$; its four choices of outer sides cut off a side row ($r=5$), two vertices of a side ($r=3$) or a side midpoint ($r=1$). Since a cut determines its two sides, $\min r\le5$ and the ratio is at least $3/5$, with equality only for a side row.
If $e(S)\ge4$, then $\min r\le6$ and the ratio is at least $2/3$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:block}}]
Let $Q_\pm:=\{x\in Q:\sigma_x\tau_x=\pm1\}$ and suppose both are nonempty. For an internal edge between $Q_+$ and $Q_-$, $J_{xy}\sigma_x\sigma_y=-J_{xy}\tau_x\tau_y\le-(M-\eta)$; outgoing edges contribute at most $m+\eta$. The stability conditions for $S=Q_+$ and $S=Q_-$ give
\[
(M-\eta)\,e(Q_+)\le(m+\eta)\min\big(r(Q_+),r(Q_-)\big).
\]
Here $M-\eta>0$, because $M>\frac53(m+\eta)+\eta$. If the minimum is $0$, then $e(Q_+)\ge2$ gives a contradiction. Otherwise Lemma~\ref{lem:iso} gives $\frac35(M-\eta)\le m+\eta$, i.e.\ $M\le\frac53m+\frac83\eta$, a contradiction.
For a finite box containing $Q$ and the endpoints of its outgoing edges, flipping $S\subset Q$ changes the energy of a configuration by $2\sum_{e\in\partial S}J_e\sigma_e$, whatever the boundary condition, so every ground state satisfies the hypothesis; so does every infinite-volume ground state.

\emph{Sharpness for $\eta=0$.} Let $0<M<\frac53m$, $\tau\equiv+1$, all internal couplings equal to $M$, all spins outside $Q$ fixed to $+1$, the five outgoing edges at the top row $\{(0,2),(1,2),(2,2)\}$ with coupling $-m$, and the other seven outgoing edges with coupling $+m$. Relative to the energy with every edge satisfied, the configuration $\sigma\equiv+1$ on $Q$ costs $2\cdot5m$, $\sigma\equiv-1$ costs $2\cdot7m$, and the configuration equal to $-1$ on the top row and $+1$ elsewhere costs $2\cdot3M<2\cdot5m$. So every minimiser on $Q$ with this boundary condition is non-constant, and it satisfies the hypothesis of the theorem with $\eta=0$ and $M<\frac53m$.
\end{proof}

\section{Positivity of flexibilities for atomless laws}\label{sec:F}

Arguin and Damron prove that flexibilities in their limiting measure are almost surely positive \cite[Lemma~4.2, pp.~24--25]{AD14} (AIHP p.~47), using a cutoff $\{|J_e|<N\}$. The same argument, split at a level below the top of the support, works for every atomless law. Let $\omega(h):=\sup_t\mu([t,t+h])$.

\begin{lemma}\label{lem:F}
Let $\mu$ be atomless, $\nu=\mu^{\otimes E}$ on $\Hh$, assume $|G(J)|<\infty$ $\nu$-almost surely, and let $\cM:=\nu(dJ)\,\lambda_J$ or $\nu(dJ)\,\lambda_J\times\lambda_J$, with $\lambda_J$ the uniform measure on $G(J)$ \cite[(13), p.~12]{AD14}. For every edge $e$, every $\varepsilon>0$ and every $N<\sup\supp\mu$,
\[
\cM\big(|J_e-C_e(J,\sigma)|<\varepsilon,\ \sigma_e=+1\big)\le\mu([N,\infty))+\frac{\omega(2\varepsilon)}{\mu((N,\infty))},
\]
and symmetrically $\cM(|J_e-C_e|<\varepsilon,\ \sigma_e=-1)\le\mu((-\infty,N'])+\omega(2\varepsilon)/\mu((-\infty,N'))$ for every $N'>\inf\supp\mu$. The same bounds hold for the translates $T^k\cM$ \cite[(29)]{AD14} and for $\sigma'$.
Let $\cM^*$ be the image of $\cM$ under adding the critical values \cite[(27)--(28)]{AD14}, and let $\cM^*_n:=(n+1)^{-1}\sum_{k=0}^nT^k\cM^*$ be the averages of \cite[(29)]{AD14}, so that $\tM$ is the limit of $\cM^*_{n_k}$ along a subsequence $(n_k)$ \cite[p.~23]{AD14}. Consequently $\tM\{F_e=0\}=\tM\{F'_e=0\}=0$, i.e.\ \cite[Lemma~4.2]{AD14} holds for every atomless $\mu$.
\end{lemma}

\begin{proof}
First, $\omega(h)\to0$ as $h\downarrow0$: the distribution function $\Phi_\mu$ of $\mu$ is continuous with limits $0$ and $1$ at $\mp\infty$, hence uniformly continuous, and $\mu([t,t+h])=\Phi_\mu(t+h)-\Phi_\mu(t)$.
Split on $\{J_e\ge N\}$, of mass $\mu([N,\infty))$, and $\{J_e<N\}$. On the second part we follow \cite[p.~24]{AD14}. Since $J_e<N<\sup\supp\mu$, $\mu((J_e,\infty))\ge\mu((N,\infty))>0$. By the monotonicity \cite[(15), p.~13]{AD14}, applied to the event $\{\sigma:|J_e-C_e(J,\sigma)|<\varepsilon,\ \sigma_e=+1\}$ with the value $J_e$ appearing in it held as a parameter ($C_e(J,\sigma)$ does not depend on $J_e$ \cite[Lemma~2.6]{AD14}),
\begin{align*}
&\cM\big(|J_e-C_e|<\varepsilon,\ J_e<N,\ \sigma_e=+1\big)\\
&\quad=\int\nu(dJ_{\{e\}^c})\int_{(-\infty,N)}\mu(dJ_e)\,\frac1{\mu((J_e,\infty))}\int_{(J_e,\infty)}\mu(ds)\,\lambda_J\{\sigma:|J_e-C_e(J,\sigma)|<\varepsilon,\ \sigma_e=+1\}\\
&\quad\le\frac1{\mu((N,\infty))}\int\nu(dJ_{\{e\}^c})\int\mu(ds)\int\lambda_{J(e,s)}(d\sigma)\,\mu\{J_e:|J_e-C_e(J(e,s),\sigma)|<\varepsilon\}\ \le\ \frac{\omega(2\varepsilon)}{\mu((N,\infty))},
\end{align*}
using Fubini, and that the $J_e$-section is an interval of length $2\varepsilon$ because $C_e$ does not depend on $J_e$. The two-replica version and the case $\sigma_e=-1$ are the same. The translates $T^k\cM$ are translates of $\cM$, so the bound is uniform in $k$.
For the consequence: $\{|J_e-C_e|<\varepsilon,\ \sigma_e=+1\}$ is open in the space of \cite[p.~23]{AD14} ($\sigma_e$ takes two values; $J_e$ and $C_e$ are coordinates). By \cite[(30)]{AD14}, $\tM(F_e=0,\sigma_e=+1)\le\tM(|J_e-C_e|<\varepsilon,\sigma_e=+1)\le\liminf_k\cM^*_{n_k}(\cdots)\le\mu([N,\infty))+\omega(2\varepsilon)/\mu((N,\infty))$. Let $\varepsilon\downarrow0$, then $N\uparrow\sup\supp\mu$: $\mu([N,\infty))\downarrow\mu(\{\sup\supp\mu\})=0$ if the supremum is finite (no atoms), and $\mu([N,\infty))\to0$ if it is infinite. The case $\sigma_e=-1$ is the same.
\end{proof}

\appendix

\section{Excitation measures on tori}\label{app:tori}

\begin{proof}[Proof of Lemma~\textup{\ref{lem:fv}}]
(a) Two configurations that differ modulo flip differ by flipping a nonempty proper $S\subset B_L$; their energy difference is $2\sum_{\{x,y\}\in\partial S}J_{xy}s_xs_y$, and $\partial S\neq\emptyset$ because $\mathbb T_L$ is connected. This difference is a nonconstant affine function of each coupling in $\partial S$, so, conditionally on the other couplings, it vanishes with probability $0$ ($\mu$ is atomless). There are finitely many pairs.

(b) The restriction property holds by definition. $\Delta^L_A(\eta,\eta')$ is a difference $g(\eta)-g(\eta')$, hence a cocycle. On $\{s|_A=\pm\eta\}$, $H_L(s)=H_A(\eta)+$(the energy of the edges not in $E(A)$), and $H_A(\eta)$ is constant there; so $s^{A,\eta}$ and $H_L(s^{A,\eta})-H_A(\eta)$ depend only on the couplings off $E(A)$.
For consistency: $\{s|_B=\pm\eta_B\}$ is the disjoint union, over the extensions $\eta$ of $\eta_B$, of the sets $\{s|_A=\pm\eta\}$, and on each of these the minimum of $H_L$ is $H_L(s^{A,\eta})=\Phi^L_A(\eta,\eta_{\mathrm{ref}})+\mathrm{const}$. So the minimiser over the union is $s^{A,\eta^*}$, which gives $\alpha^{B,\eta_B}_L=\alpha^{A,\eta^*}_L$ and $H_L(s^{B,\eta_B})=H_L(s^{A,\eta^*})$; subtract the same identity for $\eta'_B$.
Finally $s^\emptyset$ minimises $H_L$, and flipping $S$ changes $H_L$ by $2E(\partial S)$.

(c) Let $H'^\pm:=\min\{H_L(s)+J_es_xs_y:s_xs_y=\pm1\}$, the minimal energy without the bond $e$. Then $H_L(s^{\{x,y\},\pm e})-H_{\{x,y\}}(\pm e)=H'^\pm$, so $C^L_e=\frac12(H'^+-H'^-)$. The minimum of $H_L$ over $\{s_xs_y=\pm1\}$ is $\mp J_e+H'^\pm$, so the ground state has $\sigma_e=+1$ if and only if $-J_e+H'^+<J_e+H'^-$, i.e.\ $J_e>C^L_e$; equality is a null event. The configurations with $\sigma_e$ reversed are $s$ flipped on a set $S$ with $e\in\partial S$, at cost $2E^L_s(\partial S)$; the cheapest of them costs $(\sigma_eJ_e+H'^{-\sigma_e})-(-\sigma_eJ_e+H'^{\sigma_e})=2\sigma_e(J_e-C^L_e)=2|J_e-C^L_e|$.

(d) Let $m(\eta):=H_L(s^{A,\eta})-H_A(\eta)$, the minimal energy of the edges off $E(A)$ under the constraint, so that $\Delta^L_A(\eta,\eta')=m(\eta)-m(\eta')$. Replace the values of $s^{A,\eta}$ on $A$ by a representative of $\eta'$; only the edges of $\partial A$ change, each by at most $2|J_e|$, so $m(\eta')\le m(\eta)+2\sum_{\partial A}|J_e|$. The other direction is symmetric.
\end{proof}

\begin{proof}[Proof of Lemma~\textup{\ref{lem:limits}}]
\emph{Tightness.} Each coordinate of $\xi^L$ lies in a compact space or is bounded, by Lemma~\ref{lem:fv}(d), by $2\sum_{e\in\partial A}|J_e|$, whose law does not depend on $L$; the $J$-marginal is fixed. A countable product of tight families is tight. Prokhorov's theorem gives the subsequential limits, and the $J$-marginal of each $K^\sharp_L$, hence of every limit, is $\nu$.

\emph{Invariance.} Fix $v$. The torus map $x\mapsto x\oplus v$ is an automorphism of $\mathbb T_L$, the torus couplings are i.i.d., and constrained minimisers are almost surely unique (Lemma~\ref{lem:fv}(a)); so the joint law of the torus couplings and the torus excitation data is invariant under this automorphism, with the data transported equivariantly.
Let $h$ be a bounded continuous function of finitely many coordinates of $(J,\xi)$: couplings on a finite set $F$, and finitely many bond variables and energy differences of blocks $A$ in a finite family $\mathcal A$. For $L$ so large that $F$, $F-v$, the sets in $\mathcal A$ and their translates by $-v$, and the edges involved lie at distance at least $3$ from $V\setminus B_L$, the torus map acts on these coordinates as $\theta_v$; hence $\E_{K^\sharp_L}[h\circ\theta_v]=\E_{K^\sharp_L}[h]$. Letting $L\to\infty$ along the subsequence, $\E_{K^\sharp}[h\circ\theta_v]=\E_{K^\sharp}[h]$; such $h$ determine the law.
\end{proof}

\begin{proof}[Proof of Proposition~\textup{\ref{prop:X}}]
(X1), (X2) and $E_\alpha(\partial S)\ge0$ are closed relations that hold $K^\sharp_L$-almost surely for $L\ge L(A)$, resp.\ $L\ge L(S)$ (Lemma~\ref{lem:fv}(b)); apply Lemma~\ref{lem:transfer} to each of the countably many relations.

\emph{Strictness in (X5).} $\partial S\neq\emptyset$, and $\{E_\alpha(\partial S)=0\}\subset\bigcup_{t\in\{\pm1\}^{\partial S}}\{\sum_{e\in\partial S}t_eJ_e=0\}$, which is $\nu$-null.

\emph{(X3).} Under $K^\sharp_L$, $\xi^L_A$ is a function of $(J_e)_{e\notin E(A)}$ (Lemma~\ref{lem:fv}(b)), so $\Law(J_{E(A)},(J_{E\setminus E(A)},\xi^L_A))=\mu^{\otimes E(A)}\otimes Q_L$ with $Q_L:=\Law(J_{E\setminus E(A)},\xi^L_A)$. Along the subsequence, $Q_L\to Q$ weakly (a continuous projection of $K^\sharp_L$). If $Q_L\to Q$ weakly, then $\mu^{\otimes E(A)}\otimes Q_L\to\mu^{\otimes E(A)}\otimes Q$: for bounded continuous $h(j,y)$, $y\mapsto\int h(j,y)\,\mu^{\otimes E(A)}(dj)$ is bounded and continuous by dominated convergence. So the limit law of $(J_{E(A)},(J_{E\setminus E(A)},\xi_A))$ is $\mu^{\otimes E(A)}\otimes Q$.

\emph{(X4a).} Let $\eta\neq\eta''$. Since $A$ is connected, $\eta_g\neq\eta''_g$ for some $g\in E(A)$. By (X2),
\[
\Phi_A(\eta,\eta')-\Phi_A(\eta'',\eta')=\Phi_A(\eta,\eta'')=\Delta_A(\eta,\eta'')-2\sum_{g'\in E(A):\ \eta_{g'}\neq\eta''_{g'}}J_{g'}\eta_{g'} .
\]
By (X3), $J_g$ is independent of $\xi_A$ and of $(J_e)_{e\neq g}$; conditionally on them, this expression vanishes for exactly one value of $J_g$ (its $J_g$-coefficient is $-2\eta_g\neq0$), which has probability $0$. There are countably many $(A,\eta,\eta'')$.

\emph{(X4b).} Fix $A$, $B$, $\eta_B$, $\eta'_B$ and candidate extensions $\eta^*,\eta'^*$. Let $O$ be the set on which $\eta^*$ is the strict minimiser of $\Phi_A(\cdot,\eta_{\mathrm{ref}})$ over the extensions of $\eta_B$, $\eta'^*$ is the strict minimiser over the extensions of $\eta'_B$, and the conclusion fails. $O$ is open: strict inequalities between continuous functions define an open set, and the conclusion, an equality of continuous functions and of $\tS$-valued coordinates, is closed. For $L\ge L(A)$, $K^\sharp_L(O)=0$ by Lemma~\ref{lem:fv}(b), and Lemma~\ref{lem:transfer} gives $K^\sharp(O)=0$. By (X4a), $K^\sharp$-almost surely the minimisers are unique, hence strict, so some pair $(\eta^*,\eta'^*)$ is the strict pair, and on that set the conclusion holds outside the null set $O$. Take the union over the finitely many pairs and the countably many $(A,B,\eta_B,\eta'_B)$.
\end{proof}

\begin{proof}[Proof of Lemma~\textup{\ref{lem:box}}]
(a) By (X4b) with $B=\emptyset$, $\alpha=\alpha^{\Lambda,\hat\eta}$, where $\hat\eta$ is the unique minimiser of $\Phi_\Lambda(\cdot,\eta_{\mathrm{ref}})$. By (X1), $\alpha|_\Lambda=\hat\eta$. By (X2), $\Psi_\Lambda(\eta)=\Phi_\Lambda(\eta,\eta_{\mathrm{ref}})-\Phi_\Lambda(\hat\eta,\eta_{\mathrm{ref}})\ge0$, with equality only at $\hat\eta$ by (X4a).

(b) Let $e=\{x,y\}$ and $B:=\{x,y\}$. Since $H_B(\pm e)=\mp J_e$, (X2) gives $\Phi_B(-e,+e)=-2C_e(\alpha)+2J_e$.
If $\sigma^\alpha_e=+1$ (so $\hat\eta_e=+1$ by (X1)), then $\hat\eta$ extends $+e$ and is the global minimiser, so it is the minimiser $\eta^*(+e)$ over the extensions of $+e$. By (X4b),
\[
2(J_e-C_e)=\Phi_B(-e,+e)=\Phi_\Lambda(\eta^*(-e),\hat\eta)=\Psi_\Lambda(\eta^*(-e))=\min\{\Psi_\Lambda(\eta):\eta_e=-1\},
\]
which is positive by (a). If $\sigma^\alpha_e=-1$, the same argument with $\pm e$ exchanged gives $2(C_e-J_e)=\min\{\Psi_\Lambda(\eta):\eta_e=+1\}>0$. In both cases $\sgn(J_e-C_e)=\sigma^\alpha_e$ and $2F^\alpha_e=\min\{\Psi_\Lambda(\eta):\eta_e\neq\sigma^\alpha_e\}$. Every edge lies in $E(\Lambda)$ for some box $\Lambda$.
\end{proof}

\begin{proof}[Proof of Lemma~\textup{\ref{lem:M}}]
(a) By invariance of $K^\sharp$, for bounded measurable $g$,
\[
\int\nu(dJ)\int\kappa^\sharp_J(d\xi)\,g(\theta_vJ,\theta_v\xi)=\int\nu(dJ)\int\kappa^\sharp_J(d\xi)\,g(J,\xi).
\]
Substituting $J\mapsto\theta_{-v}J$ on the left ($\nu$ is invariant) shows that $J\mapsto(\theta_v)_*\kappa^\sharp_{\theta_{-v}J}$ also disintegrates $K^\sharp$; by uniqueness of disintegrations, $(\theta_v)_*\kappa^\sharp_J=\kappa^\sharp_{\theta_vJ}$ for $\nu$-almost every $J$, and likewise for $\kappa'^\sharp$. Hence, for bounded measurable $h$ on $\Omega$,
\[
\int\nu(dJ)\iint\kappa^\sharp_J(d\xi)\,\kappa'^\sharp_J(d\xi')\,h(\theta_vJ,\theta_v\xi,\theta_v\xi')=\int\nu(dJ)\iint\kappa^\sharp_{\theta_vJ}(d\xi)\,\kappa'^\sharp_{\theta_vJ}(d\xi')\,h(\theta_vJ,\xi,\xi'),
\]
which equals $\int h\,d\M$ by invariance of $\nu$.

(b) Integrate out $\xi'$ (resp.\ $\xi$).

(c) Let $J_{\mathrm{out}}:=(J_e)_{e\notin E(\Lambda)}$. By (X3) for $K^\sharp$, $J_{E(\Lambda)}$ is independent of $(J_{\mathrm{out}},\xi_\Lambda)$; hence $\E_{K^\sharp}[h(\xi_\Lambda)\mid J]=\E_{K^\sharp}[h(\xi_\Lambda)\mid J_{\mathrm{out}}]$ almost surely, so $J\mapsto\kappa^\sharp_J[h(\xi_\Lambda)]$ has a version $H(J_{\mathrm{out}})$. Likewise $\kappa'^\sharp_J[k(\xi'_\Lambda)]$ has a version $K(J_{\mathrm{out}})$. For bounded measurable $f$ on $\R^D$ and $g$ on $\R^{E\setminus D}$,
\begin{align*}
\E_\M\big[f(J_D)g(J_{E\setminus D})h(\xi_\Lambda)k(\xi'_\Lambda)\big]&=\int\nu(dJ)\,f(J_D)g(J_{E\setminus D})H(J_{\mathrm{out}})K(J_{\mathrm{out}})\\
&=\mu^{\otimes D}(f)\,\E_\M\big[g(J_{E\setminus D})h(\xi_\Lambda)k(\xi'_\Lambda)\big],
\end{align*}
since $J_{\mathrm{out}}$ is a function of $J_{E\setminus D}$ ($D\subset E(\Lambda)$) and $J_D$ is independent of $J_{E\setminus D}$ under $\nu$. Products of indicators of measurable rectangles form a $\pi$-system generating the product $\sigma$-field, and the $\pi$--$\lambda$ theorem completes the proof.
\end{proof}

\section{Lattice topology}\label{app:topology}

\begin{proof}[Proof of Lemma~\textup{\ref{lem:J}}]
(J1) For $x\in V$ let $h_k(x):=\{x+ke_1,x+(k+1)e_1\}$, $k\ge0$, and $N(x):=\#\{k\ge0:h_k(x)\in C\}$, which is finite; put $U:=\{x:N(x)\text{ odd}\}$.
For a horizontal edge $e=h_0(x)$, $N(x)-N(x+e_1)=\1\{e\in C\}$, so $e\in\partial U$ if and only if $e\in C$.
For a vertical edge $e=\{x,x+e_2\}$, let $v_k:=\{x+ke_1,x+ke_1+e_2\}$ and let $q_k$ be the face with sides $h_k(x)$, $h_k(x+e_2)$, $v_k$, $v_{k+1}$. Parity at $q_k$ gives $\1\{h_k(x)\in C\}+\1\{h_k(x+e_2)\in C\}+\1\{v_k\in C\}+\1\{v_{k+1}\in C\}\equiv0\pmod2$. Summing over $0\le k\le K$, with $K$ so large that $v_{K+1}\notin C$, the interior $v_k$ appear twice, so $N(x)+N(x+e_2)\equiv\1\{v_0\in C\}$; hence $e=v_0\in\partial U$ if and only if $e\in C$. So $\partial U=C$.
A vertex $x$ outside the box $B$ is joined to a vertex $x'$ above $B$ by a path avoiding the vertices of $B$; such a path uses no edge of $C$, so $\1_U$ is constant along it, and the rightward ray from $x'$ misses $C$, so $N(x')=0$ and $x\notin U$.
A dual cycle meets each $\partial p$ in $0$ or $2$ edges and is nonempty, so its $U$ is nonempty.

(J2) $\partial S$ is finite, and nonempty because $S\neq\emptyset$, $S\neq V$ and $V$ is connected. By \eqref{eq:parity}, every dual vertex has even degree in $\partial S$; a finite nonempty graph with all degrees even contains a cycle, and the dual graph is simple, so $\partial S$ contains a dual cycle $C$, and by (J1), $C=\partial U$ with $U$ finite and nonempty.
Suppose $C\subsetneq\partial S$ and remove the edges of $C$ from $\Z^2$. $S$ stays connected, since $E(S)\cap\partial S=\emptyset$, and so does $V\setminus S$; some edge of $\partial S\setminus C$ joins $S$ to $V\setminus S$, so $\Z^2$ minus $C$ is connected. But no remaining edge joins $U$ to $V\setminus U$, and both are nonempty: a contradiction. Hence $\partial S=C$.

(J3) Let $B$ be a box containing $P$. $V\setminus B$ is connected, infinite and contained in $V\setminus P$, so it lies in one component $Q$, and every other component of $V\setminus P$ lies in $B$; hence $\bar P$ is finite. A finite component $H$ of $V\setminus P$ has an edge to $V\setminus H$; its other endpoint is not in $V\setminus P$ (it would then be in $H$), so it lies in $P$; hence $\bar P$ is connected if $P$ is. An edge of $\partial\bar P$ joins $y\in Q$ to some $x\in\bar P$; no edge joins two distinct components of $V\setminus P$, so $x$ lies in no finite component, i.e.\ $x\in P$. $Q$ is connected by definition.
\end{proof}

\section{Two auxiliary lemmas for the half-plane}\label{app:hp}

\begin{proof}[Proof of Lemma~\textup{\ref{lem:bd}}]
(a) Enumerate $E=\{e_1,e_2,\dots\}$ and put $E_m:=\{e_1,\dots,e_m\}$. For each $s\in\tS_U$, L\'evy's upward theorem gives $\nu(F=s\mid J_{E_m})\to\1\{F(J)=s\}$ $\nu$-almost surely. Fix versions of these conditional probabilities and let $f_m(J_{E_m})$ be the first $s$ (in a fixed order of the finite set $\tS_U$) maximising $\nu(F=s\mid J_{E_m})$; $f_m$ is Borel. On the almost sure event of convergence, $f_m=F(J)$ for all large $m$, so $\nu(f_m\neq F)\to0$ by dominated convergence.

(b) Fix $\varepsilon>0$ and take $E':=E_m$, $f:=f_m$ from (a) with $\nu(f(J_{E'})\neq F(J))<\varepsilon$. For $Q\in\{P,P_1,P_2,\dots\}$, since the $J$-marginal of $Q$ is $\nu$,
\[
\big|Q(\sigma|_U\neq F(J))-Q(\sigma|_U\neq f(J_{E'}))\big|\le\nu(F\neq f)<\varepsilon .
\]
For $s\in\tS_U$ let $\lambda^s_Q(B):=Q(J_{E'}\in B,\ \sigma|_U=s)$ for Borel $B\subset\R^{E'}$. Then $\lambda^s_Q\le\mu^{\otimes E'}$, so $\lambda^s_Q$ has a density $\rho^s_Q$ with $0\le\rho^s_Q\le1$.
For $\phi$ bounded continuous on $\R^{E'}$, $(J,\sigma)\mapsto\phi(J_{E'})\1\{\sigma|_U=s\}$ is bounded and continuous on $\mathcal S$ ($\{\sigma|_U=s\}$ is clopen), so $\int\phi\rho^s_{P_k}\,d\mu^{\otimes E'}\to\int\phi\rho^s_P\,d\mu^{\otimes E'}$.
Bounded continuous functions are dense in $L^1(\mu^{\otimes E'})$; for $\psi$ bounded Borel and $\phi$ bounded continuous with $\|\psi-\phi\|_{L^1}<\delta$, $|\int\psi\rho^s_{P_k}-\int\psi\rho^s_P|\le2\delta+|\int\phi\rho^s_{P_k}-\int\phi\rho^s_P|$. Hence $\int\psi\rho^s_{P_k}\to\int\psi\rho^s_P$ for every bounded Borel $\psi$. Taking $\psi=\1\{f=s\}$ and summing over $s$: $P_k(\sigma|_U=f(J_{E'}))\to P(\sigma|_U=f(J_{E'}))$. So $\limsup_k|P_k(\sigma|_U\neq F(J))-P(\sigma|_U\neq F(J))|\le2\varepsilon$, and $\varepsilon$ is arbitrary.

(c) Take $F:=\mathsf G(\cdot)|_U$. Along a sub-subsequence converging to the law of $(J,\mathsf G(J))$, (b) gives the limit $\Pp(\mathsf G(J)|_U\neq\mathsf G(J)|_U)=0$; every subsequence has such a further subsequence.
\end{proof}

\begin{proof}[Proof of Lemma~\textup{\ref{lem:cyl}}]
(a) Let $T$ consist of all vertical edges and the row-$0$ edges $h_{x,0}$, $-n\le x\le n-1$. $T$ is connected (columns joined along row $0$) and $|T|=(2n+1)(2n)+2n=|\Lambda_n|-1$, so $T$ is a spanning tree. The edges outside $T$ are $w_0$ and $h^n_{x,y}$ for $y\ge1$. Their fundamental cycles are sums of face boundaries:
for $h_{x,y}$, $x\le n-1$, $y\ge1$, the cycle $\{h_{x,y},h_{x,0}\}\cup\{v_{x,y'},v_{x+1,y'}:y'<y\}$ equals $\sum_{y'=0}^{y-1}\partial Q_{x,y'}$ (interior horizontal edges cancel in pairs);
for $w_y$, $y\ge1$, the cycle $\{w_y\}\cup\{h_{x,0}:-n\le x\le n-1\}\cup\{v_{n,y'},v_{-n,y'}:y'<y\}$ equals $\partial f_{\mathrm{bot}}+\sum_{y'=0}^{y-1}\partial Q_{n,y'}$ ($\partial Q_{n,y'}$ has sides $v_{n,y'}$ and $v_{-n,y'}$, and $w_0$ cancels);
for $w_0$ the cycle is $\partial f_{\mathrm{bot}}$.
Fundamental cycles of a spanning tree form a basis of the cycle space.

(b) For every face $f$, $|Z^\circ\cap\partial f|=\deg_Z(f)\in\{0,2\}$. Since $|Z^\circ\cap(C\symdiff C')|\equiv|Z^\circ\cap C|+|Z^\circ\cap C'|\pmod2$, (a) gives $|Z^\circ\cap C|$ even for every element $C$ of the cycle space. Let $S$ be the set of $z\in\Lambda_n$ whose $T$-path from $(-n,0)$ contains an odd number of edges of $Z^\circ$. For $e=\langle u,z\rangle\in T$ the $T$-paths to $u$ and $z$ differ by $e$, so $e\in\partial_nS$ if and only if $e\in Z^\circ$. For $e\notin T$, the fundamental cycle is $e$ together with the symmetric difference of the $T$-paths from the root to $u$ and to $z$; evenness of $|Z^\circ\cap C_e|$ gives $\1\{e\in Z^\circ\}\equiv\1\{u\in S\}+\1\{z\in S\}$, i.e.\ $e\in\partial_nS$ if and only if $e\in Z^\circ$. So $\partial_nS=Z^\circ\neq\emptyset$, whence $S\notin\{\emptyset,\Lambda_n\}$.

(c) Walking once around any cycle of $G_n$, each edge of $\partial_nD$ switches between $D$ and its complement, and the walk returns to its start; so $|\partial_nD\cap\partial f|$ is even for every face $f$, i.e.\ every vertex of $G^*_n$ has even degree in $(\partial_nD)^*$. A finite multigraph with all degrees even has its edge set partitioned into edge sets of cycles, so $(\partial_nD)^*=Z_1\sqcup\dots\sqcup Z_m$ with $m\ge1$ ($\partial_nD\neq\emptyset$ as $G_n$ is connected). By (b), $Z_1^\circ=\partial_nS_1\neq\emptyset$ and $Z_1^\circ\subseteq\partial_nD$; by Lemma~\ref{lem:bonds}, $Z_1^\circ=\partial_nD$. Hence $m=1$.

(d) By (b), $Z^\circ=\partial_nS\neq\emptyset$, and Lemma~\ref{lem:bonds} gives $\partial_nS=\partial_nD$.
\end{proof}

\end{document}